\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[a4paper,margin=25mm,includeheadfoot]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{linktoc=all,pdftitle={Dyadic Smith Spectra of Permutation Orders},pdfauthor={Skander Jeddi},pdfsubject={Version 3 preprint: permutation orders and integral Smith spectra},pdfkeywords={Smith normal form, exterior powers, signed permutations, tilting modules, integral group rings, dyadic conductors}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\aug}{aug}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\im}{im}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\Sn}{\mathfrak S_N}
\newcommand{\Wn}{W_N}
\newcommand{\ve}{\bigwedge}
\title[Dyadic Smith spectra of permutation orders]{Dyadic Smith Spectra of Permutation Orders}
\author{Skander Jeddi}
\date{January 2, 2027}
\begin{document}
\begin{abstract}
We determine integral Smith spectra for coherent operator images of permutations on exterior powers and augmentation hooks. Actual finite-ring image corners, compressed by lifted characteristic-two tilting idempotents, give uniform polynomial-bit algorithms for the complete ordinary, signed, and determinant-positive coordinate-exterior spectra for every simultaneous selection of grades. A separate anchored weighted Boolean model gives the same signed conclusion. Closed binomial formulas describe the entire simultaneous hook and signed spectra, using integral partial-cup bases, divided raising, and linked creation/contraction lattices, with a precise integral Hodge doubling for the determinant-positive subgroup. The relative neighboring hook group has only cyclic factors of order \(N\) and \(2\); central multiplicities are explicit, while the noncentral elementary part has an exact intrinsic kernel description. A family of Pfaffian congruences gives unbounded higher multigrade obstructions to pairwise compatibility. Sparse hook and signed projections also admit polynomial-size exact congruence presentations, but no universal closed sparse multiplicity formula is claimed. Version~3 retains the previous results and develops deterministic division-free recognition and lifting of compressed natural-coordinate operators for all six ordinary and signed exterior families. For fixed-alphabet ordinary tensor words we additionally obtain unrestricted exact integral recognition, group-order-scaled lifts, and all-prime unscaled lifts and Smith multiplicities on binary-effective and bounded-tail masks. Dense higher-alphabet bad-prime constructive lifting remains open.
\end{abstract}
\maketitle
{\small\setcounter{tocdepth}{1}\tableofcontents}
\clearpage

\section{Introduction and conventions}
For \(N\ge0\), let \(V_\Z=\Z^N\) with ordered coordinate basis, and let \(M_k\) be the free module on the \(k\)-subsets of \([N]\), identified, as a based module, with \(\ve^k V_\Z\). For any subset \(K\subseteq\{0,\ldots,N\}\) write \(\mathcal{M}_K=\bigoplus_{k\in K}\End_\Z(M_k)\).
Three integral image lattices have different definitions:
\begin{itemize}
\item \(P_K\) is the span of ordinary \emph{unsigned} permutation operators on the subset bases;
\item \(S_K\) is the span of ordinary permutation operators on the exterior powers (with wedge reordering signs);
\item \(W_K\) is the corresponding exterior image of the full signed coordinate-permutation group \(\Wn=(\Z/2)^N\rtimes\Sn\).
\end{itemize}
Every span on several grades is \emph{simultaneous}: one group-algebra element acts on all selected grades. We write \(P,S,W\) when the grade selection is full, and use \(P_k,S_k,W_k\) for one grade. They all have the same binary reduction on a given selection, but their integral ranks and elementary divisors need not agree. For one grade put \(s=\min(k,N-k)\). Complementation on unsigned subset bases and the integral Hodge identification on exterior powers preserve the respective one-grade Smith spectra.

If \(L\subseteq\mathcal{M}_K\) is a sublattice, let \(v_i\) be the valuations at 2 of its nonzero Smith factors in the ambient based lattice. Write
\[
 A_j(L)=\#\{i:v_i<j\},\qquad \ell_j(L)=\log_2|\im(L\to\mathcal{M}_K/2^j\mathcal{M}_K)|.
\]
Then \(\ell_0=0\) and
\begin{equation}\label{eq:lengths}
 \ell_j(L)=\sum_i\max(0,j-v_i),\qquad
 A_j(L)=\ell_j(L)-\ell_{j-1}(L).
\end{equation}
In particular the number of unit dyadic factors is the binary image dimension. Define the half-even layer
\begin{equation}\label{eq:half}
 E(L)=\bigl((L\cap2\mathcal{M}_K)/2\bigr)\bmod2.
\end{equation}
It has dimension \(A_2(L)\), including the contributions of doubles of odd generators. In this text the conductor denotes the least positive scalar taking the saturation of a specified image lattice into it, rather than a two-sided ideal in an unrelated maximal order.

Here is a summary of the Version~1 results retained in this revision. The stronger Version~2 theorems are stated in Section~\ref{sec:v2overview}.
\begin{theorem}[Integral unsigned compression]\label{thm:unsigned}
For arbitrary \(N\ge0\), grade selection \(K\), and precision \(a\ge1\), the valuations \(<a\) of the nonzero Smith factors of \(P_K\), with exact multiplicities, are computable in polynomial bit complexity in \(N,a\). The saturation quotient is killed by \((N!)^2\); thus the full 2-primary Smith spectrum is computable in polynomial bit complexity in \(N\).
\end{theorem}
\begin{theorem}[Signed diagonal equivalence]\label{thm:diagonal}
Let \(D_i\) be coordinate occupancy on the full word space. Let \(\Delta_N\) be the diagonal sign group generated by \(I-2D_i\) and the triangle signs
\[
 (-1)^{D_iD_j+D_iD_l+D_jD_l}\qquad(i,j,l\ \hbox{distinct}).
\]
Then for every \(K\), \(W_K\) is integrally equivalent by entry-sign changes to
\[
 L_K=\operatorname{span}_\Z\{\delta P_\pi:\delta\in\Delta_N,\ \pi\in\Sn\}\big|_K ,
\]
where \(P_\pi\) denotes the unsigned tuple. The equivalence is exact over \(\Z\) and simultaneously preserves all grade restrictions.
\end{theorem}
\begin{theorem}[Signed fixed-precision compression]\label{thm:signedalg}
For arbitrary \(N\ge0\), grade selection \(K\), and precision \(a\ge1\), all the multiplicities \(A_j(W_K)\) for \(1\le j\le a\) are computable in \(f(a)\operatorname{poly}(N,a)\) bit complexity for a function \(f\) independent of \(N,K\). In particular there is a polynomial-bit algorithm for each fixed depth, with no enumeration of the original exterior basis or group. At a fixed complementary degree \(s\), the full individual-grade signed spectrum is computable with \(s\) as fixed parameter.
\end{theorem}
\begin{theorem}[Simultaneous signed conductor]\label{thm:fullconduct}
The full simultaneous signed span \(W\) has saturation \(\mathcal{M}_{\{0,\ldots,N\}}\) and least scalar conductor \(2^{\lfloor N/2\rfloor+1}\) for \(N\ge1\). For \(N=0\) it has conductor \(1\).
\end{theorem}

Sections~\ref{sec:unsigned}--\ref{sec:conductor} establish these theorems using ordinary classical representation theory and constructive finite-ring linear algebra. Section~\ref{sec:low} gives explicit one-grade formulas in low degrees, and Section~\ref{sec:hooks} discusses relative neighboring hook ties. These last two sections additionally invoke the individually graded conductor and balanced coefficient results proved in the preceding AI-assisted preprint \cite{jeddi}; they are not independently re-proved here. Appendix~\ref{app:dependencies} specifies each such input and its proof location in the exact version-2 PDF and source included in the companion archive. The prior conductor results are not presented as new in this paper.

The co-saturated Young-module double-centralizer and annihilator work of Donkin \cite{donkin22} and the integral invariant theory surrounding Schur--Weyl duality \cite{decproc,bensondoty} are pertinent to the unsigned image. The characteristic-two tilting construction used below is classical \cite{donkin93,dotyhenke}. K\"unzer's thesis \cite[Corollaries~4.2.6 and 4.2.8, Example~4.2.10]{kuenzer} gives necessary ambient order-index and neighboring tie constraints, prime-size equality, and extra restrictions at 2. Donkin's signed Young-permutation results \cite[Proposition~5.9]{donkin22} concern co-saturated support; they do not justify identifying an arbitrary integral super exterior action with the unsigned coefficient commutant. Our neighboring hook quotient in Section~\ref{sec:hooks} is relative to the \emph{actual separate projected orders}; neither it nor the signed spectra below classify the entire integral group ring in its Wedderburn embedding. No historical-priority assertion follows from this comparison.

\section{Complete spectra and coherent hook orders}\label{sec:v2overview}
Version~2 retains the results of Version~1 and adds the following stronger theorems. We distinguish the raw simultaneous \emph{hook} order from its relative projected order and from the coordinate exterior image, even when their rational constituents are the same. Put \(H_N=\ker(\operatorname{aug}:\Z^N\to\Z)\), \(V_j=\bigwedge^jH_N\), and
\[
 B_L=\operatorname{im}\bigl(\Z[\mathfrak S_N]\longrightarrow
       \bigoplus_{j\in L}\operatorname{End}_{\Z}(V_j)\bigr),\qquad
 T_L=\bigoplus_{j\in L}\operatorname{End}_{\Z}(V_j).
\]
Here \(L\subseteq\{0,\ldots,N-1\}\). Write \(B=B_{\{0,\ldots,N-1\}}\), and \(G_L=(\bigoplus_{j\in L}B_{\{j\}})/B_L\). For the coordinate exterior action, let \(W_K^+\) denote the span of determinant-positive signed permutations; its saturation is taken in \(\mathcal M_K\), not in \(T_L\). All formulas below use binomial coefficients equal to zero outside their defining range.

\begin{theorem}[Uniform complete coordinate-exterior algorithms]\label{thm:v2alg}
For every \(N\geq0\), \(K\subseteq\{0,\ldots,N\}\), and \(a\geq1\), the multiplicities of all Smith valuations less than \(a\) at the prime 2 of \(S_K,W_K,W_K^+\) are computable in time polynomial in \(N,a\) in the bit model, with the answer encoded by multiplicities. In particular their complete integral Smith spectra are computable in time polynomial in \(N\), without factoring integers. For \(N\geq2\) put
\[
 J_K=\{j:0\leq j<N,\ j\in K\text{ or }j+1\in K\},\quad
 h_K=\sum_{\substack{0\leq i\leq N-2\\i,i+2\in K,\ i+1\notin K}}
                         \binom{N-2}i^2.
\]
The rank of \(S_K\) is \(\sum_{j\in J_K}\binom{N-1}j^2\), and every odd prime \(p\mid N\) contributes exactly \(h_K\) factors of valuation \(v_p(N)\), all other odd-prime valuations being zero. It suffices to compute dyadic valuations to precision \(N+v_2(N)+1\), then multiply the last \(h_K\) sorted nonzero factors by \(N_{\rm odd}\). The two signed-group saturation quotients are 2-primary.
\end{theorem}
The proofs are in Sections~\ref{proof:anchor}, \ref{proof:ordinary}, and \ref{proof:orientation}. The ordinary algorithm is based on actual finite-ring image corners, not on falsely identifying the integral super-permutation image with its unsigned binary coefficient commutant. The two signed algorithms can use the same generator recursion or, for the full signed group, a weighted Boolean lattice with a chosen anchor coordinate.

\begin{theorem}[Complete simultaneous hook spectrum]\label{thm:v2hooks}
Let \(N\geq1\), \(r=\lfloor(N-1)/2\rfloor\), and put
\[
 a_d=\binom{4r}{2r-2d}-\binom{4r}{2r-2d-2},\qquad
 b_d=\binom{4r}{2r-2d-1}-\binom{4r}{2r-2d-3}.
\]
The complete multiset of dyadic valuations of \(B\subseteq T_{\{0,\ldots,N-1\}}\) is as follows:
\[
\begin{array}{c|c|c}
 N &\text{valuations} &\text{multiplicity of each listed valuation}\\ \hline
 2r+1 & d\ (0\le d\le r)&a_d\\
 2r+2 & d,\ d+v_2(N)\ (0\le d\le r)&a_d\\
 2r+2 & d,\ d+v_2(N)+1\ (0\le d<r)&b_d
\end{array}
\]
Coincident contributions are added. To obtain the full integral Smith factors, multiply the last \(\binom{2N-3}{N-2}\) nonzero sorted factors by \(N_{\rm odd}\) when \(N\geq2\). The rank is \(\binom{2N-2}{N-1}\), and the simultaneous raw conductor and simultaneous relative exponent for all hooks are both \(N2^r\). For \(N=1\) there is one unit factor.
\end{theorem}
The proof uses an integral triangular partial-cup basis, with divided raising and a linked creation/contraction diagram lattice; see Sections~\ref{proof:block}, \ref{proof:multitie}, \ref{proof:conductor}, and \ref{proof:cup}. All diagonal block scales are retained before passing to the raw Smith ambient.

\begin{theorem}[Full signed and determinant-positive spectra]\label{thm:v2plus}
For \(N\geq1\) use the same \(r,a_d,b_d\). For the full simultaneous selection, the rank of \(W^+\) is \(\tfrac12\binom{2N}{N}\), and all factors are powers of 2. At odd \(N\), the multiset of valuations is \(d\) with multiplicity \(a_d\) and \(d+1\) with multiplicity \(b_d\). At even \(N\), it has the following contributions:
\[
\begin{array}{c|c}
 \text{multiplicity}&\text{local list}\\\hline
 a_0&(0,0,1)\\
 a_d,\ d\geq1&(d,d,d,d+1)\\
 b_d&(d,d+1,d+1,d+1)
\end{array}
\]
The full signed spectrum consists of this list and a copy with every valuation increased by one. Thus the sharp simultaneous conductors of \(W^+,W\) are respectively \(2^{\lfloor N/2\rfloor}\) and \(2^{\lfloor N/2\rfloor+1}\). At \(N=0\) each order has one unit factor.
\end{theorem}
The Hodge coordinate doubling is integral, including the middle degree; the even case requires the signed rectangular injection order and an additional linked diagram module. Its complete proof is in Section~\ref{proof:signedclosed}. As a control, the two full signed spectra at \(N=1,2\) are \(1,2\) and \(1,1,2,2,2,4\).

\begin{theorem}[Neighboring and multiple hook ties]\label{thm:v2ties}
For \(1\leq k<N\) put \(h=\binom{N-2}{k-1}\). The intrinsic relative neighboring group \(G_{\{k-1,k\}}\) has exponent \(N\). At odd \(N\) it is \((\Z/N)^{h^2}\); at even \(N\) it is
\[
        (\Z/N)^{h^2}\oplus(\Z/2)^{\delta(N,k)},
\]
where the nonnegative integer \(\delta(N,k)\) has the exact smaller-subgroup kernel formula in Section~\ref{proof:block}. In particular no positive intermediate dyadic exponent strictly between \(1\) and \(v_2(N)\) occurs. If \(N=2k\), then \(\delta(N,k)=\binom{N-1}{k-1}^2-h^2\); the quotient of the actual projected central hook order by its actual alternating-group suborder is \((\Z/(N/2))^{h^2/2}\) for \(N\geq4\), and is trivial at \(N=2\).
For arbitrary \(L\), the odd-primary part of \(G_L\) is \(N_{\rm odd}\) repeated \(\sum_{j,j+1\in L}\binom{N-2}j^2\) times. Pairwise compatibility is not sufficient for simultaneous compatibility: for odd \(N\geq2r_0+1\) and \(r_0\geq3\), the relative pairwise-compatible quotient on \(L=\{0,2,\ldots,2r_0\}\) has an element of order divisible by \(2^{r_0-1-\lfloor\log_2r_0\rfloor}\).
\end{theorem}
Sections~\ref{proof:ties}--\ref{proof:multitie} establish these assertions. In particular, even the bounded-order neighboring constraints do not determine the coherent order by pairwise intersections alone.

\begin{theorem}[Arbitrary sparse congruence presentations]\label{thm:v2sparse}
The raw and relative dyadic Smith spectra of \(B_L\) admit exact polynomial-size congruence computations for every \(L\). The representative modules preserve source and target weights independently, and finite-ring image lengths determine each Smith layer. For the signed and determinant-positive coordinate images, arbitrary \(K\) admits an analogous exact Hodge projection and congruence computation; the relative coupling of the two Hodge-projected signed copies is elementary. The universal closed binomial formulas above concern the full simultaneous selections; there are also closed parity-complete sparse formulas, given in Sections~\ref{proof:sparsehook2} and \ref{proof:sparsesigned}. No universal closed binomial multiplicity for arbitrary sparse \(K\) or \(L\), or closed noncentral \(\delta(N,k)\), is asserted.
\end{theorem}
The proof of the sparse projection rule is in Sections~\ref{proof:sparsehook1}--\ref{proof:sparsehook2} and \ref{proof:sparsesigned}. In particular the primitive rank-jump criterion identifies the precise obstruction to reading a projected weighted filtration from rational rank alone.

The detailed technical proof modules in Appendix~A use local variable names where convenient. They retain the full actual-image constructions, independent block realizations, integrality checks, and necessary-and-sufficient congruences, rather than deriving the preceding formulas from computed examples. The earlier finite-depth result, low-degree tables and companion proof-dependency locator are retained from Version~1: the new uniform algorithms supersede its former precision limitation, but do not invalidate those narrower results. The simultaneous symplectic-span proof below additionally uses Lemma~11.3 of \cite{jeddi}; the unchanged frozen Version~2 companion includes that lemma and its proof. The remaining parts specify classical tilting inputs and the directly proved affine inclusions.

\section{The unsigned image and small binary blocks}\label{sec:unsigned}
Let \(R_a=\Z/2^a\Z\). Identify the full binary word space with \(T_a=(R_a^2)^{\otimes N}\), with basis letters of integer weights \(1,-1\). Its weight \(N-2k\) space is \(M_k\otimes R_a\), equivariantly for unsigned place permutations. A graded coefficient intertwiner means a weight-preserving linear map intertwining each coefficient of the two polynomial matrices for upper and lower unipotent actions. The parameters in these polynomial matrices are formal, not specialized to a finite set of field elements.

\begin{lemma}[Coefficient commutant]\label{lem:comm}
For every \(a\ge1\) the graded coefficient commutant of \(T_a\) is precisely the image of \(R_a[\Sn]\) by unsigned place permutation. Its reduction to every smaller positive precision is surjective.
\end{lemma}
\begin{proof}
Place permutation commutes with the integral root coefficients and preserves weights. At precision one extend scalars to an algebraic closure \(F\) of \(\F_2\). The image of \(F[\Sn]\) is \(\End_{\mathrm{GL}_2(F)}(T_F)\) by infinite-field Schur--Weyl duality \cite{decproc,bensondoty}. This is also the \(\mathrm{SL}_2(F)\)-commutant: every invertible \(g\) over \(F\) is a scalar times an element of \(\mathrm{SL}_2(F)\), and a scalar acts by its \(N\)-th power. The upper and lower root unipotents together with the torus generate \(\mathrm{SL}_2(F)\). Distinct integer weights give distinct torus characters over this infinite field, and a polynomial identity there is equivalent to equality of coefficients. Thus the specified coefficient equations describe exactly this commutant. All linear equations and permutation matrices are defined over \(\F_2\); equality descends by scalar-extension invariance of matrix ranks.

Induct on \(a\). For any solution \(X\) at precision \(a\), lift its binary reduction by an integral combination \(Y\) of actual unsigned permutation matrices. Then \(X-Y=2Z\) with \(Z\) defined modulo \(2^{a-1}\). The graded coefficient equations are homogeneous linear with integral lifts, so they vanish on \(Z\) at precision \(a-1\). Lift \(Z\) by the induction hypothesis to an integral group-algebra element and obtain \(X\) from \(Y+2Z\) at precision \(a\). Surjectivity under reduction follows from the actual group image equality at every precision.
\end{proof}
The same statement has a useful corner form. If \(e,f\) are idempotents in this commutant, intertwiners from \(eT_a\) to \(fT_a\) are identified, by extending by zero, with the corner \(fC_ae\), where \(C_a\) is the full coefficient commutant. The reduction of that corner maps onto the corresponding corner at every smaller precision: lift the extended map by Lemma~\ref{lem:comm} and multiply on both sides by the lifted idempotents. This is valid for summands constructed by successive splitting; they remain summands of the relevant tensor power by idempotents in its coefficient commutant.

\begin{lemma}[The full unsigned lattice]\label{lem:unsignedprimitive}
The full unsigned tensor-word image \(P\) is primitive in its ambient lattice and has rank \(C_N=\binom{2N}{N}/(N+1)\). For \(N\ge3\) the kernel of \(\Z[\Sn]\) acting on the word space is the two-sided ideal generated by the alternating sum on the first three slots.
\end{lemma}
\begin{proof}
The alternating sum, and each conjugate on three chosen slots, kills the unsigned word space because two of the three letters agree; pair the terms via their transposition. Modulo the generated ideal, the permutations avoiding a descending subsequence of length three span: if a one-line permutation has such a triple, multiply it on the right by the corresponding alternator. Its own term has coefficient 1 and is lexicographically the largest of the six terms, so induction expresses it in earlier permutations. The number of avoiding permutations is \(C_N\) by the Robinson--Schensted correspondence and the two-row dimension sum.

For an integral lower bound, vectorize the word endomorphism space and identify each dual factor with its natural rank-two module using the unimodular alternating pairing. To a perfect matching of the \(2N\) factors associate the product of pair tensors \(e_0\otimes e_1-e_1\otimes e_0\). Such a tensor is in the image: pair each top-top bracket with a bottom-bottom bracket, giving, up to sign, \(I-\mathrm{swap}\) on two positions, and regard the through pairs as identities; permutations of input and output slots give the arbitrary matching. No division is used. There are \(C_N\) noncrossing matchings. Their lexicographically least words put 0 at each left endpoint and 1 at each right endpoint, with coefficient \(\pm1\); these Dyck words recover the matching by the last-unmatched-left-endpoint rule and are distinct. Ordering the least words gives a triangular minor with diagonal \(\pm1\), hence a primitive rank-\(C_N\) span. The lexicographic upper bound gives equality with \(P\). The quotient of the group algebra by the alternating ideal is spanned by \(C_N\) elements and surjects onto this free rank-\(C_N\) image, so the spanning list is a free basis and its map is an isomorphism. The \(N<3\) cases have no triple relation and the same count is the group order.
\end{proof}

\subsection{Binary tiltings}
We recall the classical \(\mathrm{SL}_2\) tilting modules \(T(r)\) over \(F\) in characteristic two. They are indecomposable, have highest weight \(r\) with multiplicity one, tensor products and direct summands of tiltings are tilting, and \(T(0)=F,\ T(1)=F^2,\ T(2)=F^2\otimes F^2\). The last assertion also follows from the endomorphism algebra of the two-factor tensor, which by Schur--Weyl is the local algebra spanned by identity and swap in characteristic two. The \(\mathrm{SL}_2\) case of Donkin's tensor-product theorem, in the form of \cite[Lemmas~1.3,1.4]{dotyhenke}, gives
\[
 T(r)= T(\epsilon)\otimes T((r-\epsilon)/2)^{(1)},\qquad
 \epsilon=\begin{cases}1&r\text{ odd},\\2&r>0\text{ even}.\end{cases}
\]
The superscript denotes Frobenius twist \emph{only over characteristic two}. A concrete binary model follows from the weighted slot multiset
\[
 B(0)=\varnothing,\quad B(r)=\{1\text{ ($\epsilon$ copies)}\}\sqcup
              \{2b:b\in B((r-\epsilon)/2)\}.
\]
Index its slots separately, even when weights coincide. On its subset basis \(v_J\), put \(t(J)=\sum_{b\in J}b\) and \(\mathrm{wt}(J)=r-2t(J)\). The upper and lower unipotent matrices are
\begin{equation}\label{eq:rootblocks}
 U(z)v_J=\sum_{I\subseteq J} z^{t(J)-t(I)}v_I,\qquad
 L(z)v_J=\sum_{I\supseteq J} z^{t(I)-t(J)}v_I.
\end{equation}
These are the tensor product of the natural two-dimensional models twisted by the indicated powers of two. In particular
\begin{equation}\label{eq:smalldim}
 d_r=\dim T(r)=2^{|B(r)|}\le(r+1)^2 .
\end{equation}
For even \(r\), induction gives \(d_r=4d_{(r-2)/2}\le r^2\); for odd \(r\), \(d_r=2d_{(r-1)/2}\le(r+1)^2/2\).

Since \(T_F\) is tilting, it decomposes into \(T(r)\)'s with multiplicities \(b_{N,r}\) for \(0\le r\le N\) of the parity of \(N\). Put \(c_r(z)=\prod_{b\in B(r)}(z^b+z^{-b})\). Their multiplicities are the explicitly computable nonnegative integers obtained by descending subtraction:
\begin{equation}\label{eq:mult}
 b_{N,r}=[z^r]\left((z+z^{-1})^N-\sum_{t>r}b_{N,t}c_t(z)\right).
\end{equation}
Only indicated-parity indices occur. The sum of \(b_{N,r}d_r\) is \(2^N\), so every multiplicity has \(O(N)\) bits.

\begin{corollary}[All binary ranks]\label{cor:binary}
For \(J=\{N-2k:k\in K\}\) and \(H_{t,r}=\Hom_{\mathrm{SL}_2}(T(r),T(t))\),
\[
 A_1(P_K)=A_1(S_K)=A_1(W_K)
 =\sum_{r,t}b_{N,r}b_{N,t}\dim\bigl(H_{t,r}\big|_J\bigr).
\]
The restriction in the last expression means the joint restriction of a single morphism to all the selected weights. This is a polynomial-bit binary rank algorithm for every \(K\).
\end{corollary}
\begin{proof}
Use Lemma~\ref{lem:comm} and the tilting direct-sum decomposition over \(F\). The full endomorphism commutant has independent morphism blocks between each ordered pair of actual copies. Their projected images have disjoint support in the block matrix on every selected weight, yielding the multiplicity factors in the formula. The morphism spaces are computed on the explicit binary models \eqref{eq:rootblocks}: only equal-weight entries are variables, and compare the coefficients of both root-polynomial intertwining equations. The maps preserve torus weights, so restriction is a coordinate projection on their solution space. Rank over \(\F_2\) equals rank after extension to \(F\). Dimensions \eqref{eq:smalldim} and multiplicities \eqref{eq:mult} give polynomial bit complexity. Wedge and sign factors disappear modulo two.
\end{proof}

\subsection{Constructing integral representatives at arbitrary precision}\label{sec:lifts}
The small binary models must not simply be twisted over \(R_a\). We instead lift splitting idempotents. We construct by induction in \(n\), \(0\le n\le N\), a list of graded-free coefficient modules \(L_n(r)\) over \(R_a\), of rank \(d_r\), reducing to \(T(r)\) (after scalar extension), such that
\begin{equation}\label{eq:intdecomp}
 (R_a^2)^{\otimes n}\simeq\bigoplus_r L_n(r)^{\oplus b_{n,r}}.
\end{equation}
All isomorphisms preserve weights and every root coefficient. The explicit representatives, not the original word space or the embeddings into it, are constructed. At \(n=0\) use the trivial module.

At step \(n+1\), tensor each retained representative with the natural two-dimensional module; root coefficients are obtained by polynomial multiplication. The resulting small module \(B\) is a summand of the full \((n+1)\)-fold tensor because its preexisting idempotent tensored with identity is such a summand projector. The reduction of \(B\) is tilting. Its character identifies the indecomposable types by descending subtraction.

\emph{Binary splitting.} Find one occurrence of \(T(t)\) in \(\overline B\) by solving the two graded Hom systems \(\Hom(T(t),\overline B)\) and \(\Hom(\overline B,T(t))\) over \(\F_2\) by coefficient comparison. Over \(F\) it is a direct summand, so some maps \(f,g\) compose to an invertible endomorphism \(gf\) of \(T(t)\). For this indecomposable module the noninvertible endomorphisms are nilpotent by the Fitting decomposition; hence invertibility is detected by the scalar on its one-dimensional highest weight line. That scalar is bilinear in the coefficients of \(f,g\). Since it is nonzero for some pair over \(F\), some pair of binary Hom basis elements gives a nonzero scalar. This finds a split pair already over \(\F_2\). Replacing \(g\) by \((gf)^{-1}g\) gives \(gf=I\), and \(\bar e=fg\) is an appropriate binary idempotent. Repeat on the complement.

\emph{Lifting the split.} The corner property of Lemma~\ref{lem:comm} lifts \(\bar e\) to an intertwiner at precision \(a\). This is algorithmic: for an intertwiner \(X\) modulo \(2^j\), lift it to the next precision by adding \(2^jY\). The residual homogeneous coefficient equations are linear in \(Y\bmod2\). Surjectivity of the corner reduction guarantees solvability for the chosen \(X\) at each step. Binary elimination finds the correction. The resulting \(e\) may only be idempotent modulo two; iterate the polynomial \(e\mapsto3e^2-2e^3\). The new idempotent error is divisible, as an integer polynomial in \(e\), by \((e^2-e)^2\); the new operator also has the same binary reduction. Hence after \(O(\log(a+1))\) iterations it is exactly idempotent over \(R_a\). It remains a graded intertwiner.

To produce explicit free bases of \(\im e\) and \(\im(1-e)\), pick columns of their reduced matrices which form bases of the two binary images, and use the same columns of the original matrices. Their concatenation is invertible over the local ring because its binary reduction is. Each basis vector is homogeneous. Conjugate the coefficient matrices by this change of basis and retain the separate blocks. They still are idempotent summands of the full tensor. Repeat until each reduced summand is indecomposable.

Finally group equal resulting types across the small tensor products. Any two retained modules with the same reduced type have a binary graded intertwining isomorphism by the preceding splitting argument, and it lifts by the corner property (both embed as summands of the same full tensor). The lift has invertible determinant over the local ring and is therefore a graded intertwining isomorphism. Retain one representative of each type, while accumulating all multiplicities weighted by the input multiplicities. This proves \eqref{eq:intdecomp} inductively. There are at most \(n+1\) retained types, each of rank at most \((n+1)^2\). Each temporarily expanded representative has at most twice that rank. An optional graded binary identification with the explicit model \eqref{eq:rootblocks} can be lifted merely as an invertible change of basis; it is not an integral Frobenius-twisted factorization.

\section{Complete dyadic unsigned spectra}\label{sec:unsignedsmith}
Use the representatives of \eqref{eq:intdecomp} at precision \(a\), and let \(H^a_{t,r}\) denote their graded coefficient Hom module. Solve its binary Hom system and lift each basis map by the linear correction procedure of Section~\ref{sec:lifts}, without any idempotent correction. The lifted maps form an \(R_a\)-basis of \(H^a_{t,r}\). To see independence, suppose a nonzero coefficient relation has least coefficient valuation \(j<a\); divide the coefficients by \(2^j\) and reduce the resulting relation modulo two, contradicting binary basis independence. For generation, subtract a lifted combination representing the binary reduction of an arbitrary map. The remaining even map can be divided by 2 as a solution at precision \(a-1\); lift it by the corner property and repeat. Thus basis choice does not affect the resulting image ranks.

By Lemma~\ref{lem:comm}, the full unsigned image over \(R_a\) is the independent block space of the \(H^a_{t,r}\)'s between all ordered copies. Restricting to \(J=\{N-2k:k\in K\}\) gives the actual unsigned image of \(P_K\) at that precision, not its saturation. For every ordered type pair, form a small matrix whose columns are the joint selected-weight entries of the lifted Hom basis. Elimination over \(R_a\) gives the Smith valuations \(<a\) of this matrix: choose an entry of least nonzero 2-valuation, swap it to the leading position, remove its odd unit factor, and clear the corresponding row and column (all entries are divisible by the chosen power). Repeat on the remaining rectangle. A zero direction modulo \(2^a\) is not counted. Multiply every resulting multiplicity by \(b_{N,r}b_{N,t}\) and sum over type pairs. This is valid because the graded change of coordinates preserves each selected grade and the distinct ordered copy-pair projections have disjoint support. Equivalently, compute the image lengths at smaller precisions and use \eqref{eq:lengths}.

There are polynomially many representative constructions: at each \(n\) there are \(O(n)\) types and each small expanded representative has \(O(n^2)\) rank, allowing at most that many splittings. Each Hom between such modules has \(O(N^4)\) variables and \(O(N^5)\) coefficient equations, since each root-polynomial degree is at most \(N\). Finding splitting pairs, lifting at \(a\) successive precisions, graded basis change, and chain-ring elimination use polynomially many bit operations on integers of \(O(a+N)\) bits. The final type pairs number \(O(N^2)\); multiplicities are only scalar weights, not enumerated copies. Thus the precision-\(a\) algorithm of Theorem~\ref{thm:unsigned} is proved.

\begin{proposition}[A precision bound]\label{prop:unsignedcond}
The saturation quotient of \(P_K\) is killed by \((N!)^2\).
\end{proposition}
\begin{proof}
Put \(G=\Sn,\ h=|G|\). For \(K\) empty the claim is trivial. By Young's rule \cite{james}, each rational unsigned \(k\)-subset permutation module is the direct sum of pairwise distinct Specht modules \(S^{(N-j,j)}\), \(0\le j\le\min(k,N-k)\). They are absolutely irreducible; repetitions across selected grades do not give independent group-algebra coordinates. Thus the rational simultaneous image algebra is the product over the union of the occurring irreducibles \(\lambda\), with coherent matrix blocks \(M_\lambda\).

Let \(M\) be integral in this rational image. For each occurring \(\lambda\) choose a grade \(k(\lambda)\) where it occurs. For any one selected grade \(k\) define the integral element
\[
 Z_k(M)=\sum_{g\in G}\tr(M_k P_{g^{-1},k})P_{g,K}\ \in P_K .
\]
The trace coefficient is integral because both matrices are integral in the subset basis. By matrix coefficient orthogonality the action of this element on a block \(\lambda\) present in grade \(k\) is \((h/d_\lambda)M_\lambda\), where \(d_\lambda=\dim S^\lambda\); on absent blocks it is zero. Indeed, expand the trace on each irreducible summand of that grade; Schur orthogonality gives zero for inequivalent summands and \(h/d_\lambda\) times the specified matrix for the unique matching summand. Repeated copies elsewhere act coherently and do not enter this trace.

Symmetric-group characters are integer-valued. The central integral group-ring element \(z_\lambda=d_\lambda\sum_g\chi_\lambda(g^{-1})g\) acts as \(h\) times the \(\lambda\)-central idempotent. Consequently
\[
 \sum_\lambda d_\lambda P_K(z_\lambda) Z_{k(\lambda)}(M)=h^2 M\in P_K .
\]
This gives the assertion. No enumeration of the character sums is needed in the algorithm; the argument only supplies a uniform precision bound.
\end{proof}
Consequently all nonzero Smith valuations at 2 are at most \(2v_2(N!)\). Taking \(a=2v_2(N!)+1\), which is \(O(N+1)\), detects even the last valuation. The total rational rank is the sum of squares of the distinct two-row dimensions in the selected union, and no unseen nonzero terms remain. This completes Theorem~\ref{thm:unsigned}. The argument does not assert that every other prime has trivial Smith component.

\section{The exact signed diagonal model}\label{sec:diagonal}
We prove Theorem~\ref{thm:diagonal} over the integers. Throughout this section signs on output rows are indexed by subset occupancy. Write \(Z_i=I-2D_i\) for the actual coordinate sign flip. We first exhibit an integral representation of the triangle character in the signed group algebra image.

\begin{lemma}[Integral triangle certificate]\label{lem:triangle}
For any three distinct coordinates, the triangle sign of Theorem~\ref{thm:diagonal} lies in the actual \emph{integral} full signed exterior image on all grades simultaneously.
\end{lemma}
\begin{proof}
Work first in three consecutive initial slots, with all four local grades. Their genuine exterior order is denoted by \(\rho_s\), and let \(\tau^s_{ab}=\rho_s((ab))\). Put
\[
 \alpha=\sum_{\pi\in\mathfrak S_3}\operatorname{sgn}(\pi)\rho_s(\pi),
 \quad A_c=I-Z_c=2D_c,\quad e_2=D_1D_2+D_1D_3+D_2D_3 .
\]
There is the following exact operator identity, with \(\{a,b\}=\{1,2,3\}\setminus\{c\}\):
\begin{equation}\label{eq:localidentity}
 \alpha+\sum_{c=1}^3 A_c(\tau^s_{ab}-I)=-2e_2 .
\end{equation}
On grade zero and one the alternator vanishes by an unoccupied-pair transposition, and the occupancy-marked terms vanish since the other two slots are empty. On grade two the diagonal of \(\alpha\) is \(2\): the subset stabilizer consists of identity and the transposition of the two occupied slots, whose alternating sign cancels its exterior sign. For two distinct grade-two subsets their common occupied slot \(c\) is unique and the transposition \(ab\) sends input to output. The two permutations effecting that set map differ by the occupied-pair transposition, so their two alternating-weighted contributions coincide and the off-diagonal entry is \(-2\) times the corresponding entry of \(\tau^s_{ab}\). It cancels with the unique off-diagonal marked term. The marked transpositions have zero diagonal in that grade, while subtracting \(\sum A_c\) gives \(-4\) on the diagonal, leaving \(-2\). On grade three \(\alpha=6I\), every transposition is \(-I\), and the left side is \(6I-12I=-6I\). This proves \eqref{eq:localidentity}.

Thus \(2e_2\) belongs to the integral local signed image, as do
\[
 4D_1D_2D_3=(2D_1)(2e_2)-(2D_1)(2D_2)-(2D_1)(2D_3),\quad
 T_{123}=I-2e_2+4D_1D_2D_3.
\]
The last operator takes values \(+1,+1,-1,-1\) on the four grades, precisely the triangle sign.

For an explicit certificate independent of the block argument, its expansion gives seven terms. A signed permutation is specified by its one-line permutation \(p\) (input to output) and the set of output rows with negative signs. Their coefficients are
\[
\begin{array}{c|c|r}
p&\text{negative output rows}&\text{coefficient}\\\hline
(1,2,3)&\{2\}&1\\
(1,2,3)&\{3\}&1\\
(1,3,2)&\varnothing&-1\\
(2,1,3)&\{1,3\}&-1\\
(2,3,1)&\{1\}&1\\
(3,1,2)&\{1\}&1\\
(3,2,1)&\{1,2\}&-1
\end{array}
\]
The local checker verifies this integer identity on all eight subset columns. Extending the first three slots to \(N\) adds no wedge inversions with later selected slots; conjugation by actual exterior permutation matrices then relabels the diagonal to any triple, since the reordering signs cancel under diagonal conjugation.
\end{proof}

For an edge graph \(H\) on \([N]\), put
\[
 q_H(I)=\sum_{ij\in H}D_i(I)D_j(I)\bmod2,\qquad
 Z_H=\operatorname{diag}((-1)^{q_H(I)}).
\] Edge graphs add by symmetric difference and their sign functions multiply exactly. Let \(\partial H\) be the vector of degree parities in \(\F_2^N\). The image of \(\partial\) is the even-sum vertex space and its kernel is generated by triangles of the complete graph: fix a root, subtract triangles through it to clear edges not incident to it, and zero boundary then forces the remaining star graph to be empty. This also covers \(N<3\) (zero cycle space). Thus every graph sign of zero boundary belongs to \(\Delta_N\). Conversely exponents of its characters consist of a linear term and a graph quadratic term of zero boundary.

Let \(I(\pi)\) be the inversion edge graph of \(\pi^{-1}\) on \emph{output} positions, namely edges \(a<b\) with \(\pi^{-1}(a)>\pi^{-1}(b)\). The wedge sign on an input subset \(J\) equals the inverse inversion count restricted to \(\pi J\). Hence
\[
 \rho_s(\pi)=Z_{I(\pi)}P_\pi .
\]
Take \(x_i=i\bmod2\). Then \(\partial I(\pi)=x+\pi x\): for output position \(a\) with inverse position \(b\), let \(u\) count earlier output positions with inverse position greater than \(b\), and \(v\) count later output positions with inverse position less than \(b\). Counting earlier inverse positions gives \(b-1=a-1-u+v\), so the inversion degree \(u+v\) equals \(a+b\bmod2\).

For \(N\ge1\) put \(\epsilon=\sum_i x_i\bmod2\), choose a fixed graph \(G\) with boundary \(x+\epsilon e_1\) (possible since it has even sum), and let \(Q=Z_G\). This is an integral involutive diagonal matrix acting on the full word space. Then
\begin{equation}\label{eq:gauge}
 Q\rho_s(\pi)Q^{-1}=Z_{I(\pi)+G+\pi G}P_\pi .
\end{equation}
The residual boundary is \(\epsilon(e_1+e_{\pi(1)})\). When \(\epsilon=1\) and \(\pi(1)\ne1\), subtract \(\{1,\pi(1)\}\); the remainder has zero boundary. If \(\epsilon=0\) the residual is already a cycle graph. If \(\pi(1)=1\) and \(\epsilon=1\), an extra \(Z_1\) can be absorbed into \(\Delta_N\). Since \(D_{\pi(1)}P_\pi=P_\pi D_1\), we have exactly
\begin{equation}\label{eq:F}
 Q\rho_s(\pi)Q^{-1}=\delta_\pi F(P_\pi),\quad
 \delta_\pi\in\Delta_N,\qquad F(X)=X-2\epsilon D_1XD_1 .
\end{equation}
The integral involution \(F\) changes the signs of precisely those entries whose input and output both contain coordinate 1 (when \(\epsilon=1\)), and commutes with multiplication on either side by any diagonal matrix. If \(N=0\) use \(Q=F=I\).

\begin{proof}[Proof of Theorem~\ref{thm:diagonal}]
Lemma~\ref{lem:triangle} and the coordinate flips imply that every element of \(\Delta_N\) and its inverse are in the integral signed exterior image algebra. Conjugation by \(Q\) leaves them unchanged. Thus \eqref{eq:F} puts \(F(P_\pi)\) in \(QWQ^{-1}\) after left multiplication by \(\delta_\pi^{-1}\), and every \(\delta F(P_\pi)\) is also there by the algebra property. Conversely every conjugated actual signed permutation is of that form: coordinate signs on the output simply contribute another \(\delta\). Taking integral spans and using \(F(\delta X)=\delta F(X)\) gives \(QWQ^{-1}=F(L)\). Both automorphisms preserve every grade, so the equality restricts to every simultaneous selection \(K\). The ordinary unsigned permutations normalize \(\Delta_N\) by relabelling its generators, hence \(L\) is an algebra stable under their left and right multiplication.
\end{proof}

\section{Local pattern compression at fixed precision}\label{sec:patterns}
Each diagonal generator has form \(I-2f\), where \(f=D_i\) or the zero-one indicator of odd triangle parity (integrally the latter is \(D_iD_j+D_iD_l+D_jD_l-2D_iD_jD_l\)). For \(a\ge1\), the diagonal span over \(R_a\) is exactly the span of
\[
 2^j f_1\cdots f_j,\qquad 0\le j<a,
\]
with each \(f_l\) of one of these two kinds. Expanding a product of the original diagonal signs proves one inclusion after dropping terms of order \(\ge a\); conversely the weighted product is the expansion of \(\prod_l(I-g_l)\) with \(g_l=I-2f_l\). This argument handles repeated and overlapping factors. A product of \(j\) such functions involves at most \(3j\) coordinates. Up to permutation relabelling there are finitely many local patterns depending only on \(j\), not \(N\): for example enumerate all \(j\)-tuples of sets of size one or three on \([3j]\) and discard patterns requiring more than \(N\) distinct coordinates. Place each pattern on the first \(m=\min(N,3(a-1))\) slots, and write \(O_{\mathcal P}\) for its unweighted product operator tensored with identity. For \(j=0\) this is identity. If a local pattern is zero on all local words extendible to every selected grade in \(K\), its contribution to the simultaneous restriction can be omitted. Vanishing on a single selected grade warrants omission only from that individual grade restriction.

Let \(P_a\) be the full unsigned image over \(R_a\). The exact diagonal-enhanced image is the finite sum of module spans
\begin{equation}\label{eq:pattern}
 L\bmod2^a=\sum_{0\le j<a}\ \sum_{\mathcal P} 2^j P_a O_{\mathcal P}P_a .
\end{equation}
One inclusion follows because \(2^jO_{\mathcal P}\) belongs to the diagonal ring and \(L\) is an unsigned permutation bimodule. Conversely each weighted diagonal product is conjugate by an unsigned permutation to a local pattern, and multiplication by any \(P_\pi\) gives the indicated bimodule term. This is a linear span identity; unweighted local indicators have not been independently adjoined.

\begin{proof}[Proof of Theorem~\ref{thm:signedalg}]
By Section~\ref{sec:lifts} decompose the remaining \(N-m\) factors at precision \(a\) into the small integral coefficient representatives \(L_{N-m}(r)\) with multiplicities \(b_r\). Put
\[
 A_r=(R_a^2)^{\otimes m}\otimes L_{N-m}(r).
\]
The full tensor decomposes as \(\bigoplus_r A_r^{\oplus b_r}\), and \(A_r\) has rank at most \(2^m(N+1)^2\). The decomposition concerns only the later factors, so each local \(O_{\mathcal P}\) acts copy-diagonally, by its known local action tensored with identity on each copy. Let \(H^a_{t,r}\) be the small graded coefficient Hom module from \(A_r\) to \(A_t\); compute its basis using the binary Hom lift construction.

By Lemma~\ref{lem:comm} and \eqref{eq:pattern}, the exact image module between a single source and target copy of types \(r,t\) is
\begin{equation}\label{eq:patternblock}
 C^a_{t,r}=\sum_{0\le j<a,\mathcal P}\ \sum_{q:b_q>0}
               2^j H^a_{t,q}O_{\mathcal P,q}H^a_{q,r},
\end{equation}
where the \(j=0\) term is \(H^a_{t,r}\). Matrix multiplication gives containment in this module. For the other inclusion, choose any actual intermediate copy of type \(q\) (hence the condition \(b_q>0\)); put the left and right Hom maps in the corresponding single ordered copy-pair blocks, with all other blocks zero. Each such extended Hom operator is in the actual unsigned commutant. The pattern acts copy-diagonally, so the resulting product has exactly the desired one nonzero block. Independent choices of copy pairs prove the claimed direct-sum structure.

Restrict to the chosen weights \(\{N-2k:k\in K\}\). All factors preserve weights, so restriction commutes with composition; however a single restricted Hom map acts jointly on every selected weight. Distinct ordered copy-pair blocks retain disjoint support. Form the generator matrices of each small restricted module \eqref{eq:patternblock} by composing all pairs of basis elements with each local weighted pattern; bilinearity suffices. Chain-ring elimination on their vectorizations gives the exact valuations \(<a\) or the successive image lengths \eqref{eq:lengths}. Multiply the block counts by \(b_r b_t\) and sum. By Theorem~\ref{thm:diagonal} the result equals the signed exterior Smith counts.

There are \(O(N^3)\) ordered type triples, boundedly many patterns in terms of \(a\) alone, and polynomial-size coefficient systems, product matrices and chain-ring reductions in dimensions at most \(2^{3(a-1)}(N+1)^2\), with root-polynomial degrees at most \(N\). All multiplicities have \(O(N)\) bits. The resulting bit bound is \(f(a)\operatorname{poly}(N,a)\) with polynomial exponent independent of \(a\). This is not a uniform polynomial-in-\(N\) bound when \(a\) grows with \(N\). For the final bounded-degree assertion an elementary bound suffices: for a grade-\(k\) subset \(I_0\), the product of \(I-Z_i=2D_i\) over its occupied coordinates is \(2^k E_{I_0,I_0}\) on that grade; the product of \(I+Z_i=2(1-D_i)\) over its empty coordinates gives \(2^{N-k} E_{I_0,I_0}\). Left multiplication by ordinary exterior permutations transports the output to every other subset up to sign. Thus \(2^s\mathcal M_{\{k\}}\subseteq W_k\) and precision \(a=s+1\) detects every nonzero Smith factor. This requires no earlier conductor result.
\end{proof}

\subsection{The first two layers}
There is a particularly simple form of \eqref{eq:pattern} at precision four. Let \(A_K=P_K\bmod2\), and let \(b_{ijl}\) denote the diagonal triangle parity indicator modulo two. Equations \eqref{eq:half} and \eqref{eq:pattern} and the fact that both automorphisms in Theorem~\ref{thm:diagonal} reduce to identity on binary matrices imply
\begin{equation}\label{eq:second}
 E(W_K)=E(P_K)+
 \sum_i D_i A_K+\sum_{\{i,j,l\}} b_{ijl} A_K .
\end{equation}
All terms are linear spans. Indeed any even lifted image modulo four has an even \(P_K\) term, since all other terms have a factor 2, and the converse lifting is immediate. No injectivity of grade restriction is needed. The formula includes the unsigned vertical half-layer \(E(P_K)\), computed by Theorem~\ref{thm:unsigned}. The right side must be spanned in a common basis, not counted by adding dimensions. The pattern algorithm supplies those common graded blocks over \(R_2\).

For the full set of grades the unsigned span is primitive at 2: Lemma~\ref{lem:unsignedprimitive} in fact shows integral primitivity. Thus the first summand there is \(A=P\bmod2\). For selected grades it need not be so: the group image of the unsigned 2-subsets of four coordinates has rational rank 14 and binary rank 13, as shown below. This illustrates why retaining only full-tensor binary relations does not suffice in general for weight slices.

\section{The sharp simultaneous conductor}\label{sec:conductor}
We prove Theorem~\ref{thm:fullconduct} in the integrally equivalent diagonal model \(L\).

\paragraph{Upper bound.}
Fix a binary word \(I\) of length \(N\). Choose an anchor coordinate \(a\). If its prescribed bit is \(b=1\) use \(I-Z_a=2D_a\); if \(b=0\) use \(I+Z_a=2(1-D_a)\), where the operator \(I\) denotes identity. Pair the remaining \(N-1\) coordinates, leaving one singleton if necessary.

On a pair \(i,j\), conditioned on the anchor bit \(b\), the triangle sign \(T_{aij} Z_i^b Z_j^b\) gives exactly \((-1)^{D_iD_j}\). If the desired pair is \(u,v\in\{0,1\}\), its indicator is the parity polynomial
\[
 (D_i+1-u)(D_j+1-v)
 = D_iD_j+(1-v)D_i+(1-u)D_j+(1-u)(1-v)\pmod2 .
\]
Its sign is obtained on that anchor-conditioned slice by multiplying the previous sign by the indicated linear signs and, if necessary, scalar \(-1\). Hence identity minus that sign is precisely twice the prescribed pair indicator on the anchor slice. Outside the anchor slice its value does not matter because the anchor factor is zero. For a leftover singleton use the coordinate sign directly to obtain twice its prescribed-bit indicator. Multiplying the anchor factor and the \(\lceil(N-1)/2\rceil\) pair/single factors gives exactly
\[
 2^{1+\lceil(N-1)/2\rceil}E_{I,I}
       =2^{\lfloor N/2\rfloor+1}E_{I,I}
\]
on the full word space, not merely in its grade. Every factor lies in the integral diagonal ring. The unsigned group transports each coordinate projector to all matrix units \(E_{I,J}\) of its grade. Thus the displayed scalar times the entire ambient lattice lies in \(L\), proving saturation and the upper bound integrally.

\paragraph{Lower bound.}
Let \(\Lambda\) sum all matrix entries over every grade. On a generator \(\delta P_\pi\) there is one signed nonzero entry per row, so
\[
 \Lambda(\delta P_\pi)=\sum_{z\in\F_2^N}(-1)^{q(z)}
\]
independently of \(\pi\), where \(q\) is its linear-plus-quadratic Boolean exponent. Its quadratic edge graph is a sum of triangles and has zero boundary. The polar form \(\beta\) is alternating and has the nonzero all-ones vector in its radical. Hence its rank \(r\) is even and at most \(N-2\) if \(N>0\) is even, or \(N-1\) if \(N\) is odd. The Gauss-sum size follows by squaring:
\[
 \left(\sum_z(-1)^{q(z)}\right)^2
 =\sum_{z,w}(-1)^{q(z)+q(z+w)}
 =2^N\sum_{w\in\operatorname{rad}\beta}(-1)^{q(w)} .
\]
The last sum is zero or \(2^{N-r}\), since \(q\) restricts to a linear function on the radical. Thus the original sum is zero or \(\pm2^{N-r/2}\), always divisible by \(2^{\lfloor N/2\rfloor+1}\). Since \(\Lambda\) takes value 1 on each elementary matrix, any positive conductor of \(L\) must be divisible by that power. Combining the bounds and the integral equivalence proves Theorem~\ref{thm:fullconduct}. The upper bound also applies to every simultaneous selection by restriction. The trivial \(N=0\) case has one unit factor.

\section{Explicit low-degree multiplicities}\label{sec:low}
The general algorithms above do not require a fixed grade. For individual grades \(s\le3\), however, there are compact closed formulas. We give their derivations and state explicitly the additional inputs from \cite{jeddi}. Write
\[
 d_j=\binom Nj-\binom N{j-1},\qquad
 R_0(N,s)=\sum_{j=0}^s d_j^2-\delta(N,s),
\]
where out-of-range binomial coefficients are zero and
\[
 \delta(N,s)=
 \begin{cases}
 1 & N\text{ even},\ s=2,\\
 (N-2)^2 & N\text{ even},\ s=3,\\
 0 & \text{otherwise}.
 \end{cases}
\]

\begin{theorem}[Low-grade unit and signed factor counts]\label{thm:low}
For \(0\le s\le3\), the common binary rank of \(P_k,S_k,W_k\) is \(R_0(N,s)\). The full signed image has saturation \(\End_\Z(M_k)\), and only factors \(1,2,4\), with multiplicities
\[
 m_0=R_0(N,s),\quad m_2=t(N,s),\quad m_1=\binom Ns^2-m_0-m_2 .
\]
Here \(m_i\) is the multiplicity of \(2^i\), and
\[
t(N,s)=
\begin{cases}
0 & s\le1,\\
0 & s=2,\ N\text{ odd},\\
2N-3 & s=2,\ N\text{ even},\\
2\bigl(\binom{N-1}{3}-(N-1)\bigr) & s=3,\ N\text{ odd},\\
2(df+b-d)+4f-4+d^2 & s=3,\ N\text{ even},
\end{cases}
\]
where in the last line \(d=N-2,\ f=\binom d2,\ b=\binom d3\). In the ordinary exterior image the nonzero factors, for these same low grades only, are \(R_0\) units and \(\binom{N-1}{s}^2+\binom{N-1}{s-1}^2-R_0\) factors 2 when \(N\ge1\). For \(N=0\) there is one unit in degree zero.
\end{theorem}

\subsection{Binary rank calculation}
Work over \(\F_2\), and reduce to \(k=s\) by complement. Denote the subset modules by \(M_j\) also over this field. Write \(z=(1,\ldots,1)\), \(L=\langle z\rangle\subset M_1\), \(H_2=\ker\aug\), and let \(D_j:M_j\to M_{j-1}\) be deletion and \(U_{j-1}=D_j^t\) insertion (only in this subsection these \(D_j\)'s denote incidence operators).

The simultaneous binary image on \(\bigoplus_{j=0}^k M_j\) has dimension \(\sum_{j=0}^k d_j^2\): this is Donkin's co-saturated Young-module annihilator result \cite[Proposition~5.9(i)]{donkin22}, since the partition types \((N-j,j)\), \(0\le j\le k\le N/2\), form a co-saturated set. The dimension in characteristic zero follows from Young's rule and the two-row hook formula. It is not legitimate to apply the co-saturated assertion to a single grade; \cite[Section~7]{donkin22} gives a base-change failure. The loss of dimension on retaining only \(M_k\) is the image of its annihilator on the lower grades. Augmentation onto \(M_0\) is always surjective, so no additional loss arises there. For \(k=0,1\) this suffices.

For \(k=2\), \(D_2\) has image \(H_2\), and \(\ker U_1=L\). An element annihilating \(M_2\) therefore acts on \(M_1\) through \(M_1/H_2\to L\), at most a one-dimensional image. If \(N\) is odd, \(M_1=H_2\oplus L\), and it also kills \(L\) by the trivial action on \(M_0\). If \(N\) is even this loss is attained: let \(J_f\) be the sum of all fixed-point-free involutions. On \(M_1\), \(J_f=I+J\), where \(J\) is the all-one matrix, because the number of matchings containing a specified pair is \((N-3)!!\), odd. On \(M_2\), \(J_f=I\): a fixed pair is internally matched (odd count), disjoint input-output pairs admit two bijections (even count), and overlap one is impossible. Thus \(1+J_f\) kills \(M_2\) and acts \(J\ne0\) on \(M_1\).

For \(k=3\) (thus \(N\ge6\)), incidence from triples to vertices is onto: the differences of triples with common two vertices span \(H_2\) and a triple has odd augmentation. The annihilator of \(M_3\) kills \(M_1\). Also \(\im D_3=\ker D_2=:K_2\), since triangle boundaries span the complete-graph binary cycle space. By the insertion transpose it kills \(K_2\) and its image on \(M_2\) lies in \(K_2^\perp=\im U_1\). It kills \(\im U_1\) and its image also lies in \(K_2\). Compute \(D_2U_1=(N-2)I+J\). For odd \(N\) this is identity on \(H_2\), hence \(M_2=K_2\oplus U_1(H_2)\) and the annihilator kills both. For even \(N\), \(K_2\cap\im U_1=U_1(H_2)\simeq H_2/L\) and \(M_2/(K_2+\im U_1)\simeq H_2/L\) by deletion. Thus the loss is at most \((N-2)^2\).

For even \(N\), to attain this loss, put \(T=\sum_{i<j}(ij)\) in the group algebra. Its action on \(M_j\), plus \(\binom N2 I\), is \(U_{j-1}D_j\): this is the Johnson adjacency with diagonal \(j(N-j)\equiv j\pmod2\) since \(N\) is even. For even \(N\) the matching sum on \(M_3\) is just the Johnson adjacency, since the nonzero counts occur at overlap two; disjoint triples have an even number of bijections and odd overlaps other than two cannot be internally matched. Consequently \(b=T+\binom N2 I+1+J_f\) kills \(M_3,M_1\) and acts as \(U_1D_2\) on \(M_2\), the identity between the quotient and submodule just identified with \(H_2/L\). On that heart \((ij)-I\) acts by the rank-one map with root \(e_i+e_j\) and functional \(x_i+x_j\). The roots and their functionals span the heart and its dual; the radical of the form on \(H_2\) is \(L\). Independent left and right permutation transports of one nonzero rank-one map span its full endomorphism space. Multiplying \(b\) by these group-algebra elements attains exactly the asserted loss. This proves \(R_0\).

\subsection{Balanced-lattice input and the half-even layer}\label{sec:balancedinput}
We record the exact input from the predecessor \cite[Proposition~10.4, Theorem~11.1, Lemma~11.4 and Theorem~13.1]{jeddi}. Let \(C_k\) denote the saturation of \(S_k\) in the ambient exterior matrix lattice. It is the coefficient lattice of the balanced pencil \(B_{\rm bal}\) with \(B_{\rm bal}z=\lambda z\), \(\aug B_{\rm bal}=\lambda\aug\), with integral balanced parameters. It is primitive, and for \(N\ge1\) its rational rank is \(\binom{N-1}{k}^2+\binom{N-1}{k-1}^2\), and its ordinary scalar conductor is \(2^{\lfloor s/2\rfloor}\). The exact signed conductor in one grade is \(1\) when \(s=0\), \(2^{\lceil s/2\rceil}\) for odd \(N\) and \(s>0\), and \(2^{\lfloor s/2\rfloor+1}\) for even \(N\) and \(s>0\), by the cited Theorem~13.1. In particular for \(s\le3\), \(2C_k\subset S_k\) and \(4\mathcal{M}_{\{k\}}\subset W_k\). These input facts are used only for the closed formulas and hook calculations in the present and next sections. They are not needed for the exact signed diagonal reduction or fixed-depth rank algorithm.

In these low grades, writing \(D_i\) again for coordinate occupancy, the identity \(W_k\equiv S_k+2\sum_i D_iS_k\pmod4\) follows by expanding coordinate sign flips. Since \(C_k\) is primitive and \(2C_k\subset S_k\), \(S_k\cap2\mathcal{M}_{\{k\}}=2C_k\). Thus
\begin{equation}\label{eq:lowE}
 E(W_k)=\overline C_k+\sum_iD_i\overline S_k
       =\overline C_k+\overline S_k D_N\overline S_k .
\end{equation}
Bars denote actual reductions in the ambient lattice. The first equality follows by taking the half of any even lift; the converse terms come from the available even lifts. The second follows from conjugating occupancy by coordinate permutations and their multiplication rule. The multiplicity of 4 is its ambient codimension, and the number of unit factors was proved above. Cases with conductor at most 2 need no further calculation. The ordinary low-grade assertion also follows immediately from its conductor and rational rank.

For later use the even adapted integral coefficient description can be spelled out as follows. Localize at 2. For even \(N\), modulo two use the alternating nondegenerate form \(B=I+J\) on the coordinate space, where \(J\) is all ones; its inverse equals itself. Let \(a=z,\ b_0=e_N\), and choose their symplectic complement \(U_1\) of dimension \(d=N-2\). Lift a basis of \(U_1\) to vectors of last coordinate and augmentation zero (both corrections are possible by the residue conditions). Together with \(a,b_0\) these form a basis over \(\Z_{(2)}\). In these coordinates the generic integral balanced matrix has form
\[
 \begin{pmatrix}\lambda&\alpha&R\\0&\lambda-N\alpha&-NR\\0&V&X_0\end{pmatrix}.
\]
In exterior grade \(k=2,3\) use the status order
\[
 U=\ve^kU_1,\quad A=a\wedge\ve^{k-1}U_1,\quad
 B'=b_0\wedge\ve^{k-1}U_1,\quad Z=a\wedge b_0\wedge\ve^{k-2}U_1.
\]
The even adapted coefficient table of \cite{jeddi} gives exactly the independent-block form
\begin{equation}\label{eq:adapted}
 C_k=\left\{\begin{pmatrix}
 X&0&Y&0\\ Z_1&D&E&F\\-NZ_1&0&D-NE&0\\0&NG&G&H
 \end{pmatrix}\right\}.
\end{equation}
The displayed variables range independently over the indicated integral local matrix spaces. Reducing this table is valid because the coefficient lattice is primitive; \(\overline C_k\) has only the repeated block \(D\) tied and otherwise the displayed free residue blocks. This description is also the one used in Section~\ref{sec:hooks}.

\subsection{Even quadratic grade}
For \(N\ge4\) even and \(k=2\), set \(f=\binom d2\); the status sizes are \(f,d,d,1\). Let \(\omega\) be the inverse bivector on \(U_1\) and \(\beta:\ve^2U_1\to\F_2\) its pairing form. In the full space the invariant bivector is \(\omega+a\wedge b_0\), and invariant contraction has coordinates \((\beta,0,0,1)\). Hence \(\overline S_k\) is contained in the subspace of the reduced table satisfying
\[
 X\omega=h\omega,\quad \beta X=h\beta,\quad F=Z_1\omega,\quad G=\beta Y,\quad H=h .
\]
The codimension in \(\overline C_k\) is \(2f+2d-1\): the map \(X\mapsto(X\omega,\beta X)\) has image the one relation \(\beta v=w\omega\), and \(F,G\) supply \(2d\) further conditions. The binary rank just proved makes this precisely \(\rank C_k-R_0(N,2)\). Inclusion plus equal dimensions therefore identifies the actual \(\overline S_k\).

The occupancy \(D_N\) is zero on \(U\), sends \(A\) and \(B'\) into \(B'\) by identity, and is identity on \(Z\), by the last-coordinate covector. For two matrices of the displayed actual type the product in \eqref{eq:lowE} is the sum of outer block products
\[
 \begin{pmatrix}Y_1\\ E_1\\ D_1\\ \beta Y_1\end{pmatrix}
 \begin{pmatrix}Z_{1,2}&D_2&E_2+D_2&Z_{1,2}\omega\end{pmatrix}
 +\begin{pmatrix}0\\ Z_{1,1}\omega\\0\\ h_1\end{pmatrix}
 \begin{pmatrix}0&0&\beta Y_2&h_2\end{pmatrix}.
\]
Here \(Z_{1,l}\) is the \(Z_1\) block of matrix number \(l\); \(D_l\) is its table block, not occupancy. The independent missing quotient cells modulo \(\overline C_k\) are
\[
 UA,\ UZ,\ B'U,\ B'A,\ B'B'-AA,\ B'Z,\ ZU,\ ZA .
\]
The product's quotient satisfies
\[
 B'Z=(B'U)\omega,\qquad ZA=\beta(UA),\qquad \beta(UZ)=(ZU)\omega .
\]
These are \(2d+1\) independent linear conditions, and are sufficient. In turn choose only the independent blocks \(Y_1,D_2\) to span \(UA,ZA\), and \(D_1,Z_{1,2}\) for \(B'U,B'Z\), \(D_1,D_2=E_2\) for \(B'A\) without the diagonal difference, and \(D_1,E_2\) with \(D_2=0\) for that difference. Identity choices or matrix units give each full indicated space independently. Choosing only \(Y_1,Z_{1,2}\) gives \((UZ,ZU)=(K\omega,\beta K)\) with \(K=Y_1 Z_{1,2}\) spanning \(\End(U)\). Every pair satisfying the last scalar relation arises in this manner by prescribing \(K\) on \(\omega\) and its row \(\beta K\) compatibly and extending. No other missing cells arise in these choices. Therefore the codimension is exactly \(2d+1=2N-3\).

\subsection{Odd cubic grade}
Let \(N\ge7\) be odd, \(d=N-1=2m\), \(U_1=\ker\aug\) over \(\F_2\). The dot product restricts to a nondegenerate alternating form, denoted by \(B\) on \(U_1\). The integral splitting into the constant line and augmentation kernel exists at 2 because \(N\) is odd. The saturation for degree three is block diagonal, with full blocks on \(U_3=\ve^3 U_1\) and \(z\wedge U_2\), \(U_2=\ve^2U_1\).

The actual permutation span splits independently on these neighboring degrees. Indeed \(T=\sum_{i<j}(ij)\) acts on \(\ve^j(\ker_\Z\aug)\) as the scalar \(\binom N2-Nj\). To see this over \(\Q\), a transposition differs from identity by the negative rank-one operator \((e_i-e_j)(e_i^*-e_j^*)\), and on an exterior power its difference is the corresponding negative derivation (higher terms vanish by rank one). Summing those operators gives \(N I\) on the augmentation kernel; its induced derivation is \(Nj I\). The scalar identity is integral. Consecutive eigenvalues differ by the odd unit \(N\), so subtracting one and dividing by \(N\) gives the two independent projectors in the local actual order.

Let \(\omega\) be the inverse symplectic bivector and \(\beta\) its contraction functional on \(U_2\). The actual image on \(U_2\) modulo two is
\[
 \mathcal{T}_2=\{X:X\omega=\lambda\omega,\quad \beta X=\lambda\beta
                  \text{ for some }\lambda\}.
\]
Inclusion is by invariance; the right side has dimension \(f^2-2f+2\), \(f=\binom d2\), regardless of whether \(\beta\omega=m\bmod2\) is zero. The degree-one split image on \(U_1\) has dimension \(R_0(N,1)-1=d^2\). Hence the independent split in degree two and the proved binary rank \(R_0(N,2)\) give exactly \(R_0(N,2)-d^2=f^2-2f+2\) for the actual image on \(U_2\). Define \(i:U_1\to U_3,\ i(u)=u\wedge\omega\), and \(c:U_3\to U_1\) by
\[
 c(u\wedge v\wedge w)=B(u,v)w+B(u,w)v+B(v,w)u .
\]
Both are equivariant; in a symplectic pair basis \(i\) is injective, \(c\) surjective, and \(ci=(m-1)I\): a basis singleton can be wedged with a disjoint whole pair and recovered by contraction, and there are \(m-1\) such available pairs. On \(U_3\) the candidate image consists of matrices \(X\) with \(Xi=iH,\ cX=Hc\) for one \(H\). Its dimension is \(d^2+(b-d)^2\), \(b=\binom d3\): if \(ci=1\) split \(i(U_1)\oplus\ker c\), and if \(ci=0\) use successive blocks \(i(U_1)\), a complement inside \(\ker c\), and a section of \(c\); matrices then have form \(\begin{psmallmatrix}H&L&M\\0&J&K\\0&0&H\end{psmallmatrix}\). The dimension of the actual split image, by \(R_0(N,3)\), is exactly this, proving equality.

The off-diagonal components of coordinate occupancy between the two split degrees are wedge by the projected coordinate vectors \(h_i\) and its adjoint contraction; the \(h_i\) span \(U_1\). Hence the cross span in \eqref{eq:lowE} from \(U_2\) to \(U_3\) is exactly the span of \(X(u\wedge \cdot)Y\) with \(X\) in the degree-three image and \(Y\in\mathcal{T}_2\). These maps send \(\omega\) into \(i(U_1)\). Conversely all maps with this property are obtained. If \(m\) is even, \(U_3=i(U_1)\oplus\ker c\) has independent full blocks; on \(U_2\) the line \(\langle\omega\rangle\subseteq\ker\beta\) gives a flag, with arbitrary upper flag blocks and common first/last scalar. A covector nonzero on \(\omega\) generates the entire dual under right multiplication, and one vanishing on \(\omega\) but not on \(\ker\beta\) generates the \(\omega\)-annihilator, by the free upper and middle blocks. Wedge by \(u\) sends \(\omega\) to \(i(u)\), so arbitrary rank-one left maps generate all maps to \(i(U_1)\). Also choose three independent pairwise orthogonal vectors \(u,v,w\) (here \(m\ge4\)); then \(v\wedge w\in\ker\beta\) and \(u\wedge v\wedge w\) is a nonzero vector in \(\ker c\). Project to that block and use a row nonzero on the image to obtain precisely the dual orbit annihilating \(\omega\), generating all maps into \(\ker c\) which kill \(\omega\).

If \(m\) is odd, \(U_2=\langle\omega\rangle\oplus\ker\beta\) splits independently. The line can be isolated and its image varied over \(i(U_1)\). Choose \(u,v,w\) independent with \(B(u,v)=1,\ B(u,w)=B(v,w)=0\); then \(c(u\wedge v\wedge w)=w\ne0\). The triangular block description of the degree-three image shows that the orbit of such a vector spans the full space (use the independent upper-right and middle-right blocks and arbitrary common \(H\)). The independent full block on \(\ker\beta\) therefore gives all maps from that block to \(U_3\). These constructions prove sufficiency in both parities.

The cross constraint \(\omega\mapsto i(U_1)\) imposes \(b-d\) independent equations. The opposite cross span is adjoint to it, because the dot product exterior form on the odd-dimensional split is nondegenerate, the two blocks are orthogonal, and occupancy and the permutation spans are adjoint stable. The diagonal cells are already supplied by \(\overline C_k\) in \eqref{eq:lowE}. Therefore the total codimension is \(2(b-d)\), as asserted.

\subsection{Even cubic grade}
For \(N\ge6\) even use \(d=N-2=2m,\ f=\binom d2,\ b=\binom d3\), and the even adapted status spaces of sizes \(b,f,f,d\). Write \(\omega,\beta\) for the symplectic bivector and contraction on \(\ve^2U_1\) and \(i,c\) for the maps to and from \(\ve^3U_1\) used in the odd case. Again \(i\) is injective, \(c\) surjective, \(ci=(m-1)I,\ \beta\omega=m\bmod2\). These identities hold also when \(d=4\), by the same basis computation. On the full space the invariant bivector is \(\Omega=a\wedge b_0+\omega\). Its wedge and contraction maps between degrees one and three have, in status coordinates, the following particularly simple forms:
\[
 a\mapsto(0,\omega,0,0),\quad b_0\mapsto(0,0,\omega,0),\quad
 w\mapsto(iw,0,0,w),\qquad
 (u,A,B',z')\mapsto(\beta A,\beta B',cu+z').
\]
The rightmost coordinates are in the degree-one basis \((a,b_0,U_1)\). These maps commute with the action of every coordinate permutation by invariance of the full alternating form \(I+J\).

The degree-one balanced residue of a group-algebra element has form
\(\begin{psmallmatrix}r&t&l\\0&r&0\\0&v&J_0\end{psmallmatrix}\).
Commuting the cubic table \eqref{eq:adapted} with the displayed wedge and contraction maps yields the following independent conditions:
\begin{equation}\label{eq:cubicconstraints}
 \begin{gathered}
 Xi=iH,\qquad cX=Hc,\\
 D,E\in\mathcal{T}_2=\{K:K\omega=\lambda\omega,\ \beta K=\lambda\beta
                           \text{ for some }\lambda\},\\
 Y\omega=iv,\quad G=cY+v\beta,\qquad
 \beta Z_1=lc,\quad F=Z_1i+\omega l .
 \end{gathered}
\end{equation}
For clarity, the common scalar for \(D\) is \(r\), for \(E\) it is \(t\), and they are independent. Evaluating the commutation on \(a,b_0,w\) gives \(D\omega=r\omega,\ E\omega=t\omega,\ Xi=iJ_0,\ H=J_0,\ Y\omega=iv,\ G\omega=v,\ Z_1i+F=\omega l\). Contraction on the four status spaces gives \(\beta D=r\beta,\ \beta E=t\beta,\ cX=J_0c,\ \beta Z_1=lc,\ cY+G=v\beta,\ \beta F=l\). The conditions \(G\omega=v,\ \beta F=l\) follow from the other relations since \(ci=(m-1)I\) and \(\beta\omega=m\bmod2\). Thus \eqref{eq:cubicconstraints} indeed contains all required relations, not just some of them.

The candidate dimension is
\begin{equation}\label{eq:cubdim}
 d^2+(b-d)^2+2(f^2-2f+2)+2(bf-b+d).
\end{equation}
The first term pair follows from the split or flag form of the \((X,H)\) constraint, as in the odd case; the next two terms are the \(\mathcal{T}_2\)'s; the \(Y\) condition imposes \(b-d\) linear constraints, \(v,G\) determined, and the same count applies to \(Z_1,l,F\). Here \(\omega,\beta\) are nonzero and \(i,c\) have full indicated rank, so the pairs impose exactly those codimensions. Substitution of the binomial expressions identifies \eqref{eq:cubdim} with \(R_0(N,3)\), already proved. Thus \eqref{eq:cubicconstraints} characterizes the actual binary image by inclusion and dimension.

The occupancy on the special pair has the same form as in degree two. For two matrices in \(\overline S_k\) their product with this occupancy has the form
\[
 \begin{pmatrix}Y_1\\ E_1\\ D_1\\G_1\end{pmatrix}
 \begin{pmatrix}Z_{1,2}&D_2&E_2+D_2&F_2\end{pmatrix}
 +\begin{pmatrix}0\\ F_1\\0\\H_1\end{pmatrix}
 \begin{pmatrix}0&0&G_2&H_2\end{pmatrix}.
\]
In the quotient by \(\overline C_k\) the missing cells are as in the quadratic case. Group them into four pairs or single groups:
\[
 \begin{array}{c|c}
 \text{cells}&\text{constraints}\\\hline
 (UA,ZA)&\text{of \(Y,G\) type in \eqref{eq:cubicconstraints}}\\
 (B'U,B'Z)&\text{of \(Z_1,F\) type}\\
 B'A,\ B'B'-AA&\text{each in }\mathcal{T}_2\\
 (UZ,ZU)=(V_1,V_2)&cV_1=V_2i .
 \end{array}
\]
To verify, the first pair is \((Y_1D_2,G_1D_2)\); \(D_2\) preserves the bivector and functional with common scalar, which gives the advertised relation. The second pair follows from \(D_1Z_{1,2}\) in the same manner. The middle two cells are \(D_1D_2\) and \(D_1(E_2+D_2)+E_1D_2\), in the algebra \(\mathcal{T}_2\). The last pair is \(Y_1 F_2,\ G_1Z_{1,2}\). Put \(K=Y_1Z_{1,2}\), \(A_*=v_1l_2\); the pair becomes \(Ki+iA_*,\ cK+A_*c\). Since \(ci\) is scalar the claimed relation follows.

These constraints are sufficient independently. Choose only \(Y_1\) with paired \(G_1\) and \(D_2=I\) for all of the first pair; only \(D_1=I\) and \(Z_{1,2}\) with paired \(F_2\) for the second. For \(B'A\) choose arbitrary \(D_1\in\mathcal{T}_2,\ D_2=E_2=I,\ E_1=0\); for the diagonal difference choose \(D_1=I,\ E_2\in\mathcal{T}_2,\ D_2=0\). Remaining independent variables are zero in all these choices. Finally choose only \(Y_1,Z_{1,2}\) with \(Y_1\omega=0,\ \beta Z_{1,2}=0\). Their products \(K\) span \(\End(U)\): there exists \(u\in\ker\beta\setminus\langle\omega\rangle\) because \(f\ge6\), and a row annihilating \(\omega\) sending \(u\) to 1, so arbitrary rank-one matrices factor through this intermediate vector. Thus the last pair can be any \((Ki,cK)\). Every pair satisfying \(cV_1=V_2i\) is of this form by prescribing \(K\) on \(i(U_1)\) using \(V_1\), then extending on a complement using the surjectivity of \(c\) to enforce \(cK=V_2\).

The independent codimensions of the four groups are respectively \(df+b-d,\ df+b-d,\ 2(2f-2),\ d^2\). The last count follows from the full ranks of \(c,i\); the others follow from \eqref{eq:cubicconstraints}. Their sum proves the last line of \(t(N,s)\). This completes Theorem~\ref{thm:low} in all dimensions.

\section{Relative neighboring hook ties}\label{sec:hooks}
The preceding sections concern operators on whole exterior or subset grades. A related but distinct question is whether independently attainable endomorphisms on two neighboring integral hook lattices can be attained simultaneously by one group-ring element. We describe the relative quotient, not the full product of endomorphism rings. For \(N\ge2,\ 1\le k<N\), take \(H_\Z=\ker\aug\subseteq\Z^N\), \(X=\ve^kH_\Z,\ Y=\ve^{k-1}H_\Z\). Let \(P_X,P_Y\) denote the separate actual images of \(\Z[\Sn]\) on these lattices, and \(A\subseteq P_X\oplus P_Y\) their simultaneous image. This notation with the letter \(P\) only in this section denotes hook projections, not unsigned subset modules.
\begin{theorem}[Relative hook ties]\label{thm:ties}
The additive group \(G=(P_X\oplus P_Y)/A\) has exact exponent \(N\). At every odd prime \(p\) its primary group is
\[
 (\Z/p^{v_p(N)}\Z)^{\binom{N-2}{k-1}^2}.
\]
For odd \(N\) this gives the full group. For even \(N\), \(G=\Z/N\Z\) when \(s=1\), and the additional complete low-grade formulas are
\[
 \begin{array}{c|c}
 s=2&(\Z/N\Z)^{d^2}\oplus(\Z/2\Z)^{2d+1}\\
 s=3&(\Z/N\Z)^{f^2}\oplus(\Z/2\Z)^{d^2+2fd}
 \end{array}
 \qquad d=N-2,\quad f=\binom d2 .
\]
No closed higher even-\(N\) multiplicity formula is asserted.
\end{theorem}

\subsection{Congruence coordinates and exponent}
Set \(b_0=e_N\), \(z=\sum e_i\), and \(h=z-Nb_0\), primitive in \(H_\Z\). Choose \(H_\Z=\Z h\oplus U_1\) with \(U_1\) of rank \(N-2\). Let \(\phi:Y\to X\) be wedge by \(h\). Over \(\Q\) the exterior degree \(k\) decomposes as \(X_\Q\oplus z\wedge Y_\Q\), with two distinct irreducible rational hooks, so the rational span is the full product of the two matrix algebras. In the integral decomposition \(X\oplus b_0\wedge Y\) the rational pair of endomorphisms \((P,Q)\) acts by
\[
 T(b_0\wedge y)=b_0\wedge Qy+(\phi Q-P\phi)y/N .
\]
Consequently the integral saturation corresponds exactly to integral pairs satisfying \(P\phi\equiv\phi Q\pmod N\). This is the hook congruence closely related to K\"unzer's generic modular morphisms \cite[Section~4.2.1]{kuenzer}; the actual simultaneous image may be smaller. We do not identify the congruence lattice with the actual image at 2 in arbitrary degree.

Let \(w=\binom{N-2}{k-1}\), and use wedge bases so \(\phi\) identifies a \(w\)-dimensional direct summand \(Y_0=\ve^{k-1}U_1\) with \(X_0=h\wedge\ve^{k-1}U_1\), killing the other summand \(Y_1=h\wedge\ve^{k-2}U_1\). Put \(X_1=\ve^kU_1\). The congruence is explicitly
\[
 P_{X_1,X_0}=0,\quad Q_{Y_0,Y_1}=0,\quad
 P_{X_0,X_0}=Q_{Y_0,Y_0}\pmod N .
\]
The first two constraints describe the separate projections of this saturation; only the last ties them. At every odd prime the earlier ordinary conductor \cite[Theorem~11.1]{jeddi} is a local unit, so the saturation is exactly the actual image locally. The relative quotient at odd primes therefore has the stated factors.

For the exact relative exponent, the central transposition sum acts on \(\ve^jH_\Z\) by \(\binom N2-Nj\) as proved above. Subtracting these adjacent scalars gives elements acting as \((NI_X,0)\) or \((0,NI_Y)\) up to sign. Multiply by arbitrary preimages of separate actual elements to obtain \(N(P_X\oplus P_Y)\subseteq A\). Conversely \((I_X,0)\) belongs to the separate product, and \(u(I_X,0)\) can belong to the simultaneous image only if \(u\phi=0\bmod N\), forcing \(N\mid u\) since \(\phi\) has a unit entry. Hence the exact exponent is \(N\). For \(s=1\) one projected order is \(\Z\) on a one-dimensional hook. Its relative quotient is cyclic (every coset can be represented in that factor by subtracting an actual lift of the other), hence \(\Z/N\Z\).

Complementation of the neighboring pair is valid despite the nonunimodular Gram form on \(H_\Z\): the perfect integral exterior pairing \(\ve^jH_\Z\otimes\ve^{N-1-j}H_\Z\to\ve^{N-1}H_\Z\) identifies complementary hook lattices with determinant-twisted integral duals. It interchanges the two adjacent degrees and takes simultaneous and separate group images to transposes of inverse matrices up to a shared sign. It therefore preserves the relative quotient without any Gram determinant inversion.

\subsection{Even low grades}
Now work over \(R=\Z_{(2)}\), with even \(N\), \(k=s=2,3\) and the adapted basis of Section~\ref{sec:balancedinput}. Here \(h=a-Nb_0\), and the two natural projected matrices in the \(h,U_1\) wedge bases of \(X,Y\) obtained from \eqref{eq:adapted} are
\begin{equation}\label{eq:projecthooks}
 P=\begin{pmatrix}X&-NY\\Z_1&D-NE\end{pmatrix},
 \qquad Q=\begin{pmatrix}D&-NF\\-G&H\end{pmatrix}.
\end{equation}
In the following coordinate descriptions, the status label \(A\) means the \(a\)-wedge summand, not the simultaneous order. For \(P\) apply the table to \(U\) and \(A-NB'\). For \(Q\) represent the quotient by \(X\) using \(b_0\wedge Y\) with the second status represented by \(-Z\), and \(A=NB'\) in the quotient. These coordinates incorporate the scaled off-diagonals explicitly. Put \(t=P_{22}-Q_{11}\). The saturation imposes exactly divisibility of \(t\) by \(N\) in the full middle matrix space, then \(E=-t/N\). Since \(2C_k\subset S_k\), the actual simultaneous image is exactly the sublattice of \eqref{eq:adapted} meeting the residue constraints proved in Section~\ref{sec:low}. In particular we must preserve the information of \(t/N\) before reducing modulo two.

For \(k=2\), the separate \(P\)-order in the scaled coordinates has precisely the restriction \(X\bmod2\in\mathcal{T}_2\) of the odd cubic calculation, here defined on \(\ve^2U_1\) using the even adapted symplectic complement; \(Y,Z_1,P_{22}\) are free. To see sufficiency, set \(H,F,G\) to the required residue formulas from \(X,Y,Z_1\) and choose \(D,E\) to match \(P_{22}\). The separate \(Q\)-order has no further restrictions in its scaled coordinates: select \(X=h_0 I\) in the residue for the prescribed scalar \(H=h_0\bmod2\); select \(Y,Z_1\) to give \(G=\beta Y,F=Z_1\omega\), possible since \(\beta,\omega\ne0\); \(D,E\) are free. Fixed projected coefficients are retained exactly and all unconstrained complementary entries can be lifted arbitrarily from their residue. Necessity follows directly from the quadratic constraints. The additive map on the product of these actual orders
\[
 (P,Q)\longmapsto
 (t\bmod N\operatorname{Mat}_d(R),\
 H-h_0(X),\ F-Z_1\omega,\ G-\beta Y \bmod2)
\]
is onto \((R/NR)^{d^2}\oplus\F_2^{1+2d}\), since \(P_{22},Q_{11}\) are free and the remaining coordinates are independently varied using \(H,F,G\) of \(Q\). Here \(h_0(X)\) is the common scalar of the residue \(X\). The kernel imposes precisely the saturation congruence and the quadratic binary constraints; \(E=-t/N\) is unrestricted. This proves the claimed 2-primary quotient in quadratic grade, and the odd components already established finish that case by the Chinese remainder theorem.

For \(k=3\) put \(L_2\) equal to the inverse image of the algebra \(\mathcal{T}_2\) from \eqref{eq:cubicconstraints} in \(\operatorname{Mat}_f(R)\); it is a free full-rank \(R\)-lattice. The scaled \(P\)-order is described by the conditions on \(X,Y,Z_1\) in \eqref{eq:cubicconstraints} (its paired \(H,F,G\) are determined in the residue), and \(P_{22}\in L_2\). The \(Q\)-order has only \(Q_{11}\in L_2\); \(H,F,G\) are free. Here is the verification of sufficiency. Given \(P\), choose \(E=0\) and \(D=P_{22}\), and choose \(H,F,G\) by the residue formulas. For a prescribed \(Q\), choose \(E=0\); the split/flag description permits every prescribed residue \(H\) in the \(X,H\) compatibility condition. For prescribed \(F\), let \(l=\beta F\), prescribe \(Z_1 i=F+\omega l\); this is consistent with \(\beta Z_1=lc\) since \(\beta(F+\omega l)=(1+m)l=lci\). Extend over a complement of \(i(U_1)\) using the surjectivity of the nonzero row \(\beta\). For \(G\), take \(v=G\omega\) and prescribe \(cY=G+v\beta,\ Y\omega=iv\); again compatibility follows from \(ci=m-1\), and extension uses surjectivity of \(c\). Thus complementary entries can be lifted with the required residues while keeping the prescribed projected coefficients exactly. Necessity is direct from \eqref{eq:cubicconstraints}.

For pairs in these actual separate orders \(t\in L_2\), and the simultaneous condition requires \(t\in NL_2\), not just \(t\equiv0\bmod N\operatorname{Mat}_f(R)\), because \(E=-t/N\) must reduce into \(\mathcal{T}_2\). The other conditions are independent of \(t\). Define the homomorphism
\[
 (P,Q)\longmapsto
 \left(t\bmod NL_2,\ H-H(X),\ F-F(Z_1),\ G-G(Y)\bmod2\right).
\]
Here \(H(X),F(Z_1),G(Y)\) are the unique linear residue functions in \eqref{eq:cubicconstraints}. It is surjective: \(P_{22},Q_{11}\) vary freely in \(L_2\), and \(H,F,G\) of \(Q\) are independent from them. Its kernel is exactly the actual simultaneous order, by the congruence with \(E\) divided before reduction and the remaining binary conditions. Therefore the 2-primary quotient is \(L_2/NL_2\oplus\F_2^{d^2+2fd}\). Since \(L_2\) is free of rank \(f^2\), its first summand is intrinsically \((R/NR)^{f^2}\), regardless of the possibly nonprimitive embedding in the full matrix space. Combining odd primary parts proves Theorem~\ref{thm:ties}.

\section{Reproduction, examples, and limits}
The algorithms and proofs distinguish simultaneous selections, unsigned subset images, and ordinary and signed exterior images. Some exact counts illustrate the differences. For \(N=8,k=4\), the unsigned dyadic multiplicities are \(1233,196,1\) at valuations \(0,1,2\), whereas the signed exterior multiplicities are \(1233,2421,1217,29\) at valuations \(0,1,2,3\). For \(N=9,k=4\), the unsigned multiplicities are \(4861,1\), while the signed multiplicities are \(4861,10146,869\) at valuations \(0,1,2\), the last by the earlier conductor 4. For \(N=32,k=16\), the binary unit count is \(43{,}089{,}843{,}944{,}567{,}113\), obtained without enumerating the \(601{,}080{,}390\) subsets. These are computations of the proved formulas, not proofs by finite extrapolation.

For the full signed simultaneous image at \(N=6\), cumulative counts \(A_j\), \(j=1,\ldots,5\), are \(132,539,868,923,924\), illustrating the sharp simultaneous conductor 16 rather than the individual-degree conductor. For \(N=8,k=4\), the signed cumulative counts through precision four are \(1233,3654,4871,4900\), independently reproduced both from actual exterior signed matrices and from diagonal-enhanced unsigned matrices. All counts concern image ranks in the specified ambient lattices.

The Version~1 companion archive \texttt{dyadic-smith-review-companion.zip} contains the actual Python checkers and their archived result logs, a checksum manifest, a dependency locator, and the exact published version-2 PDF and source archive of \cite{jeddi}. The Version~2 companion supplies the additional exact source notes, scripts, archived results, manifest, and their dependency versions; no access to the development repository is needed. The Version~1 scripts include:
\begin{itemize}
\item literal signed/exterior-group word closure modulo small powers, with separate binary and even pivots, and separately projected hook-order controls;
\item \texttt{all-grade-binary-ranks.py}, implementing the binary weighted-slot ranks, compared with actual permutation-word spans and noncrossing bracket matrix ranks;
\item \texttt{integral-lifts-signed-gauge.py}, implementing the small integral splitting, lifted Hom and image-rank computations, compared with exact unsigned and signed mod-four closure, literal all-permutation unsigned high-precision matrices and independently packed higher-precision closure;
\item \texttt{fixed-depth-signed-diagonal.py}, implementing the new local pattern algorithm and comparing with direct signed-group and diagonal-model closure over finite rings. The seven-term integral triangle certificate is also evaluated on all eight local subset columns.
\end{itemize}
For example, the last suite has 84 compressed comparisons against exact finite group-image closure, and 16 independent actual/model closures (100 runs, 159146 generator attempts). It includes precision-four individual and simultaneous small examples, complete full simultaneous conductor comparisons at \(N=1,\ldots,6\), and a genuinely compressed precision-three computation at \(N=9,k=2\) using four local slots and several retained integral tilting types. The preceding integral-lift suite has 92 actual modulo-four comparisons (164670 attempts), 23 full-precision unsigned checks using 4204 literal permutation matrices, and a modulus-eight \(N=8,k=4\) exact unsigned packed-image check. These finite checks support the mathematical proof. They do not substitute for it. Earlier low-degree and hook checks use actual orbit generators and do not assume the balanced formulas in their construction.

As a practical fallback, for a given finite precision \(a\) one can generate an actual image without enumerating the entire group: start with identity, accept a group matrix only if it enlarges the currently generated finite module, and propagate each accepted matrix by the adjacent generators (and a coordinate flip for the signed group). At termination the span contains identity and is generator-stable, so contains every group element; all retained matrices were actual generators. At most \(a\) times the ambient coordinate rank many enlargements can occur. Exact length is calculated by modular pivots and \eqref{eq:lengths}. This fallback is polynomial in the explicitly represented exterior-space dimensions, which can be exponential in \(N\). It is distinct from the compressed fixed-depth theorem.

Version~2 resolves the uniform algorithmic and full simultaneous spectrum questions stated in Section~\ref{sec:v2overview}. Closed arbitrary sparse multiplicities and noncentral elementary relative tie multiplicities remain separate problems. The paper does not classify the full integral symmetric-group algebra, arbitrary Specht Gram matrices, or general Specht orders.

\clearpage
\section{Constructive compact lifts in natural coordinates}\label{sec:v3tt}
The spectra in Version~2 concern the image of the group algebra as a lattice.
A different problem is to recognize an operator given by a compressed
tensor train and to construct an actual group-algebra preimage, rather than a matrix in the
rational saturation. We resolve this for the ordinary exterior order and all five signed
coordinate-permutation families. Throughout this section the input is a raw operator
tensor train (TT), with target and source slots in their natural physical orders,
read in any shuffle preserving both orders. Either physical order can be
read from the end. We allow all simultaneous grade masks; unselected coordinates
are ignored. The complexity counts explicitly stored train cores and integer
coefficient bits, as well as \(N\) and \(\log m\). A preimage is an arithmetic
circuit over \(\Z[G]\) with actual group elements, integer scalars, addition and
multiplication as gates; its expanded support need not be small.

For a signed permutation write \(\epsilon\) for the product of signs
and \(\pi\) for its underlying permutation. Besides \(W_N\), define
\[
 W_N^+=\ker(\epsilon\operatorname{sgn}\pi),\quad
 D_N=\ker\epsilon,\quad F_N=\ker\operatorname{sgn}\pi,\quad
 C_N=D_N\cap F_N.
\]
We use the ordinary exterior image of \(\mathfrak S_N\), not the unsigned
subset image, in the next theorem.

\begin{theorem}\label{thm:v3tt}
For each of these six families, every simultaneous grade mask and every
positive modulus \(m\), recognition of raw natural-coordinate TT residue
actions and construction of a matching integral group-ring arithmetic
circuit are deterministic polynomial-bit procedures in the above model.
The complete nonzero integral Smith spectrum, with multiplicities in
binary notation, is also deterministic polynomial-bit computable in \(N\).
No factorization of \(m\), expansion into individual words, or group-ring
division is required.
\end{theorem}

\subsection{Actual corners and deterministic splitting}
The actual finite-image recursion of Appendix~\ref{proof:ordinary}
is particularly useful because it retains witnesses. At a prime-power
precision \(p^a\), write \(R=\Z/p^a\Z\).
Prepend one coordinate at each step. A parent block is the tensor product of
the new slot and a small reference block from the previous suffix.
Actual idempotents of the suffix order give its supported projections and
actual equivalent-copy transfers. A new local generator acts through
at most a fixed number of the most recently prepended slots:
a super-swap, a coordinate flip, or a product of two such local operations.
For \(F_N,C_N\) it is a boundary three-cycle, together with a single
or pair sign flip respectively; the individual transpositions are not
permitted witnesses in those two families. These moves generate the
respective groups (the adjacent three-cycles generate the alternating
group, and conjugation transports the allowed flips). In \(W_N^+\) use
determinant-positive signed swaps, and in \(D_N\) a boundary pair flip
together with ordinary swaps. Small initial suffixes can be computed
by literal group enumeration.

Sandwich each local generator by actual parent projections, using the
previous two suffix levels for the three-cycle. Transport every resulting
subblock by supported equivalent-copy maps to a reference pair.
Close the resulting typed rectangular modules under sums and compatible
products. Every admitted column has an independently supported witness:
multiply through one existing intermediate copy for each product.
Conversely these independent modules form an algebra containing the
entire old subgroup and the new generator. Thus they give the actual image,
not just its reduction or rational completion. At each successful
enlargement the sum of the base-\(p\) logarithms of module cardinalities
increases by at least one, bounded by \(a\) times the sum of the small
coordinate dimensions. This gives a polynomial procedure whenever the
number and ranks of reference types are polynomial. The latter condition
holds in characteristic two for the ordinary and the first three signed
families by the binary argument in Appendix~\ref{proof:ordinary} and
Appendix~\ref{proof:orientation}. For the alternating families we give
the additional argument.

Over an algebraic closure of \(\F_2\), the binary permutation module has
at most \(N+1\) composition types, with each multiplicity at most
\((N+1)^2\); this follows by Schur--Weyl duality and the rank-one
tilting dimension bound. For an index-two normal subgroup \(H\) of
\(\mathfrak S_N\), restriction of a simple is semisimple (its socle is
nonzero and invariant under the large group). Its constituents form one
conjugacy orbit of size at most two. If a simple \(T\) of \(H\) occurs
in a restriction, the original simple is a quotient of
\(\operatorname{Ind}_H^{\mathfrak S_N}T\) by reciprocity. The latter
has dimension \(2\dim T\), so at most two different relevant simples,
and each restriction multiplicity is at most two. Consequently the
restriction has at most \(2(N+1)\) composition types and any multiplicity
is at most \(4(N+1)^2\). The extra factor two for a nonsplit primitive
over \(\F_2\) can be justified without assuming the alternating image
is split: the simple division field of a type in an absolutely split
degree-two restriction has degree at most two, by the conjugate
constituent bound over each original split symmetric-group type.
Equivalently, if one does not use this sharper bound, the degree is
at most the total number \(2(N+1)\) of absolute types, since the finite
field quotient splits into that many distinct primitive types after base
extension. Either bound suffices for polynomial smallness. For any
split finite algebra the dimension of a primitive-idempotent image
is exactly the multiplicity of the corresponding simple in the
module: the exact functor given by the idempotent has dimension one
on that simple and zero on the others. This also establishes the
needed polynomial reference ranks for the raw alternating binary image.

Here is deterministic primitive extraction, valid even for nonsplit
factors. Reduce an actual corner generator list modulo \(p\); row-solve
a matrix basis \(B_1,\ldots,B_h\). Express every \(B_iB_j\) in that
basis and express the corner identity. This is a polynomial-size
finite-field algebra presentation (at most the square of the reference
rank many basis elements). Proposition~11 of Chistov--Ivanyos--Karpinski
\cite{cik} produces primitive orthogonal idempotents deterministically
in time polynomial in the input size and the characteristic. At \(p=2\)
this is a polynomial step. No quotient of an unsaturated order by its
abstract ideal \(pA\) is used: it is the raw matrix image that is split.

Lift each binary idempotent by a row solve in the actual columns and improve
the lift by \(E\longmapsto 3E^2-2E^3\). The idempotency defect is squared
up to a polynomial factor, while the initial reduction is unchanged.
Lift the remaining idempotents in the successive complementary corners.
They are exactly orthogonal and sum to the identity at precision \(p^a\).
Choose independent columns of the idempotent modulo \(p\) as coordinate
bases for its free image; Nakayama's lemma and the orthogonal splitting
give the desired invertible basis over \(R\).
These coordinate matrices are computational data only, not group-ring seeds.

For primitive \(e,f\) of equal rank, compute actual bases for
\(fAe,eAf\) modulo \(p\). If equivalent, there exist \(u,v\) with
\(vu=e\). The radical of the local corner \(eAe\) is linear, so at
least one pair of basis maps \(U,V\) has product \(VU\) a unit.
Conversely invertibility of \(VU\) implies equivalence between equal
free ranks. Lift those opposing maps in the actual projected modules.
Lift the inverse of \(\overline{VU}\) to \(H\) in the source corner.
Then
\[
 Q=\sum_{j=0}^{a-1}(e-HVU)^j,\qquad
 T=QHV,\qquad TU=e,\quad UT=f.
\]
Here the zeroth power is \(e\); \(HVU\equiv e\pmod p\) is essential.
The argument does not require the residue division field to have
dimension one. In particular a genuine \(\F_4\) corner occurs in the
binary image of \(C_3\). This correction also explains why taking a
geometric inverse of an arbitrary residue unit without first normalizing
it would be invalid.

All operations append witnessed arithmetic gates, shared in a directed
acyclic graph. Let \(U_e,V_e\) denote forward and reverse actual
reference-child maps and \(U_\gamma,V_\gamma\) reference-copy maps
on a path. Successive compositions are
\[
 U_{\gamma e}=\operatorname{emb}(U_\gamma)U_e,\qquad
 V_{\gamma e}=V_e\operatorname{emb}(V_\gamma).
\]
They preserve grades; full path pairs therefore have independently
supported actual blocks. Multiplicity counts of paths are calculated
by a finite type recurrence. Project the terminal small matrix module
to the selected grades, then perform chain-ring Smith elimination,
retaining witnesses for each nonzero pivot and zero-test rows.
These weighted small pivots give the projected image cardinalities
and hence the multiplicities by \eqref{eq:lengths}. The group order
bounds the required precision at every prime by
Theorem~\ref{thm:v3conductor} below.

\subsection{The odd-residue supported tables}
For clarity the signed odd-residue construction can be performed
in \(R=\Z/m\Z\) with \(m\) odd, not necessarily a prime power.
All halves in the following formulas are implemented by integer
representatives of the inverse of 2 in \(R\).
Write \(f_i\) for a coordinate sign flip. For \(W_N,F_N\), an
occupation word \(X\) on a processed suffix is isolated by
\[
 P_X=\prod_i\frac{1+(-1)^{1_{i\in X}}f_i}{2}.
\]
For \(W_N\), signed-normalized permutation transfers supply every
within-grade pair. For \(F_N\) a contiguous suffix of size at least
three suffices: for two equally sized subsets, adjust a matching
permutation by transposing two source occupied or two source vacant
slots if necessary to ensure even parity. Normalize its wedge sign
by the scalar \(\pm1\). Begin with a three-slot bank; this avoids
the false assertion that the alternating group on two slots is
transitive on singleton words. At every later prepending step one
canonical reference of each grade suffices: take the last \(j\)
occupied slots for grade \(j\), transport it to the reference
child, and project its source. Composing with the reverse normalized
permutation gives actual opposing supported identities. Degrees
must match, and each permitted scalar entry has a unit pivot.

For the determinant-positive \(W_N^+\), the individual even flips
give relative occupation projectors
\[
 P_r=\prod_{i\ne h}\frac{1+(-1)^{r_i} f_hf_i}{2},
\]
where the anchor \(h=N\) is processed first and
\(r_i=x_i\mathbin{\mathrm{xor}}x_h\).
Use the same projectors for \(D_N\) and \(C_N\).
Each copy has two complementary channels with representative
\(I\) of anchor bit zero, using basis \((e_I,*e_I)\).
Here
\[
 *e_I=\sigma(I)e_{I^c},\quad
 \sigma(I)=(-1)^{\sum_{i\in I}i-|I|(|I|+1)/2},\qquad
 *^2|_{\wedge^j}=(-1)^{j(N-j)}.
\]
For \(W_N^+\), choose a transporting permutation and correct its determinant
by a permitted sign choice on one coordinate; it acts on both channels
by Hodge covariance. For \(C_N\) use the even-permutation argument on a
bank of three tail slots, fixing the anchor. All signs may be positive.
Both groups commute with \(*\); the only possible reference blocks
from source representative grade \(u\) to target \(t\) are
\[
 \begin{array}{c|c}
 t=u&I_2\\
 t=N-u&\begin{pmatrix}0&(-1)^{t(N-t)}\\1&0\end{pmatrix}.
 \end{array}
\]
At the central grade both occur, independently. Choose a full even
permutation for \(C_N\) sending the source representative to the target
or its complement, normalize the first column by a sign and multiply
by the source projector. The Hodge relation forces the other column.
The same reasoning uses determinant-corrected permutations for \(W_N^+\).
All nonzero projected columns retain unit pivots.
In \(D_N\), where odd permutations anticommute with Hodge,
a stabilizing transposition on two occupied or two vacant slots
changes the relative sign of the two channels. Combining its action
with the first channel's normalized identity isolates the two channels
by a half-sum and half-difference. Size at least three suffices;
use a three-slot bank for the full suffix and anchor-relative transfers
with the same parity correction. Thus the raw grade-diagonal blocks
are unrestricted in this case as in \(W_N\); in bounded small dimensions
use literal matrices instead. In all cases there are polynomially
many reference-edge templates, each using a polynomial-size projector
and group element. The ordinary exterior odd-residue affine table is
the table of Appendix~\ref{proof:ordinary}, with the middle linked
cell kept intact, including when \(N\) is a nonunit.

\subsection{A division-free train-to-witness transformation}
We give details of the common extraction step, since a coordinate
recognition algorithm alone does not construct an integral preimage.
Contraction with the small inclusion/projection transition matrices
on each side produces a coefficient automaton whose labels are
actual typed copy-path edges. Its states retain both reference types,
processed slot counts, local coordinate indices, total grade data,
and the two TT bonds. For the odd Hodge table retain two anchor
bits as channels, buffer the initial three tail bits on each side,
and contract a physical bit \(r_i\mathbin{\mathrm{xor}}\alpha\)
in anchor channel \(\alpha\). The local sign
\((-1)^{\alpha i r_i}\), followed by terminal factor
\((-1)^{\alpha j(j+1)/2}\), gives exactly the Hodge basis change.
Only a constant number of extra bits are buffered when the two
chains start or finish their banks at different steps.
All transitions are linear; asynchronous order-preserving shuffles
do not increase these state counts beyond polynomial bounds.

At each typed state compute the inverse image in \(\Z^d\) of the
module of all reachable modular coefficient vectors. Initialize
with the initial vector and \(m\Z^d\). For each edge multiply the
source lattice basis by its linear transition, combine from all
predecessors and adjoin \(m\Z^d\); Hermite normal form (HNF) gives
a basis. Induction on the acyclic state graph proves equality
with the reachable span, not just containment. The basis has
polynomial bit size because the lattice contains \(m\Z^d\).
Express each edge in these integral lattice bases. Terminal
zero-test functionals must vanish modulo \(m\); a pivot functional
with divisor \(d_0\mid m\) must give multiples of \(d_0\).
These conditions are tested on the lattice basis. If a terminal
functional is compatible, divide its integer values on that basis
by \(d_0\) offline. Every path then has the correct quotient
coefficient modulo \(m/d_0\), independently of the representative.
Multiply the resulting linear coefficient recurrence by the
actual witnessed pivot preimage. Dynamic programming in the
same typed graph sums the resulting witnesses, attaching target
transfers on the left and source reverse transfers on the right,
in the path orders displayed above. It uses only integer coefficients,
supported group-ring circuits, additions and products. In particular
there is no division of a group-ring element by a nonunit.
For odd unit pivots ordinary Euclidean inverses suffice. At the
small exceptional sizes solve the actual finite matrix column
module with HNF. Finally split off the power of 2 in \(m\) and
combine the two residue circuits by integral CRT selectors.
This proves Theorem~\ref{thm:v3tt}.

\clearpage
\section{Ordinary multigraded tensor-word orders}\label{sec:v3words}
Fix an alphabet size \(q\ge2\), independent of \(N\).
Let \(V_\eta\) be the free module on words of content
\(\eta=(\eta_1,\ldots,\eta_q)\), \(\sum_i\eta_i=N\),
under ordinary place permutations. For a content mask \(K\), write
\[
 V_K=\bigoplus_{\eta\in K}V_\eta,\qquad
 A_K=\rho_K(\Z[\mathfrak S_N]),\qquad
 T_K=\bigoplus_{\eta\in K}\End_\Z(V_\eta).
\]
The word spaces are unsigned; they are not higher-alphabet exterior
powers. Inputs and circuits have the natural-coordinate model of
Section~\ref{sec:v3tt}. All powers of complexity here may depend on fixed
\(q\). In general there is no rank-one tilting dimension bound in higher rank
\cite[Remark~2D.1]{cot}; the following separate regimes avoid assuming one.

\begin{theorem}[Universal saturation conductor]\label{thm:v3conductor}
For any finite group \(G\) acting integrally on a finite-rank free
lattice \(P\), the saturation quotient of its integral image is killed
by \(|G|\). In particular all nonzero integral Smith factors of \(A_K\)
divide \(N!\).
\end{theorem}
\begin{proof}
For integral \(X\) in the rational image choose \(a\in\Q[G]\) mapping
to \(X\) in the complementary two-sided direct factor of the kernel,
using semisimplicity over \(\Q\). Its coefficients satisfy
\[
 |G|a_g=\tr_{\Q[G]}(L_{ag^{-1}}).
\]
After extending to \(\mathbb C\), the regular module is the direct sum
of \(d_\lambda\) copies of each irreducible of dimension \(d_\lambda\).
The absent components of \(a\) vanish; for a present component choose
one invariant copy in \(P_\mathbb C\).
The restriction of \(X\rho(g^{-1})\) to this copy has only eigenvalues
of the ambient integral matrix. Thus its trace is an algebraic integer.
The regular trace is a sum of these traces weighted by the integers
\(d_\lambda\), regardless of multiplicities in \(P\). It is rational
and hence integral. Therefore \(|G|a\in\Z[G]\). This proves the claimed
containment without any integral central projector or modular
semisimplicity assumption.
\end{proof}

\subsection{Good residues and co-saturated masks}
Write \(\sigma\) for the sorted types of \(K\) and \(\widehat\sigma\)
for its closure under merging any collection of parts.
A set of partitions is co-saturated when it contains every partition
dominating each of its members. Let \(\mathcal H\) denote the dominance
upper hull of \(\sigma\).

\begin{theorem}\label{thm:v3wordgood}
For arbitrary \(K\), recognition and unscaled circuit lifting are
deterministic polynomial-bit if \(\gcd(m,N!)=1\).
If \(\widehat\sigma\) is co-saturated, recognition is polynomial-bit
at every modulus, and the complete nonzero integral Smith spectrum
consists of \(\sum_{\lambda\in\mathcal H}(f^\lambda)^2\) units, where
\(f^\lambda\) is the ordinary tableau count.
\end{theorem}
\begin{proof}
For the good-residue assertion, use the standard Young branching
over \(\Z[1/N!]\). On a suffix tableau path of shape \(\mu\), the
Jucys--Murphy element \(J_s=\sum_{i<s}(i\,s)\) has eigenvalues the
contents of the addable boxes. Interpolate the child idempotents
using their distinct differences (nonzero integers of magnitude
at most \(s\)); all denominators are units. The rank of a primitive
reference space is the dimension of the associated rational
\(\mathrm{GL}_q\) module, polynomial by the Weyl dimension formula
for fixed \(q\). These idempotents act on free direct summands over
\(\Z[1/N!]\), and then over every good residue ring with the same ranks.
Their matrices on a reference parent can be calculated locally:
if \(i_\mu,p_\mu\) are the preceding child inclusion and projection,
then on the enlarged ancestor with boundary swap \(T\),
\[
 (1\otimes p_\mu)
 [T(1\otimes J_{s-1})T+T](1\otimes i_\mu)
\]
is the new small \(J_s\) matrix, by the group identity
\(J_s=TJ_{s-1}T+T\). The interpolation polynomials are actual
witnesses. The computational free bases can be extracted without
factoring a good composite modulus: if unit-pivot row/column
elimination stops, an entry whose divisibility differs across
prime components gives a proper saturated gcd split, computed
by repeated squaring and gcd with the modulus. Recurse on the
coprime factors and combine the bases by CRT (the ranks agree).
If no such split or unit is available, all residual entries
vanish in all residue fields; constant free rank forces the
remaining summand to be zero. There are at most \(\log_2 m\)
splitting leaves.

Two distinct predecessors of \(\lambda\) have a common ancestor
obtained by removing both corner boxes. If the box contents differ
by \(d\), the two paths \(e_A,e_B\) through that ancestor satisfy
\[
 e_ATe_BTe_A=(1-d^{-2})e_A,\qquad
 e_BTe_ATe_B=(1-d^{-2})e_B .
\]
Indeed \(TJ_s-J_{s-1}T=1\) gives the diagonal entries \(1/d,-1/d\);
expand \(T^2=1\) on the two paths. Here \(2\le |d|\le s-1\),
so the scalar is a unit. The normalized opposing maps, transported
from the common ancestor by previous actual transfers, identify
same-shape child copies from different parent shapes.
All matrices needed for this operation lie in a two-slot enlargement
of a polynomial-size reference. The terminal image between equal
reference shapes is their common scalar identity (by characteristic-zero
Schur--Weyl duality and the actual matrix units over \(\Z[1/N!]\));
different shapes are forbidden. For any selected grades the nonempty
projected identity retains a unit pivot. The path-lattice algorithm
of Section~\ref{sec:v3tt} therefore proves recognition and constructs
an exact residue preimage.

For the second assertion apply Donkin \cite[Proposition~5.9 and
Corollary~5.10]{donkin22} at parameter 1, Dedekind base \(\Z\),
to the Young permutation module \(V_K\).
Its coarsening closure is precisely the hypothesis of that theorem,
which gives base change of annihilators and double centralizers.
Thus its actual image over every commutative residue ring equals
the bicommutant; the dimensions over every field equal the
characteristic-zero rank. This rank is the stated sum by Young's
rule and the hook-length formula. Equal rank in every residue
field implies that no nonzero Smith factor has a prime divisor.

The centralizer has a free basis of rectangular contingency-orbit
matrices \(B_C\): entry \((x,y)\) is 1 exactly when the joint-letter
counts form a fixed \(q\times q\) table \(C\).
Indeed invariance under simultaneous permutations is precisely
constancy on these orbits, over every ring.
Each \(B_C\) is a polynomial-state counting automaton, and
the number of tables is polynomial. Contract each commutator
with the supplied TT, testing zero by the reachable lattice
of coefficient vectors. In an asynchronous shuffle, a left
composition is read by summing the hidden source letter at
each target-slot event; the contingency counters advance on that
side only. The analogous right composition advances on source
events. Thus no distant physical slots need be buffered.
This gives a polynomial-bit decision procedure; it alone does
not construct an unscaled preimage at bad moduli.
\end{proof}

\subsection{Rank-free scaled lifting}
If \(\sigma\) itself is co-saturated, it equals the set of rational
simple types. Choose one representative \(\eta\) per type. By unitriangularity
of the Kostka matrix in dominance order, integers \(a_\eta\) can be
computed by back-substitution from
\[
 \sum_\eta K_{\lambda,\eta}a_\eta=f^\lambda.
\]
There are polynomially many types and the Kostka entries are computable
by enumeration of interlacing arrays of fixed height \(q\).
For a rationally actual integral action \(X\) the trace transform
\[
 L(X)=\sum_{g\in\mathfrak S_N}
 \sum_\eta a_\eta\tr(X_\eta\rho_\eta(g^{-1}))\,g
\]
realizes \(N!X\): on each simple the chosen weights give exactly the
regular trace weights of Theorem~\ref{thm:v3conductor}. Integral linearity
also gives this identity for every actual residue action.

To implement the expression, let \(c_\eta\) be the sorted word and
\(P_x\) a stable insertion permutation taking \(c_\eta\) to \(x\).
Process \(x\) from right to left; at each step move the first occurrence
of the new letter in the enlarged sorted suffix to the prepended slot.
This local permutation is determined by the suffix counts and letter.
The sum \(H_\eta\) of the stabilizer of \(c_\eta\) has a polynomial
circuit: for each contiguous color block of size \(r\), use the product
\(\prod_{k=1}^r(1+\sum_{i<k}(i\,k))\) in the appropriate block.
The unique iterated coset decompositions justify the identity.
Since permutations sending \(y\) to \(x\) are precisely
\(P_x\operatorname{Stab}(c_\eta)P_y^{-1}\), the trace transform equals
\[
 L(X)=\sum_\eta a_\eta
 \sum_{x,y\text{ of content }\eta} X_\eta[x,y]\,
 P_x H_\eta P_y^{-1}.
\]
A dynamic program over TT bonds and the two running count vectors
realizes this expression in polynomially many gates, using actual
stable-insertion factors on the left and their inverses on the right,
backwards from \(a_\eta H_\eta\). This is an exact scaled circuit
even at bad primes. It cannot be divided by \(N!\) there.

\subsection{Unrestricted exact integral decision by dominance completion}
\begin{theorem}\label{thm:v3completion}
For every mask \(K\), actual integral membership and rational
saturation membership of an integer-coefficient natural TT are
deterministic polynomial-bit decidable. A matching \(N!\)-scaled
integral circuit can be constructed for actual integral inputs.
There is an effective positive integer \(C\), computable with the
same polynomial bounds, such that every nonzero Smith factor
divides \(\gcd(C,N!)\); actual finite-residue membership is
decidable when \(\gcd(C,m)=1\).
\end{theorem}
\begin{proof}
Adjoin to \(K\) one representative of every partition in
\(\mathcal H\), forming \(H\).
Young's rule shows that this adds no rational simple type:
the group-algebra kernels on \(K,H\) are identical over \(\Q\).
Thus the rational image has a unique completion on \(H\), whose
integral image is saturated and whose base changes satisfy the
double centralizer property by Theorem~\ref{thm:v3wordgood}.

Initially adjoin all coarsenings \(S\) of the selected contents.
Relabeling merged colors gives an equivariant surjection \(P\);
a not necessarily equivariant coordinate section \(Q\) is obtained
by assigning the consecutive occurrences of each merged color
to the prescribed fine colors. These are polynomial-state maps.
Every actual action satisfies \(X_{\rm coarse}=PX_{\rm fine}Q\)
over every ring. Adjoining such a graph of an integral linear map
does not change nonzero Smith factors.

For each remaining \(\theta\in H\setminus S\), compute all
orbital products \(B_C B_D\) from \(\theta\) through some
\(\eta\in S\) and back. The coefficient at orbital \(E\) is
\[
 \sum_{Z}\prod_{i,k}\frac{E_{ik}!}{\prod_j Z_{ijk}!},
\]
where the nonnegative three-way arrays \(Z\) have pair marginals
\(C,D,E\). This counts the possible middle words for each fixed
pair, so the formula is integral and its enumeration polynomial
for fixed \(q\).
HNF on the small orbital vectors finds the minimal positive
\(d_\theta\) with \(d_\theta I\) in their span: such a scalar exists
because every rational simple in \(V_\theta\) occurs in an initial
summand, and rational maps to and from these copies compose to the
identity. The rational existence does not require enumerating these
copies. Track HNF coefficients to obtain integral equivariant maps
\(L_i,R_i\) and integers \(b_i\) with
\[
 d_\theta I_\theta=\sum_i b_i L_iR_i,\qquad
 d_\theta X_\theta=\sum_i b_i L_i X_{\eta_i}R_i .
\]
The second identity holds for actual actions over every ring.

Another scalar identity can improve this denominator. A dominance
transfer increases a receiving color and decreases a donor from
size \(k\) to \(t<k\), with receiving size at least \(t\).
On active two-color positions the equivariant incidence map \(L\)
sends each \(k\)-subset to the sum of its \(t\)-subsets.
For target \(S_0\) choose the first \(k\) active positions outside
it as a reservoir \(B\). On \(S_0\cup B\), choose coefficients
\(\beta_j\) on \(k\)-subsets with intersection size \(j\) with \(S_0\).
The rational right-section condition is exactly
\[
 \sum_{a=0}^{t-l}{t-l\choose a}{k-t+l\choose k-t-a}\beta_{l+a}
 =1_{l=t}\quad(0\le l\le t).
\]
Its triangular diagonal is positive, giving a rational section
with polynomial-bit common denominator. The first-reservoir
rule, active-color counters and intersection count implement
it as a polynomial-size matrix product operator. Any dominance
transfer can be decomposed into a bounded number (depending
only on \(q\)) of such jumps: match surplus and deficit parts
from left to right, transferring as much as possible and
eliminating at least one surplus or deficit per step.
The earlier receiver is large enough for each transfer.
Compose the resulting sections and incidence maps, clear the
denominators and combine via B\'ezout with the orbital identity.
This produces positive scalar \(c_\theta\) with a polynomial-size
integral linear matrix reconstruction formula. Put
\(C=\operatorname{lcm}_\theta c_\theta\), including 1 for the
initial coarsenings.

Build the candidate \(C\)-scaled completion on \(H\).
Each composition of counting maps with the input train preserves
polynomial storage: the hidden letters are summed at the same
physical-slot events, and the bounded number of reservoir jumps
keeps the counter-state product polynomial. Check the bicommutant
identities exactly, including the original blocks. This is equivalent
to rational membership by uniqueness, and every rationally compatible
integral input has \(C\) times its completion integral.
Check additionally that all entries of the scaled completion are
divisible by \(C\). Reachable-state HNF, now without a modulus,
tests such divisibility; its intermediate coefficients have polynomial
bits by the bounded path length and explicit integral transition sizes.
A lattice with a chosen independent HNF basis contains every reachable
vector; terminal functionals divided by \(C\) on this basis and the
induced integral transition matrices produce an exact integral TT
for the divided operator. This establishes actual integral membership
because the \(H\)-image is saturated. Apply the scaled trace construction
on \(H\) and restrict to \(K\) to obtain the asserted \(N!\)-scaled
witness. Saturation of the \(H\)-image also proves \(C\) kills the
saturation quotient on \(K\); combine with Theorem~\ref{thm:v3conductor}.
When \(C\) is a unit modulo \(m\), perform the same reconstruction
and bicommutant test directly in the residue ring; every actual
residue has that completion by the integral identities.
This is a sufficient criterion, not a necessity claim.
\end{proof}

In particular the bound can show unit spectra even outside the
co-saturated-coarsening condition. The single content \((N-3,2,1)\)
for even \(N\ge6\), and \((N-2,2)\) for odd \(N\ge5\), admit
coprime scalar identities of the above kinds. The two constructions
produce respectively odd factors \(N-3,N-2\) and the factor 2
for the missing type. Hence the completion denominator can be
taken to be 1. Contrast the single content \((2,2)\) at \(N=4\):
its rational rank is 14 but its binary image rank is 13.

\subsection{All-prime unscaled lifts for binary-effective and sparse-tail masks}
\begin{theorem}\label{thm:v3tail}
Fix \(q\ge2\) and \(B\ge0\). For any mask contained in
\[
 U_N=\{\eta:\ |\operatorname{supp}\eta|\le2
             \ \text{or}\ N-\max_i\eta_i\le B\},
\]
all-modulus recognition, unscaled division-free circuit lifting
and complete integral nonzero Smith multiplicities are deterministic
polynomial-bit. In particular every unsigned binary word mask is
covered. The complexity exponent may depend on \(q,B\).
\end{theorem}
\begin{proof}
Let \(P_s\) be the sum of the allowed content spaces at length \(s\).
Over an algebraic closure of characteristic \(p\), the binary full
word tensor has raw image the formal \(\mathrm{GL}_2\) commutant.
The rank-one tilting character formula \cite[Example~2C.1 and
Lemma~2C.2]{cot} for highest weight \(t\), with
\(t+1=\sum_i a_i p^i\), gives dimension
\(a_d p^d 2^k\), where \(k\) counts the nonzero lower digits.
As \(2^k\le p^d\le t+1\), this is at most \((s+1)^2\) uniformly
in \(p\); there are at most \(s+1\) tilting types.
Using the primitive-image composition-multiplicity argument of
Section~\ref{sec:v3tt}, these bound the corresponding composition
multiplicities and type count. The binary-effective component of \(P_s\)
is a direct summand of the sum of the binary tensors over all unordered
pairs of letters, since every content is independently stable.
The nonbinary exceptional words number at most
\[
 E_s=q\sum_{r=0}^{\min(B,s)}{s\choose r}(q-1)^r .
\]
Therefore absolute composition multiplicities and type counts are bounded
respectively by
\[
 R_s={q\choose2}(s+1)^2+E_s,\qquad
 T_s={q\choose2}(s+1)+E_s .
\]
For a primitive over \(\F_p\), its finite division residue field
splits after extension into pairwise inequivalent absolute primitives:
the radical extends to the radical, since its quotient becomes a
product of fields and its radical is nilpotent. The extension degree
is thus at most \(T_s\), giving polynomial reference rank \(T_sR_s\)
without assuming a split finite algebra.

The allowed contents are deletion-closed in each slot. In the actual
corner recursion now use the cropped parent \(E\otimes C\),
where \(E=\Z^q\) and \(C\) is a suffix reference. Crop by the
allowed total contents at length \(s\). All older embeddings,
projectors and supported equivalences preserve those contents,
so cropping commutes with their exact identities. The boundary
swap can be computed on the cropped two-slot ancestor space
\(E\otimes E\otimes C'\). Indeed every intermediate suffix is
allowed by deletion, before and after the swap. Thus all its
small subblocks are computed without expanding the full word
space; the same independent-support closure proof applies.
Use the actual finite-field algebra structure constants and the
idempotent and equivalence lifts of Section~\ref{sec:v3tt}.
At bad primes \(p\le N\) the polynomial dependence on \(p\)
in \cite{cik} is harmless. The path-lattice algorithm on the
projected mask gives unscaled compatible actions at these
prime powers, even if the scalar completion denominator is
a nonunit. For the coprime part use Theorem~\ref{thm:v3wordgood}.
Extract the finitely many bad-prime components by trial division
for \(p\le N\), with no factorization of the remaining modulus,
and combine circuits by CRT.

For complete Smith factors, Theorem~\ref{thm:v3conductor}
bounds every valuation by \(v_p(N!)\).
At precision \(v_p(N!)+1\) the terminal projected block pivots
and their path multiplicities give the full integral local
spectrum. Sort lengths by valuation and combine across primes
in the usual increasing invariant-factor order, with run-length
multiplicities. There are polynomially many endpoints at each prime,
and these multiplicities have polynomial bit length.
This proves all assertions.
\end{proof}

\subsection{Scope and exact controls for the new sections}
The finite controls are intentionally different from general proofs:
they compute explicit small matrix images, test supported maps,
and compare the resulting modules by exact normal-form arithmetic.
The accompanying V3 archive provides the scripts and exact replay
records for the following checks, together with the intact previous
public V2 proof sources:
\begin{center}
\begin{tabular}{p{.49\linewidth}p{.41\linewidth}}
Permutation-even signed groups & 60 odd masks, 152 paths,
96 dyadic projected controls, nonsplit inverse normalization\\
Fixed-alphabet word orders & 15 branching matrices,
27 projectors, 5 equivalences, 232 orbital types,
264 shuffled contractions\\
Dominance completion & 650 triple constants,
48 actual columns, 45 residue comparisons,
7200 reservoir section checks\\
Binary-effective and bounded tails & 28 cropped templates,
16 projected image equalities, 105 corner cells, 1200 digit tests
\end{tabular}
\end{center}
These counts do not constitute an implementation of the full
polynomial algorithm or independent human review. The previous
Version~2 results, proof dependencies and finite checks are retained
without claiming that every previous suite has been rerun.
The unrestricted bad-prime unscaled preimage and full nonunit
Smith multiplicities for arbitrary dense fixed-alphabet masks
with \(q\ge3\) remain open in this approach. The exact integer
decision with all digits given is not an algorithm for reconstructing
unknown digits from bad-prime residues. Nor do the algorithms
cover arbitrary reordering within a physical coordinate chain.

\appendix
\clearpage
\section{Detailed proofs of the complete spectra}
The following proofs are organized by mathematical construction. Each section specifies its variables locally; the theorem statements in Section~\ref{sec:v2overview} use common notation. Exact finite controls accompany the proofs but are not used in place of the integral arguments. The links below locate the full derivations:
\begin{itemize}
\item \hyperref[proof:anchor]{Anchor-XOR and full signed compression};
\item \hyperref[proof:ordinary]{Actual finite-image recursion and the odd-primary affine table};
\item \hyperref[proof:orientation]{Determinant-positive saturation and algorithm};
\item \hyperref[proof:ties]{Intrinsic relative neighboring ties};
\item \hyperref[proof:block]{Even normalized hook order and central quotient};
\item \hyperref[proof:multitie]{Multiple ties and the Pfaffian obstruction};
\item \hyperref[proof:conductor]{Sharp simultaneous hook conductor};
\item \hyperref[proof:cup]{Full hook cup-diagram basis};
\item \hyperref[proof:sparsehook1]{Sparse hook projection and vertical criterion};
\item \hyperref[proof:sparsehook2]{Compressed sparse hook congruences};
\item \hyperref[proof:signedclosed]{Full signed and determinant-positive spectra};
\item \hyperref[proof:sparsesigned]{Sparse signed Hodge composition and congruences}.
\end{itemize}
{\setlength{\emergencystretch}{2em}\subsection{Uniform signed compression by an anchored Boolean lattice}\label{proof:anchor}

We prove the signed part of Theorem~\ref{thm:v2alg} by sharpening
the diagonal equivalence of Theorem~\ref{thm:diagonal}.
Unless otherwise specified, spans of products of lattices mean
the additive span of all such products, not their tensor product.

\subsubsection*{1. The weighted Boolean basis}

Let \(N\geq1\), identify a subset with its indicator
\(x=(x_1,\ldots,x_N)\in\{0,1\}^N\), and set
\[
 t=x_1,\qquad y_i=x_i\oplus t\quad(2\leq i\leq N),
\]
where \(\oplus\) denotes addition in \(\F_2\), represented by
\(0\) or \(1\). For \(I\subseteq\{2,\ldots,N\}\), write
\(y_I=\prod_{i\in I}y_i\).
The integral span \(\mathcal D_N\) of the diagonal sign group
\(\Delta_N\) of Theorem~\ref{thm:diagonal} has the basis
\begin{equation}\label{eq:anchor-basis}
 2^{\lceil |I|/2\rceil+e}\,t^e y_I,
 \qquad I\subseteq\{2,\ldots,N\},\quad e\in\{0,1\}.
\end{equation}
In the ambient lattice of all integral functions on the words,
its Smith factors are the displayed powers of two. In particular
the multiplicity of \(2^v\) is
\[
 \sum_{d=0}^{N-1}\binom{N-1}{d}
 \#\{e\in\{0,1\}:\lceil d/2\rceil+e=v\}.
\]
For \(N=0\) the diagonal lattice is \(\Z\).

To prove the assertion, the transformation from \(x\) to
\((t,y_2,\ldots,y_N)\) is a bijection of Boolean words. The matrix of
evaluation of the ordinary squarefree monomials in \(N\) Boolean
variables on the words is the subset-inclusion matrix
\((\mathbf 1_{I\subseteq J})_{J,I}\). Ordering by cardinality and then
by any fixed total order makes it unitriangular. Thus the unweighted
monomials \(t^e y_I\) form a unimodular basis of the ambient integral
function lattice.

For a Boolean exponent \(f\), put \(\chi_f=(-1)^f\).
The group \(\Delta_N\) is generated by the coordinate signs
\(\chi_{x_i}\) and triangle signs
\(\chi_{x_ix_j+x_ix_l+x_jx_l}\).
We claim that it consists precisely of the signs associated to
the exponents
\[
 \varepsilon t+\sum_{i=2}^{N}\varepsilon_i y_i+
       \sum_{2\leq i<j\leq N}\varepsilon_{ij}y_i y_j,
 \qquad
 \varepsilon,\varepsilon_i,\varepsilon_{ij}\in\F_2.
\]
Indeed \(\chi_t=\chi_{x_1}\) and
\(\chi_{y_i}=\chi_{x_i}\chi_t\). Since \(t^2=t\) in the Boolean
algebra, the identity
\[
 y_i y_j=x_ix_j+x_it+x_jt+t
\]
shows that \(\chi_{y_iy_j}\) is the triangle sign on \(\{1,i,j\}\)
times \(\chi_t\). Conversely, a coordinate exponent is \(t\) or
\(y_i+t\). A triangle containing the anchor has exponent \(y_i y_j+t\);
one not containing the anchor has exponent
\(y_i y_j+y_i y_l+y_j y_l+t\).
These equalities prove the claim over \(\F_2\), and hence prove an
equality of actual integral sign functions. No mixed term \(t y_i\)
is needed. The assertions include \(N=1,2\), where there are no
quadratic generators.

The sign group is therefore generated by \(1-2f\), where
\(f\) ranges over \(t,y_i,y_iy_j\). Its integral span, a subalgebra
of the diagonal functions, is the span of all
\(2^j f_1\cdots f_j\), \(j\geq0\), by expanding products of generator
signs. Conversely these products belong to the span by multiplying
the differences \(1-(1-2f_i)\). Repetitions are permitted.
Using \(t^2=t\) and \(y_i^2=y_i\) as integer-valued functions,
a product is \(2^j t^e y_I\).
Each factor introduces at most two new \(y\)-variables, and a
factor \(t\) introduces none. Consequently
\(j\geq\lceil |I|/2\rceil+e\).
Conversely partition \(I\) into disjoint pairs and at most one
singleton, and include the factor \(t\) exactly when \(e=1\).
This realizes the smallest power of two in~\eqref{eq:anchor-basis}.
The unimodularity of the unweighted evaluation basis proves
both the asserted basis and its Smith factors.

\subsubsection*{2. Symmetry and the exact conductor}

In the exact signed diagonal model let
\[
 \mathcal L=\operatorname{span}_{\Z}
       \{\delta P_\pi:\delta\in\Delta_N,\ \pi\in\Sn\}
\]
on all grades simultaneously. This is an algebra because
\(\Delta_N\) is invariant under relabelling.
For \(0\leq d\leq N-1\) and \(e=0,1\), let \(O_{d,e}\) be the
diagonal operator defined by the function
\[
 f_{d,e}(x)=x_1^e\prod_{i=2}^{d+1}(x_i\oplus x_1),
 \qquad w(d,e)=\lceil d/2\rceil+e.
\]
In particular \(O_{0,0}=I\).
The permutations fixing the anchor act transitively on the
subsets \(I\) of any fixed size \(d\). Thus every weighted basis
operator of \(\mathcal D_N\) is conjugate by a coordinate
permutation to the corresponding \(2^{w(d,e)}O_{d,e}\).
Writing \(P\) for the full unsigned simultaneous span, we obtain
the integral equality
\begin{equation}\label{eq:anchor-span}
 \mathcal L=
 \sum_{d=0}^{N-1}\sum_{e=0}^{1}
       2^{w(d,e)}P O_{d,e}P .
\end{equation}
For the inclusion from right to left, each scaled pattern belongs
to \(\mathcal D_N\), and \(P\) and \(\mathcal D_N\) are contained
in the algebra \(\mathcal L\). In the other direction, expand
\(\delta\) in its weighted monomial basis; every summand is a
conjugate of a scaled \(O_{d,e}\), followed by an unsigned
permutation. This proves~\eqref{eq:anchor-span} before any
restriction or reduction. All operators preserve the original
weight, so we may restrict to \(K\) and reduce modulo \(2^a\).
Terms with \(w(d,e)\geq a\) disappear. There are exactly \(2N\)
patterns, independently of \(a\); their supports need not be small.

For completeness, this basis also gives the exact simultaneous
conductor. Its largest diagonal Smith factor is
\(2^{\lfloor N/2\rfloor+1}\), which therefore multiplies every
coordinate diagonal projector into \(\mathcal D_N\).
Left or right multiplication by unsigned permutations produces
every grade-preserving elementary matrix unit at that scale.
For the reverse bound, the sum of all matrix entries of
\(\delta P_\pi\) equals the sum of the values of \(\delta\).
The function in~\eqref{eq:anchor-basis} with \(|I|=d\) has sum
\[
 2^{\lceil d/2\rceil+e}\,2^{N-d-e}
       =2^{N-\lfloor d/2\rfloor},
\]
since the anchor coordinates vary independently. This is divisible
by \(2^{\lfloor N/2\rfloor+1}\) for \(d\leq N-1\).
The same functional equals one on an elementary matrix unit.
It follows that the conductor of the full simultaneous lattice
\(\mathcal L\), and hence of \(W\) by the integral entry-sign
equivalence, is exactly this power of two. This argument does
not identify the entire Smith list of \(\mathcal L\) with that of
\(\mathcal D_N\).

\subsubsection*{3. Partial integral coefficient decompositions}

Fix \(a\geq1\), put \(R_a=\Z/2^a\Z\), and use the binary natural
coefficient module \(V_a=R_a^2\) of weights \(+1,-1\), corresponding
to bits \(0,1\). The word module is \(V_a^{\otimes N}\).
By Lemma~\ref{lem:comm}, the full unsigned image \(P_a\) over
\(R_a\) is its coefficient commutant. The construction in
Section~\ref{sec:unsigned} gives, for every \(m\geq0\), an exact
weight-preserving decomposition
\begin{equation}\label{eq:anchor-split}
 V_a^{\otimes m}\cong
 \bigoplus_{r:b(m,r)>0}L_r(m,a)^{\oplus b(m,r)} .
\end{equation}
The free rank of \(L_r(m,a)\) is at most \((m+1)^2\); the number
of retained types is \(O(m+1)\). Their binary reductions are the
classical characteristic-two \(\mathrm{SL}_2\) tiltings. Both
multiplicities and representatives are computed in polynomial bit
complexity in \(m,a\). The decomposition uses commuting idempotents
in the actual coefficient commutant and invertible weight-preserving
changes of basis over \(R_a\), not formal integral Frobenius twists.

For the final ambient coordinates fix one full-\(N\) decomposition,
write \(T_u=L_u(N,a)\), and let \(b_u=b(N,u)>0\).
The ambient grade-preserving endomorphism space is the direct sum,
over ordered \emph{actual} source and target copies, of the spaces
of weight-preserving matrices between their respective \(T_u,T_v\).
For a selection \(K\) retain only weights \(N-2k\), \(k\in K\),
in each pair of copies. Their ambient coordinates are independent.

For the pattern \((d,e)\), use instead~\eqref{eq:anchor-split}
on the \(d\) selected slots after the anchor and on the
\(N-d-1\) remaining slots independently. The same full word
module is then decomposed into actual copies of
\[
 Q_{d,r,t}
  =V_a\otimes L_r(d,a)\otimes L_t(N-d-1,a),
 \qquad b(d,r)b(N-d-1,t)>0 .
\]
There are \(O((N+1)^2)\) partial type pairs for a fixed \(d\);
each \(Q_{d,r,t}\) has free rank at most
\(2(d+1)^2(N-d)^2\leq2(N+1)^4\).
The zero-slot tensor means the trivial one-dimensional module
of weight zero.

The operator \(O_{d,e}\) is copy-diagonal in this alternative
decomposition. On anchor bit zero the pattern for \(e=0\)
 selects precisely the all-one word on the next \(d\) slots;
on anchor bit one either pattern selects precisely the all-zero
word on these slots. These are the exact partial weights
\(-d,+d\), respectively. Every partial change of basis preserves
these weights. Thus if \(P^{(d)}_w\) denotes the projection to
the weight \(w\) of \(L_r(d,a)\), and \(E_{00},E_{11}\) are
the coordinate projectors on \(V_a\), the restriction to \(Q=Q_{d,r,t}\)
is explicitly
\[
 \begin{split}
 O_{d,0,Q}&=(E_{00}\otimes P^{(d)}_{-d}
               +E_{11}\otimes P^{(d)}_{d})\otimes I,\\
 O_{d,1,Q}&=(E_{11}\otimes P^{(d)}_{d})\otimes I.
 \end{split}
\]
This holds also for \(d=0\), with \(P^{(0)}_0=I\).
Even for \(d\) comparable to \(N\) only the weight lists and
coefficient actions of the polynomial-size representatives
are used; no \(d\)-slot word space is enumerated.

\subsubsection*{4. Independent canonical blocks and intertwiners}

For coefficient summands \(X,Y\) of the full tensor let
\(\mathcal H(X,Y)=\operatorname{Hom}_{\mathrm{coeff}}(X,Y)\)
denote the \(R_a\)-module of weight-preserving maps intertwining
the two polynomial root coefficient families.
For fixed canonical source and target types \(u,v\) define
\begin{equation}\label{eq:anchor-corners}
 \mathcal B^{(a)}_{v,u}
   =\sum_{\substack{d,e\\w(d,e)<a}}
      \ \sum_{\substack{r,t\\b(d,r)b(N-d-1,t)>0}}
     2^{w(d,e)}
       \mathcal H(Q_{d,r,t},T_v)
       O_{d,e,Q_{d,r,t}}\,
       \mathcal H(T_u,Q_{d,r,t}).
\end{equation}
The summands range over the patterns of~\eqref{eq:anchor-span}.
For the identity pattern \(O_{0,0}\) the contribution is simply
\(\mathcal H(T_u,T_v)\), since the corresponding summand is \(P\).

We claim that~\eqref{eq:anchor-corners} gives precisely the
canonical block for every ordered actual source/target copy of
types \(u,v\), with independent attainment of different copy
pairs. Fix a pattern and use its partial decomposition only
for the middle word module. Project a product \(p O_{d,e}p'\),
with \(p,p'\in P_a\), onto a chosen canonical source and target.
It is a sum, over intermediate actual copies, of compositions
\(h_2 O_{d,e,Q}h_1\) of the indicated coefficient intertwiners:
every inclusion and projection of the two decompositions
intertwines the coefficient actions. Intermediate copies of the
same type give the same possible small matrices. This proves
one containment in~\eqref{eq:anchor-corners}.

Conversely, choose one occurring actual intermediate copy
of type \(Q\), with inclusion \(i_Q\) and projection \(p_Q\).
Write \(i_u,p_u,i_v,p_v\) for the chosen canonical copy maps.
Given \(h_1\in\mathcal H(T_u,Q)\) and
\(h_2\in\mathcal H(Q,T_v)\), the maps
\(i_Qh_1p_u\) and \(i_vh_2p_Q\) are endomorphisms in the full
coefficient commutant, hence belong to \(P_a\).
Copy-diagonality gives the exact identity
\[
 (i_vh_2p_Q)\,O_{d,e}\,(i_Qh_1p_u)
     =i_v(h_2 O_{d,e,Q}h_1)p_u.
\]
This has support on the chosen pair of canonical copies only.
After multiplying by \(2^{w(d,e)}\), membership in
\eqref{eq:anchor-span} proves the reverse inclusion and independent
attainment. Only positivity of an intermediate multiplicity is
needed. The canonical multiplicities \(b_u b_v\), by contrast,
count independent ordered source/target pairs. Different partial
decompositions never need to agree with one another: the above
compositions return to the same fixed canonical coordinates.

Now let \(K\) be any selected set of grades. Project every
complete generating list of~\eqref{eq:anchor-corners} jointly
to the weights \(N-2k\), \(k\in K\). Composition commutes with
this projection because every factor preserves the total
weight. It is not permissible to choose separately arbitrary
maps on the different weights of one intertwiner module.
The exact image of \(\mathcal L_K\) modulo \(2^a\) is the
direct sum of the projected \(\mathcal B^{(a)}_{v,u}\), each
repeated \(b_u b_v\) times. This follows from independent
attainment and includes sparse and empty selections.
The integral sign equivalence preserves all these cardinalities
for \(W_K\).

The intertwiners can be computed without embedding their summands
into the original large word basis. All \(Q,T_u,T_v\) are
coefficient direct summands of the same full tensor.
Reduction of \(\mathcal H(X,Y)\) to any smaller precision is
surjective: extend a lower-precision map by the reduced splitting
maps to the full tensor endomorphism, lift it through the
surjective reduction of the ordinary unsigned image (by lifting
group-ring coefficients), and project on both sides by the
full-precision splitting maps. This works even for summands of
different decompositions.
Compute a binary basis by solving the exact weight matching
and root-coefficient equations over \(\F_2\). Lift its matrices
one bit at a time by solving the same binary linear system
for the residual at each step. The surjectivity just proved
guarantees consistency.
The lifted matrices generate the full \(\mathcal H(X,Y)\):
subtract a combination matching the mod-two reduction, divide
the even difference by two, and induct on the precision.
They are independent over \(R_a\), since a putative nonzero
relation of least coefficient valuation \(v<a\), after removing
\(2^v\) and reducing modulo two, contradicts binary independence.
Thus these are free \(R_a\)-bases, including the partial
representatives. We make no freeness assertion after weight
projection; the projected matrices merely generate the
projected module, which suffices for chain-ring elimination.

\subsubsection*{5. Complexity and full Smith factors}

The number of canonical types and the number of patterns are
\(O(N+1)\); the number of partial type pairs per pattern is
\(O((N+1)^2)\). The relevant matrix dimensions are at most
\((N+1)^2\) and \(2(N+1)^4\). The polynomial root coefficients
have degree at most \(N\), computed by multiplying the small
tensor factors; each intertwining system has at most
\(\dim(X)\dim(Y)\) unknowns and at most \(2N\dim(X)\dim(Y)\)
root matrix-coordinate equations in addition to the weight
constraints. The coefficient decompositions, binary elimination
and \(a\) successive residual lifting steps therefore have
polynomial bit complexity in \(N,a\).

To compute~\eqref{eq:anchor-corners}, form every pair of Hom
basis matrices with \(O_{d,e,Q}\) between them and the stated
coefficient power of two. The sizes of all lists, all matrices
and the number of compositions are polynomial in \(N,a\).
There is no enumeration of the original permutations, words,
subsets or partial copies. Project each list jointly to \(K\);
compute Smith pivots of each small projected module over \(R_a\).
One chooses a nonzero pivot of least valuation, removes its
unit part, and clears entries divisible by its power of two
by row and column additions. This uses polynomial bit complexity.
A valuation-\(v\) pivot contributes \(2^{a-v}\) to the image
cardinality, and one to \(A_j\) for every \(j>v\), in the notation
of~\eqref{eq:lengths}. Multiply the counts by \(b_u b_v\)
and sum over ordered types; differences yield exact valuation
multiplicities. These multiplicities have \(O(N)\) bits because
the full word dimension is \(2^N\) and the ambient rank is at
most \(4^N\). All polynomial exponents are independent of \(a\).
This proves the signed uniform-in-precision algorithm.

The full simultaneous conductor proved above implies, by
restriction, that for every \(K\) all integral factors are powers
of two, the saturation is \(\mathcal M_K\), and the valuations
are at most \(\lfloor N/2\rfloor+1\) for \(N\geq1\).
Consequently precision
\[
 a=\lfloor N/2\rfloor+2
\]
determines every factor in polynomial bit complexity in \(N\).
For an individual grade \(k\), let \(s=\min(k,N-k)\).
The products of \(2D_i\) over its occupied positions (or
\(2(I-D_i)\) over its unoccupied positions) supply \(2^s\)
times the individual coordinate projector, where \(D_i\) is
coordinate occupancy. Actual signed-coordinate operators
transport this to every matrix unit in that grade. Thus even
the precision \(s+1\) suffices for one grade, independently of a
sharper conductor result. The total nonzero multiplicity is
\(\sum_{k\in K}\binom Nk^2\).
If \(N=0\) the sole possible action is the identity on the
one-dimensional grade zero; empty selections give zero modules.

The independent checker \texttt{uniform-signed-smith.py}
compares~\eqref{eq:anchor-corners} with direct finite-ring signed
exterior group closure and compares the diagonal-character span
with~\eqref{eq:anchor-basis}. The recorded exact results and
commands are in \texttt{checks/SEVENTH-PASS-RESULTS-2027-01-01.txt}.
Its explicit integer precision cap is a limitation of that finite
implementation, not of the preceding arbitrary-precision proof.

\subsection{Actual ordinary exterior image corners and the full integral spectrum}\label{proof:ordinary}

Unlike the preceding signed model, this construction uses no
coordinate sign flips. We prove the ordinary case of
Theorem~\ref{thm:v2alg} by a recursive actual-image construction over
finite chain rings, followed by a direct odd-primary coefficient
calculation. No assertion identifying the higher-precision ordinary
exterior image with an unsigned coefficient commutant is needed.

\subsubsection*{1. The finite-ring induction invariant}

Fix \(a\geq1\), put \(R=\Z/2^a\Z\), and use \(V=R^2\) with
basis \(e_0,e_1\) of weights \(+1,-1\). On the word module
\(V^{\otimes n}\), the actual exterior action is generated by adjacent
super-swaps
\[
 \tau(e_b\otimes e_c)=(-1)^{bc}e_c\otimes e_b,
       \qquad b,c\in\{0,1\}.
\]
An adjacent swap produces exactly the exterior reordering sign on
occupied positions. Let \(\mathcal A_n\) denote the actual full
simultaneous ordinary exterior group-image algebra over \(R\).
Its reduction modulo two is precisely the unsigned binary-word
place-permutation image.

The binary Schur--Weyl equality from Section~\ref{sec:unsigned}
identifies this last image with the weight and root-coefficient
commutant, initially over an infinite algebraically closed field
of characteristic two. The equality descends to \(\F_2\):
all coefficient equations and permutation matrices are defined
over \(\F_2\) and their ranks are stable under scalar extension.
The algebraic \(\mathrm{GL}_2\) and \(\mathrm{SL}_2\) commutants
agree by scalar factorization over the algebraic closure.
Only this binary statement is used in the present induction.

At step \(n\), maintain the following finite-ring description
of \(\mathcal A_n\).
\begin{enumerate}
\item There is an actual invertible weight-preserving decomposition
\begin{equation}\label{eq:ordinary-split}
 V^{\otimes n}\cong
    \bigoplus_{r:b_r>0}C_r^{\oplus b_r},
\end{equation}
where the reduction of \(C_r\) is the binary tilting type \(T(r)\)
with its retained coefficient action. The index is the highest
weight \(0\leq r\leq n\). The module \(C_r\) is free over \(R\)
of rank at most \((n+1)^2\); it need not be an integral
\(\mathrm{SL}_2\)-representation. The multiplicities \(b_r\)
have \(O(n)\) bits. The large full change-of-basis matrix
is not materialized.
\item For every ordered source/target copy pair of types \(r,t\)
there is a common small \(R\)-module \(\mathcal B_{t,r}\) of
weight-preserving matrices \(C_r\to C_t\).
The algebra consists of exactly all block matrices with these entry
modules, every copy pair independently attainable. In particular
the individual copy projections and identity maps between any two
copies of the same type belong to the actual algebra, as
single-supported blocks.
\item Retain the local transition matrices at the next tensor step.
For each one parent copy \(C_q(n-1)\) they identify
\[
 V\otimes C_q(n-1)\cong
    \bigoplus_{r,l} C_r(n).
\]
Here \((r,l)\) enumerates its child pieces; their inclusions and
projections \(i_{r,l\mid q},p_{r,l\mid q}\) satisfy the exact
orthogonality and completeness equations
\[
 p_{j}i_l=\delta_{jl}I,\qquad \sum_l i_l p_l=I
\]
(with each index denoting a child piece of the fixed parent).
The same transition is used for every actual copy of a parent
type. Its contribution to the new multiplicity is the number
of its children of the type in question times \(b_q\).
The transitions preserve weights, reduce to binary coefficient
intertwiners, and the supported endomorphisms used in their
matrix-unit operations belong to the actual image.
\end{enumerate}
Here the binary tiltings, their highest-weight lines, and the
dimension bound are the classical weighted-slot construction
reviewed in Section~\ref{sec:unsigned}. The tiltings in binary
tensor powers decompose into the stated representatives defined
over \(\F_2\); computations below use their explicit coefficient
matrices, not a search over an algebraic closure.

For \(n=0\) start with one one-dimensional weight-zero type
and corner \(R\). For \(n=1\) there is one natural binary type
and only scalar corner. Thus no transition requires a negative
tensor degree.

\subsubsection*{2. Constructing the next actual algebra in parent corners}

Assume the invariants through \(n-1\).
First decompose the last \(n-1\) slots in
\(V^{\otimes n}=V\otimes V^{\otimes(n-1)}\) using the retained
decomposition. The current parent shapes are
\(A_r=V\otimes C_r(n-1)\), of rank at most \(2n^2\),
each repeated \(b_r\) times. They need not be indecomposable.
The embedded algebra \(I_V\otimes\mathcal A_{n-1}\) supplies
precisely the matrices \(I_V\otimes\mathcal B_{t,r}(n-1)\) in
the parent copy blocks, with independent support. In particular
parent projections and same-parent-type identity maps are
already actual image operators.

For \(n\geq2\) add the generator swapping the first two slots.
Use the retained decomposition of the last \(n-2\) slots into
copies of \(C_q(n-2)\) and the preceding transitions for
\(V\otimes C_q(n-2)\). On every such copy, the remaining generator
is \(\tau\otimes I_{C_q}\). Its parent subblock from the child
\((r,l)\) to the child \((t,m)\) of the same \(q\)-copy is
\begin{equation}\label{eq:ordinary-template}
 (I_V\otimes p_{t,m\mid q})
       (\tau\otimes I_{C_q})
       (I_V\otimes i_{r,l\mid q}).
\end{equation}
It does not mix different \(q\)-copies. These templates exhaust
the possible subblocks, and their number is polynomial because
each parent's number of children is bounded by the rank of its
small shape.

Each template~\eqref{eq:ordinary-template} can be attained
independently in any specified ordered parent-copy pair with
the same two types. Indeed, choose one actual \(q\)-copy and
its indicated children; their multiplicities are positive by
construction. Sandwich the actual generator between their
parent projections in \(I_V\otimes\mathcal A_{n-1}\).
This isolates exactly the indicated block. Compose on each side
with the same-type identity maps of the induction invariant
to transport its support to any desired copies.
This uses actual image multiplication, including for blocks
whose source and target have the same type.

For every ordered parent-type pair \(r,t\), form a module
\(\mathcal B'_{t,r}\) generated initially by the embedded lower
corner matrices and all the templates of those types.
Close these finite modules under \(R\)-linear combinations and
all type-compatible products. Whenever a product lies outside
its destination module, adjoin it and continue, using finite-ring
module membership tests. Because all occurring types have
positive multiplicity, any product through a chosen intermediate
copy is independently realizable with precisely the indicated
support.

The resulting independent block-module algebra is exactly
\(\mathcal A_n\). For one inclusion all embedded and isolated
templates belong to the actual algebra; their single-supported
products and sums do as well. Conversely this blockwise algebra
is closed under matrix multiplication and contains
\(I_V\otimes\mathcal A_{n-1}\) and \(\tau\), since every actual
subblock of \(\tau\) is one of the templates. These generators
generate the image of the whole symmetric group. Only the small
template matrices and positive multiplicities are constructed:
the large ambient matrix and its actual individual copies are
used in the proof of equality, not enumerated by the algorithm.

\subsubsection*{3. Lifting idempotents inside the actual image}

At the binary level each parent \(A_r\) reduces to
\(V_{\F_2}\otimes T(r)\). Its inclusions and projections reduce
to coefficient intertwiners, by the induction invariant.
The reduction of \(\mathcal B'_{t,r}\) is the entire
binary coefficient Hom space between the parent shapes:
extend a binary intertwiner by zero using their reduced
splitting maps, apply the full binary commutant equality, lift
the resulting binary group-image element to precision \(a\),
and project into the actual parent corner. This is a statement
about the binary reduction only.

Split each small binary parent into indecomposable tilting
summands by the coefficient equations. More explicitly, subtract
the known tilting weight characters in descending highest weight
to identify the maximal remaining type \(T(s)\).
For the current residual binary module \(M\), compute bases of
the coefficient Hom spaces \(T(s)\to M\) and \(M\to T(s)\).
There are maps \(f,g\) with \(gf\) invertible because the required
type is a direct summand. In an indecomposable tilting module,
an endomorphism nonzero on its one-dimensional highest-weight
line is invertible: by the Fitting decomposition a nonunit
is nilpotent, and hence is zero on this line. Nonvanishing of
the highest-weight scalar of \(gf\) is bilinear in the two maps,
so a pair of elements of the computed binary bases attains it.
Thus a binary idempotent
\[
 \overline E=f(gf)^{-1}g
\]
isolates one summand. There is no exponential search over
combinations of the binary Hom bases.

Lift \(\overline E\) to \(E_0\in\mathcal B'_{r,r}\) by
linear elimination on reductions of the computed actual
corner generators. Iterate \(E\longmapsto 3E^2-2E^3\)
inside this same actual corner. For the polynomial
\(F(X)=3X^2-2X^3\), the identities
\[
 \begin{split}
 F(X)-X&=-(2X-1)(X^2-X),\\
 F(X)^2-F(X)&=(X^2-X)^2(4X^2-4X-3)
 \end{split}
\]
show that at each iteration the idempotency error is squared
in valuation. The iterate becomes exactly idempotent over \(R\)
after \(O(\log a+1)\) iterations, preserving weight and binary
residue throughout.
Select linearly independent columns modulo two from \(E\) and
\(I-E\), and concatenate the corresponding actual columns,
separately by weight. This gives an invertible basis change
over \(R\) to the two summands; their freeness and these bases
follow from the idempotent decomposition and Nakayama's lemma.
The binary coefficient actions are retained on both pieces.

For the complementary summand use the actual corner obtained by
multiplying \(\mathcal B'_{r,r}\) by \(I-E\) on both sides.
Its binary reduction is again the entire complementary
coefficient endomorphism space: extend a binary map within this
complement to the parent, lift it through the known actual
corner, and multiply by the exact complementary projection.
Continue until every summand has an indecomposable binary
tilting type. This produces exact orthogonal idempotents and
complementary inclusions and projections. Repeat the identical
parent-local construction on every actual copy of that parent
using the existing same-parent-type transports.

It remains to identify different summands with the same
binary type by actual image equivalences, rather than merely
by arbitrary basis identifications. Select one canonical
actual representative of each occurring highest weight \(u\).
For another piece of that type, find an invertible binary
coefficient intertwiner \(\overline f\) by the same
highest-weight-line test, and put \(\overline g=\overline f^{-1}\).
The actual small corner modules between the pieces are computed
by applying their projections and inclusions on the parent
corner generators. Their reductions contain all the required
binary intertwiners, so lift \(\overline f,\overline g\) to
\(f,g\) in the two actual corner modules by linear elimination.
These maps preserve weights. Since \(gf\equiv I\bmod2\),
\[
 (gf)^{-1}=\sum_{j=0}^{a-1}(I-gf)^j
\]
is an element of the actual source corner. Hence
\((gf)^{-1}g\) is the inverse of \(f\) and is in the reverse
actual corner. This gives actual matrix-unit equivalences
with the fixed canonical representative. Express each local
piece in its common canonical coordinates by these equivalences;
the inclusions and projections in invariant 3 retain their
exact orthogonality and completeness. Their reductions also
retain the same binary coefficient action.

Finally the actual module \(\mathcal B_{v,u}(n)\) between a
canonical source and target occurrence is obtained by applying
their full-precision projections and inclusions to the
corresponding computed parent module. The projected generator
lists span that module exactly by independent support of the
parent corners. The new idempotents isolate individual child
copies; their actual matrix-unit equivalences identify the
modules of every pair of occurrences with the same types and
transport all supports independently. Conversely any actual
endomorphism has the prescribed block entries by projection.
This verifies invariant 2 and completes the induction.
The multiplicity of each new type is obtained by summing
the numbers of its local children weighted by the corresponding
previous multiplicities. Only small transition and corner
matrices have been computed.

The distinction from an unsigned integral lifting theorem
is essential: only the binary image identifies which idempotents
and equivalences must be lifted. Every higher-precision lift
above is constructed inside an already computed actual
super-permutation corner. No identification of the ordinary
integral exterior image with an unsigned or super coefficient
commutant is assumed.

\subsubsection*{4. Complexity, grade restriction and Smith counts}

At step \(n\) there are \(O(n+1)\) retained types, each of rank
at most \((n+1)^2\); the parent shape \(A_r\) has rank at most
\(2n^2\). The sum of the numbers of ambient matrix coordinates
over all ordered parent-type pairs is bounded by
\[
 \left(\sum_r\dim_R A_r\right)^2=O((n+1)^6).
\]
The length \(\log_2|\bigoplus_{r,t}\mathcal B'_{t,r}|\) is at
most \(a\) times this bound. Each accepted generator in closure
strictly increases that integral length, hence there are at
most \(a\,O((n+1)^6)\) acceptances. A queue of accepted generators
suffices: on processing one, compose it on either side with
all currently retained compatible generators. Stability under
these products implies stability under all products by
bilinearity, so the resulting closure is exact and polynomial.

All remaining operations are binary coefficient linear systems,
binary elimination on actual residues, finite-ring matrix
products and inverses, and the polynomial iterations and
projections described above. The two polynomial root actions
have degree at most \(n\), and every parent splits into at most
its rank many pieces. The entries have \(a\) bits, and finite
chain-ring elimination is polynomial in \(a\) and the small
matrix dimensions. Multiplicities and counts have \(O(n)\)
bits. There are \(N\) recursion steps, with absolute polynomial
exponents independent of \(a\). This establishes polynomial
bit complexity in \(N,a\), not in \(N,\log a\).

After step \(n=N\), retain weights \(N-2k\), \(k\in K\), in the
chosen canonical bases. Every change of basis preserved exact
total weight; conjugation by these matrices induces an
invertible ambient graded linear map at precision \(a\).
The ambient \(\mathcal M_K\otimes R\) is the direct sum of
the ordered actual copy-pair matrix blocks restricted to
these weights. Restriction of the entire actual image shows
that the image of \(S_K\) at this precision is precisely the
direct sum of the projected \(\mathcal B_{t,r}\), with
multiplicity \(b_r b_t\).
Project each complete corner generator list jointly to the
selected weights; this does not assert independent attainment
within a single corner on different weights.

Compute chain-ring Smith pivots of each projected small
module, or equivalently its log-image lengths \(\ell_j\) at
each \(2^j\), \(1\leq j\leq a\). By~\eqref{eq:lengths},
\(A_j=\ell_j-\ell_{j-1}\) counts valuations below \(j\).
Sum the counts with multiplicity \(b_r b_t\), then take consecutive
differences to recover exact valuations below \(a\).
Projection after constructing the actual full image avoids an
unjustified lifting of individual-slice vertical relations.
For example \(N=2,K=\{0,2\}\) gives the two factors \(1,2\).
The procedure includes all selections, including the empty
selection. This proves the claimed uniform dyadic algorithm.

\subsubsection*{5. An affine inclusion valid over the integers}

For \(N\geq2\) let \(F\) be the \(N\) by \(N-1\) matrix with
columns \(f_i=e_i-e_N\), and write
\[
 B(Y)=I_N+FYF^{\mathsf T}
\]
for the generic affine balanced matrix with independent entries
of \(Y\). It has row and column sums one. Denote by
\(\mathcal C_{\mathrm{aff}}\) the integral span of the
simultaneous coefficient matrices of
\(\bigoplus_{k=0}^N\bigwedge^k B(Y)\); write \(\mathcal C_K\)
for its projection to the given grades.
Every integral row- and column-sum-one matrix has this form,
since its difference from \(I_N\) has zero sums and is uniquely
determined by its upper-left block. Evaluation at the matrices
of permutations proves
\(S\subseteq\mathcal C_{\mathrm{aff}}\) and
\(S_K\subseteq\mathcal C_K\).

For a vector \(u\) and a covector \(v\), let
\(\varepsilon(u)\) and \(\iota(v)\) denote exterior creation and
contraction. The exterior operator of \(I+uv\) on all grades
is \(I+\varepsilon(u)\iota(v)\), by expanding the wedge
product (two replacements by the same vector vanish).
Put \(D_{ij}=\varepsilon(f_i)\iota(f_j^{\mathsf T})\).
The difference of the identity and the transposition \((i,N)\)
is \(D_{ii}\) on the exterior algebra.
The corresponding difference for \((i,j)\) is
\(D_{ii}+D_{jj}-D_{ij}-D_{ji}\); hence the symmetric sum
\(D_{ij}+D_{ji}\) also belongs to the actual integral algebra.
The anticommutator identity
\[
 \iota(v)\varepsilon(u)+\varepsilon(u)\iota(v)=v(u)I
\]
gives for distinct \(i,j\)
\[
 [D_{ii},D_{jj}]=D_{ij}-D_{ji},
\]
since \(f_i^{\mathsf T}f_j=f_j^{\mathsf T}f_i=1\).
Thus \(2D_{ij}\) belongs to the integral simultaneous image
for every \(i,j\), including the diagonals.

For ordered subsets \(I=(i_1,\ldots,i_d)\) and
\(J=(j_1,\ldots,j_d)\) of the anchored index set define
\[
 E_{I,J}=
 \varepsilon(f_{i_1})\cdots\varepsilon(f_{i_d})
 \iota(f_{j_d}^{\mathsf T})\cdots\iota(f_{j_1}^{\mathsf T}).
\]
Normal ordering a product of \(d\) operators \(D_{ij}\)
using the anticommutator identity gives a leading term
\(E_{I,J}\) with unit sign, plus integer linear combinations
of terms with fewer creation/contraction pairs. Repeated
exterior factors in a leading term vanish. By induction on \(d\),
multiplying this product by \(2^d\) and subtracting the lower
normally ordered terms (their earlier scales divide \(2^d\))
gives \(2^dE_{I,J}\in S\).
For \(d=0\) this is the identity.

The simultaneous polynomial exterior expansion is
\begin{equation}\label{eq:ordinary-coeff-expand}
 \bigoplus_{k=0}^{N}\bigwedge^k(I_N+FYF^{\mathsf T})
   =\sum_{d,I,J:\,|I|=|J|=d}
       \det(Y[I,J])\,E_{I,J}.
\end{equation}
Indeed, choose the \(d\) input vectors replaced in a wedge;
their evaluations under the chosen covectors occur as a
determinant, followed by the wedge of the chosen output
vectors. This is exactly the indicated creation/contraction
operator with the replacement signs, and Cauchy--Binet on the
replacement coefficient matrix supplies the minor of \(Y\).
There is no division by a factorial. In particular the
coefficient operators are integral linear combinations of
operators of length at most \(N-1\).
We have proved the self-contained inclusions
\begin{equation}\label{eq:ordinary-affine}
 2^N\mathcal C_{\mathrm{aff}}\subseteq S\subseteq
 \mathcal C_{\mathrm{aff}},\qquad
 2^N\mathcal C_K\subseteq S_K\subseteq\mathcal C_K .
\end{equation}
Thus \(S_K\) and \(\mathcal C_K\) agree over \(\Z_{(p)}\)
at every odd prime \(p\) and have equal rational spans.
The upper scale in~\eqref{eq:ordinary-affine} suffices for
the algorithm; no sharp preceding conductor is assumed.

\subsubsection*{6. Exact sparse local coefficient tables}

Work over \(R_p=\Z_{(p)}\), where \(p\) may equal two for the
precision argument. If \(p\nmid N\), split the coordinate
module as \(H\oplus R_p z\), with \(H=\ker(\operatorname{aug})\)
and \(z=(1,\ldots,1)^{\mathsf T}\), using
\(\operatorname{aug}(z)=N\in R_p^\times\).
An affine balanced matrix acts as an arbitrary endomorphism
\(X\) of \(H\) and fixes \(z\). Its simultaneous exterior
coefficient span has one generator for each ordinary
row/column subset pair in \(H\) of the same size \(j\):
the same elementary matrix unit occurs on grades \(j\) and
\(j+1\), the latter with \(z\) adjoined.
Distinct pairs have disjoint matrix supports and are separately
generated by their order-preserving matching monomials in the
minors of \(X\). On restriction to \(K\), each generator
either retains a unit coefficient or vanishes. Hence
\(\mathcal C_K\) is primitive locally at all \(p\nmid N\).
Over \(\Q\) the same calculation proves that its rank is
\[
 \operatorname{rank}_K
  =\sum_{j\in J_K}\binom{N-1}{j}^{\!2},\qquad
 J_K=\{j:0\leq j\leq N-1,\ j\in K\text{ or }j+1\in K\}.
\]

Suppose now that \(p\mid N\), \(N\geq2\).
Use the basis \((a_0,b_0,W)\), where \(a_0=z\),
\(b_0=e_N\), and \(W=\{v:\operatorname{aug}(v)=0,\ v_N=0\}\)
has basis \(e_i-e_{N-1}\), \(1\leq i\leq N-2\).
Its determinant is \(\pm(N-1)\), which is a unit in \(R_p\):
subtract \(b_0\) from \(a_0\) and use the ordinary difference
basis on the first \(N-1\) positions. The augmentation covector
has coordinates \((N,1,0)\), and a balanced matrix fixes \(a_0\).
The generic local affine matrix is therefore
\begin{equation}\label{eq:ordinary-local}
 \begin{pmatrix}
 1&\alpha&R_0\\
 0&1-N\alpha&-N R_0\\
 0&V_0&X
 \end{pmatrix},
\end{equation}
where \(\alpha,R_0,V_0,X\) are independent parameters (with
\(R_0,V_0\) row and column respectively). The original anchored
coordinates \(Y\) and these coordinates are related by an
invertible affine change of parameters over \(R_p\):
both parameterize exactly the same free affine module.
Polynomial coefficient spans are invariant under this
change. The exterior change of basis on every grade is likewise
invertible over \(R_p\).

Fix an ordered ordinary \(W\)-row/column subset pair \(I,J\)
of sizes \(i,j\), respectively. A row or column has special
status \(s\in\{0,1,2\}\) according to how many of
\(a_0,b_0\) it contains (special coordinates come first in
the wedge). Occurrences require \(i+s=j+s'\).
In status one the order is \((a_0,b_0)\).
The exact coefficient groups for each ordinary pair are
as follows.
\begin{equation}\label{eq:ordinary-status}
\begin{array}{c|c|c}
\text{ordinary sizes}&\text{special cells}&
                 \text{coupled generator entries}\\ \hline
i=j &(00,11,22)&
   (1,I_2,1)\\[-1pt]
    &(00,11,22)&
   (0,L,-N),\quad L=\begin{pmatrix}0&1\\0&-N\end{pmatrix}\\[3pt]
i=j+1&(01,12)&
   ((0,1),(1,0)^{\mathsf T})\\[2pt]
j=i+1&(10,21)&
   ((1,-N)^{\mathsf T},-(N,1))\\
|i-j|>1&\text{none}&0
\end{array}
\end{equation}
For \(i=j\) there are two generators, associated to
\(\det X[I,J]\) and
\[
 D_{I,J}=\det\begin{pmatrix}
          \alpha&(R_0)_J\\
          (V_0)_I&X[I,J]
          \end{pmatrix}.
\]
The status \((1,1)\) block in~\eqref{eq:ordinary-local} has
coefficient matrix
\(\det X[I,J]\,I_2+D_{I,J}L\), by expansion along the
\(a_0\)-column and the \(b_0\)-row.
The status \((2,2)\) minor expands along the \(a_0\)-column
to \(\det X[I,J]-ND_{I,J}\); the \((0,0)\) coefficient
is \(\det X[I,J]\).
When the ordinary size increases by one, the \(a_0\)-column
vanishes on ordinary rows and the \(b_0\)-column contributes
the minor using \(V_0\) and \(X\); including \(a_0\) on both
sides gives the second occurrence. When the ordinary size
decreases by one, the special row on ordinary columns is
proportional to \((1,-N)^{\mathsf T}\) times the minor using
\(R_0\) and \(X\); including both special rows and one special
column yields the second entry \(-(N,1)\) times the same
minor, by expansion or adding \(N\) times the first special
row to the second. Cells \((0,2)\) and \((2,0)\) vanish by
the repeated-column or proportional-row constraints.
Empty ordinary determinants are interpreted as one.
Common sign choices of adjacent coupled wedges do not
alter the lattice calculation.

Each generator in~\eqref{eq:ordinary-status} occurs with
unit coefficient from an order-preserving matching monomial
of its determinant, using \(\alpha\) times the matching
monomial for \(D_{I,J}\). The row and column labels in the
monomials, including the labels of \(R_0,V_0\), recover \(I,J\),
and the monomial types are distinct across the two
equal-size and two adjacent-size cases. The coefficient module
therefore is the independent direct sum of the displayed
coupled groups over ordinary ordered subset pairs. There is
no independent selection of cells within a coupled generator.

For \(i=j\), the retained cells are the statuses whose total
grades \(i,i+1,i+2\) lie in \(K\). If the middle status
is retained, the diagonal and off-diagonal entries in its
status-one block provide independent unit pivots for the two
generators. The module is primitive even if the outer
statuses are selected as well. If the middle status is deleted
but both outer grades are retained, the restricted two vectors
are exactly \((1,1)\) and \((0,-N)\); their Smith factors over
\(R_p\) are \(1,N\), up to units.
If just one outer grade remains, the first generator has
unit coefficient there; if neither remains the group contributes
nothing. Each adjacent-size coupled generator has a unit entry
at every nonzero occurrence, and hence every nonzero restriction
of it is primitive. This exhausts the boundary cases as well,
including \(i=0,N-2\) and \(N=2\), when \(W\) has dimension zero.

Consequently over \(R_p\) with \(p\mid N\), the positive
local valuations of the saturation quotient for \(\mathcal C_K\)
are exactly
\[
 \underbrace{v_p(N),\ldots,v_p(N)}_{h_K},\qquad
 h_K=
 \sum_{\substack{0\leq i\leq N-2\\
                  i,i+2\in K,\ i+1\notin K}}
     \binom{N-2}{i}^{\!2}.
\]
There are no others. At odd \(p\) this is also the list
for \(S_K\), by~\eqref{eq:ordinary-affine}.
At every odd prime not dividing \(N\) there are no positive
valuations. Thus the missing middle grade between two
retained outer grades is exactly the condition for an
odd-primary affine defect; no additional hidden factor is
introduced by arbitrary sparse simultaneous selection.

\subsubsection*{7. Finite precision and the complete integral list}

At \(p=2\) the same table bounds the exponent of the quotient
of the saturation of \(\mathcal C_K\) by \(\mathcal C_K\)
by \(2^{v_2(N)}\), with trivial defect if \(N\) is odd.
Combining with~\eqref{eq:ordinary-affine}, over \(\Z_{(2)}\)
we obtain
\[
 2^{N+v_2(N)}(\mathcal C_K)_{\mathrm{sat}}\subseteq S_K.
\]
It follows that precision
\[
 a=N+v_2(N)+1
\]
detects every nonzero dyadic valuation by the actual corner
algorithm. This conservative bound is linear plus logarithmic
in \(N\) and self-contained. No sharper predecessor conductor
is needed.

The ordered \(p\)-primary lists combine into the integral
invariant-factor divisibility list. For every odd prime
dividing \(N\), the same last \(h_K\) factors have positive
valuation \(v_p(N)\). Hence, sorting the computed nonzero
dyadic factors in order of increasing valuation, multiply
precisely the last \(h_K\) by
\[
 N_{\mathrm{odd}}=N/2^{v_2(N)}.
\]
The others have odd part one. Each resulting integer divides
the next, and the local lists and the rational rank prove
that these are exactly the integral Smith factors.
No integer factorization is necessary.
The number of zero factors in the ambient is
\[
 \sum_{k\in K}\binom Nk^2-\operatorname{rank}_K.
\]
The numbers of distinct valuations and the bitlengths of
factors and multiplicities are polynomial in \(N\); thus the
run-length encoding is computed in polynomial bit complexity.
For \(N=1\), any nonempty selection has the primitive repeated
identity scalar, since the group is trivial. The dimension-zero
and empty-selection cases are immediate. This completes the
ordinary assertion of Theorem~\ref{thm:v2alg}.

The checker \texttt{ordinary-exterior-corners.py} implements
the actual finite-image recursion, including lifted idempotents
and transitions. It compares binary reductions against
coefficient Hom dimensions, tests the membership and lengths
of transported piece-pair corners, and compares projected
Smith counts with direct actual ordinary exterior group closure.
The independent checker \texttt{ordinary-odd-sparse.py}
uses literal integral group matrices and exact integer Smith
forms, and separate odd-prime-power closure controls on
larger sparse selections. The latter uses an additive
echelon at every prime-adic layer together with the multiples
by the prime of each accepted pivot, so its counts determine
finite module lengths rather than merely residue-field ranks.
The exact recorded outputs and commands are in
\texttt{checks/EIGHTH-PASS-RESULTS-2027-01-01.txt}.
These finite tests are controls of the proofs above, not
inferences of the unrestricted claims from small dimensions.

\subsection{Orientation-positive exterior Smith spectra and local generators}
\label{proof:orientation}

Let \(W_N\) be the group of signed coordinate permutations and \(W_N^+\) its determinant-one subgroup. For \(K\subseteq\{0,\ldots,N\}\), denote by \(W_K^+\) the simultaneous integral operator span of \(W_N^+\) in
\[
 M_K=\bigoplus_{k\in K}\End_{\Z}\!\left(\bigwedge\nolimits^k\Z^N\right).
\]
All selected grades use the same group-ring element. Write \(W_K\) for the corresponding full signed image.

\medskip\noindent\textbf{Theorem A (unified local operator corners).}
For both \(W_K\) and \(W_K^+\), every dyadic valuation less than \(a\), together with its multiplicity, is computable in uniform polynomial bit complexity in \(N,a\) by the actual finite-ring corner recursion for the ordinary symmetric group from Appendix~\ref{proof:ordinary}, with the local generators specified below. No integral super coefficient centralizer assertion is required.

\medskip\noindent\textbf{Theorem B (simultaneous Hodge saturation).}
For \(N\geq1\), the saturation \(C_K^+\) of \(W_K^+\) in \(M_K\) has the following description.
\begin{itemize}
\item For each \(0\leq s<N/2\) with \(K\cap\{s,N-s\}\ne\varnothing\), there is a full matrix block on the coordinate wedge space of dimension \(\binom Ns\). If both grades are selected, the two operators are tied by the integral Hodge identification; if only one is selected, the block is arbitrary on that grade.
\item If \(N=2k\) and \(k\in K\), the central operation is an arbitrary integral matrix commuting with the integral Hodge star \(\star\). In the ordered complement-pair basis \((e_I,\star e_I)\), every block between two pairs belongs to the primitive lattice \(\Z I_2+\Z J\), where
\[
 J=\begin{pmatrix}0&(-1)^k\\1&0\end{pmatrix}.
\]
\item Distinct complementary orbits and the central block are independent in the saturation.
\end{itemize}
Moreover,
\[
 2^{N-1}C_K^+\subseteq W_K^+\subseteq C_K^+,
 \qquad
 r_K^+=
 \sum_{\substack{0\le s<N/2\\K\cap\{s,N-s\}\ne\varnothing}}
 \binom Ns^2+
 \mathbf 1_{\{N\ \mathrm{even},\,N/2\in K\}}
 \frac{\binom N{N/2}^{\,2}}2 ,
\]
where \(r_K^+\) is the rational rank, with the final summand understood to be absent for odd \(N\). Hence there are no positive odd-prime Smith valuations. At \(N=0\) the group is trivial: the nonempty grade image has one unit factor. At \(N=1\) the formula gives a repeated scalar if both endpoint grades are selected, and the inclusion multiplier is one.

\medskip\noindent\textbf{Corollary C.}
The full integral Smith spectrum of \(W_K^+\), including zero ambient directions, is computable in polynomial bit complexity in \(N\), using precision \(a=N\) for \(N\geq1\), without factoring integers or enumerating the group or exterior bases. This completes the exact algorithmic operator-image Smith problem for ordinary, full signed and orientation-positive coordinate permutations in arbitrary simultaneous grades. The above conductor is a sufficient bound, not a sharpness or closed multiplicity assertion. Projected neighboring-hook quotients and the full integral Wedderburn embedding are separate questions.

\subsubsection*{Finite-corner recursion with signed generators}

Let \(V_a=(\Z/2^a\Z)^2\) have basis \(e_0,e_1\). The ordinary adjacent super-swap is
\[
 \tau(e_u\otimes e_v)=(-1)^{uv}e_v\otimes e_u .
\]
Define \(R_i\) on coordinate vectors by \(e_i\mapsto e_{i+1}\) and \(e_{i+1}\mapsto -e_i\), fixing the others. Its determinant is \(+1\), and its local exterior action is
\[
 \tau^+(e_u\otimes e_v)=(-1)^{uv+v}e_v\otimes e_u.
\]
Indeed the sign combines wedge reordering with the negative image of the second input coordinate. In the word order \(00,01,10,11\), the matrix is
\[
 [\tau^+]=
 \begin{pmatrix}
  1&0&0&0\\
  0&0&1&0\\
  0&-1&0&0\\
  0&0&0&1
 \end{pmatrix}.
\]

For \(N\geq2\) the rotations \(R_i\) generate \(W_N^+\). Their underlying transpositions generate \(\mathfrak S_N\), and \(R_i^2\) flips the signs of both adjacent coordinates. Such adjacent pairs span the even-sum hyperplane over \(\F_2\), since \(e_i+e_j\) is the telescoping sum of adjacent pairs. For any determinant-one signed permutation choose a rotation product with the same underlying permutation; their quotient is an even diagonal sign pattern. For \(N=1\) the determinant-one group is trivial.

Consequently \(W_n^+\) is generated by its embedded last-\((n-1)\)-slot subgroup \(W_{n-1}^+\) and the first-two-slot rotation. Modulo two its operators reduce to ordinary unsigned binary permutation operators, and the quotient onto \(\mathfrak S_n\) is surjective. Thus the binary image is the full coefficient commutant exactly as in the ordinary theorem. The actual recursion of Appendix~\ref{proof:ordinary} applies with \(\tau\) replaced by \(\tau^+\): the parent modules, actual lower-image copy projections and identity equivalences, local transitions from \(V_a\otimes C_q(n-2)\), and the template
\[
 (1\otimes p_{t,m\mid q})
       (\tau^+\otimes 1_{C_q})
       (1\otimes i_{r,l\mid q})
\]
have identical support and complexity properties. Each rotated template is independently isolated by actual parent projections, then transported to any same-type copy by actual matrix units. Every template block is thus independently attainable. Conversely assembling the local rotation and embedded lower algebra gives exactly the signed-rotation image. Closure under additions and products takes polynomially many accepted matrices by the finite-module length bound. Binary idempotents and same-type equivalences lift within these \emph{actual} finite image corners by polynomial correction and finite geometric inversion, just as in the ordinary proof. The full binary coefficient commutant is needed only for locating the residue intertwiners; no equality with that commutant over the entire chain ring is asserted.

For \(W_N\), the last-\((n-1)\)-slot full signed group, the ordinary first-two-slot swap, and an independent first-coordinate sign flip suffice (the last generator is essential when \(n=1\)). Their templates consist of those for \(\tau\) and the diagonal operators
\[
 (I-2D_{\mathrm{anchor}})\otimes I_{C_r(n-1)}
\]
on each parent type, where \(D_{\mathrm{anchor}}\) is zero on \(e_0\) and one on \(e_1\). Parent projections isolate these templates, and the lower algebra supplies the identity transports. The full binary image is again the ordinary unsigned coefficient commutant.

At fixed precision all operators preserve total weight. The actual parent and canonical basis changes preserve these weights and are invertible over the chain ring. After restriction to simultaneous grades \(K\), the image is the direct sum of the projected canonical corner modules repeated by their source and target copy multiplicities, as in the ordinary proof. In particular sparse \(K\) does not require injectivity of binary restriction or an assumption that all slice relations are full relations. Parent shapes and generator lists remain polynomial in size; accepted image additions are bounded by \(a\) times the polynomial total block coordinate count. Only the finitely many local generator matrices change, not their dimensions or precision. This proves Theorem A.

The full signed uniform algorithm was independently established by the anchor-XOR method, which also supplies the simultaneous conductor bound \(2^{\lfloor N/2\rfloor+1}\). The present recursion is an alternative, not a different sharp-conductor assertion.

\subsubsection*{Primitive saturation of the orientation-positive image}

Let \(E\subseteq W_N^+\) consist of all diagonal signs of product \(+1\). For \(N\geq1\) its order is \(q=2^{N-1}\), and it acts on \(e_I\) by the character
\[
 \chi_I(u)=\prod_{i\in I}u_i,\qquad
 u=(u_1,\ldots,u_N)\in E .
\]
Two such characters coincide precisely when \(I=J\) or \(I=J^c\): the parity vector of their symmetric difference annihilates the even-sum sign hyperplane exactly when it is zero or the all-ones vector. Thus the character spaces of \(E\) in the full exterior word module are indexed by complement classes \([I]=\{I,I^c\}\). A class has two basis vectors \(e_I,e_{I^c}\), one or both retained according to \(K\); both are retained together if their sizes coincide. This also covers the single endpoint class when \(N=1\).

The integral Hodge map satisfies \(\star e_I=\pm e_{I^c}\), with sign given by the wedge pairing into the orientation line, and \(\star^2=(-1)^{k(N-k)}\) on grade \(k\). Orthogonal determinant-one transformations commute with the Hodge map between complementary grades, by exterior pairing and orthogonality. On the central grade, \(\star^2=(-1)^k\). Hence \(W_K^+\) is contained in the integral lattice \(C\) of grade-preserving maps having identical Hodge-related blocks on jointly retained complementary grades, and commuting with \(\star\) on the central grade. There are no further constraints in the definition of \(C\).

This lattice is primitive in \(M_K\). For \(s<N/2\), pair bases \(e_I\) and \(\star e_I\), ordered by the same \(s\)-subsets. These are signed, relabelled coordinate bases. If both grades are present, generators of \(C\) are duplicated coordinate matrix units with unit pivots; if one grade is present, its lattice is the full coordinate matrix lattice. For central \(k\) use the ordered pair basis \((e_I,\star e_I)\), choosing one representative from each complement pair. The Hodge map is the same matrix \(J\) on each pair. A block \(X\) between two pairs satisfies \(JX=XJ\) exactly when
\[
 X=aI_2+bJ,\qquad a,b\in\Z .
\]
The two independent entries \((1,1)\) and \((2,1)\) are unit pivots, so this is a primitive rank-two lattice in \(\mathrm{Mat}_2(\Z)\). All pair-of-pairs choices are independent, and distinct complementary orbits occupy disjoint grade coordinates. The asserted rank follows. Neither decomposition into complex eigenvectors nor inversion of two is needed for either central Hodge sign.

For a complement class \(A=[I]\), the integral group sum
\[
 qP_A=\sum_{u\in E}\chi_I(u)\rho(u)
\]
is \(q\) times the coordinate projector onto that character space, simultaneously on all selected grades. On \(e_J\) the sum is \(q\) if \(\chi_J=\chi_I\), and zero otherwise by pairing terms with an element on which their product is \(-1\). It vanishes on all other complement classes.

In a noncentral complementary orbit, choose source and target classes represented by \(s\)-subsets \(I,J\), and an ordinary permutation taking \(I\) to \(J\). Multiply by one sign flip if necessary to make its determinant \(+1\). It transports \(e_I\) to \(\pm e_J\), and by Hodge commutation transports \(\star e_I\) to the same sign times \(\star e_J\). Multiplying by \(qP_A\) on the right kills all other source classes, giving precisely \(q\) times the coordinate matrix unit on either or both selected grades, up to a common sign.

In the central grade choose orientation-positive signed permutations taking \(I\) to \(J\) and \(I\) to \(J^c\), by the same determinant adjustment. The first sends \(e_I\) to \(\pm e_J\) and \(\star e_I\) to \(\pm\star e_J\) with the same sign; the supported block is \(\pm I_2\). The second sends \(e_I\) to \(\pm\star e_J\), hence \(\star e_I\) to \(\pm\star^2 e_J\) with the same sign; the block is \(\pm J\). Multiplying each by \(qP_A\) realizes \(q\) times the two primitive generators for every pair of pairs. For \(N=2\), \(J^2=-I\); for \(4\mid N\), \(J^2=I\). A central character class is confined to its unique grade, and a noncentral class to its complementary orbit, so no additional grades are affected.

Therefore \(qC\subseteq W_K^+\subseteq C\). Primitivity and equality of rational spans identify \(C=C_K^+\). All nonzero Smith factors are powers of two at most \(2^{N-1}\). Theorem A at precision \(a=N\) gives the entire spectrum, and \(r_K^+\) together with the ambient rank \(\sum_{k\in K}\binom Nk^2\) determines the zero directions. This proves Theorem B and Corollary C.

\subsubsection*{Exact controls}
The orientation-positive corner checker implements actual adjacent signed rotations, optional ordinary swaps and first-slot sign flips; it compares cumulative selected-grade Smith layers with independent signed group-word closure. It covers both central Hodge signs at \(N=2,4,6\), off-center complementary pairs, sparse even selections, full simultaneous and endpoint selections, and checks rank against the primitive saturation formula. A second checker independently enumerates the determinant-one signed-permutation columns only at small dimensions, computes integer Smith form with SymPy over \(\Z\), and compares all nonempty selections for \(N\leq3\) and five selections at \(N=4\) with the recursion and power-of-two bound. These finite controls support the uniform proof rather than replace it.

\subsection{Uniform neighboring-hook ties and the central sign-twist law}
\label{proof:ties}

Let \(N\ge2\), \(1\le k\le N-1\), and let
\(H_{\mathbb Z}=\ker(\operatorname{aug}:\mathbb Z^N\to\mathbb Z)\).
Put \(X=\bigwedge^kH_{\mathbb Z}\), \(Y=\bigwedge^{k-1}H_{\mathbb Z}\).
Write \(P_X,P_Y\) for the actual projected integral permutation orders
and \(A\subseteq P_X\oplus P_Y\) for the simultaneous image. The
relative additive group is
\[
 G_{N,k}=(P_X\oplus P_Y)/A.
\]
It concerns the actual projected orders, not their separate ambient
saturations. The word representation in degree \(k\) is an integral
extension of the two hooks rather than an integral direct sum at all primes.

\begin{theorem}[Uniform relative ties]
The complete integral invariant factors of \(G_{N,k}\) are computable
in polynomial bit complexity in \(N\), without factoring integers or
enumerating hook bases or permutations. At precision \(a=N+v_2(N)\),
the actual ordinary corner multiplicities \(b_r\) give the exact
decomposition
\begin{equation}\label{eq:ties-small}
 (G_{N,k})_2\cong\bigoplus_{r,t}G_{t,r}^{\oplus b_rb_t},
\end{equation}
where the small groups \(G_{t,r}\) are defined below.
For \(p\) odd, the primary group is
\[
 (G_{N,k})_p\cong
 \left(\mathbb Z/p^{v_p(N)}\mathbb Z\right)^{h^2},
 \qquad h=\binom{N-2}{k-1}.
\]
The exact exponent of the integral group is \(N\).
\end{theorem}

\begin{theorem}[Local Clifford freeness]
For even \(N>0\), at every dyadic precision \(a\), every retained
canonical actual word block \(C_r\) is a free graded module, with
shifted generator weights, over
\[
 D_N=(\mathbb Z/2^a\mathbb Z)\langle d,u\rangle/
                 (d^2,u^2,du+ud-N).
\]
Here \(d\) is contraction by augmentation and \(u\) is exterior
creation by \(z=(1,\ldots,1)\). A free generator \(g\) has basis
\(g,dg,ug,dug\) of relative degrees \(0,-1,1,0\).
The actual ordinary corner maps are graded maps between these modules.
\end{theorem}

\begin{theorem}[Central sign-twist identity]
Suppose \(N=2k\), and put \(d_0=\binom{N-1}{k-1}^2\).
Inside \(P=P_Y\), let \(E\) be the span of the ordinary even
permutations. If the nonunit invariant factors of \(P/E\) are
\(d_1\mid\cdots\mid d_m\), then
\begin{equation}\label{eq:ties-central}
 G_{N,k}\cong(\mathbb Z/2\mathbb Z)^{d_0-2m}
       \oplus\bigoplus_{j=1}^m(\mathbb Z/(2d_j)\mathbb Z)^2.
\end{equation}
The exponent of \(P/E\) is \(N/2\), and its odd-primary rank at
each \(p\mid N\) is \(h^2/2\).
Every central tie has exactly \(d_0\) positive dyadic valuations;
every integral factor greater than \(2\) occurs in duplicate pairs.
When \(N\equiv2\pmod4\) the formula simplifies to
\begin{equation}\label{eq:ties-central-closed}
 G_{N,k}\cong(\mathbb Z/2\mathbb Z)^{d_0-h^2}
                   \oplus(\mathbb Z/N\mathbb Z)^{h^2}.
\end{equation}
The statements include \(N=2\), with no odd factors. For
\(v_2(N)>1\), \eqref{eq:ties-central} is exact in terms of the
actual alternating projection quotient; no closed formula for
all its multiplicities is asserted.
\end{theorem}

\subsubsection*{Contraction and creation inside actual copies}

On the full word exterior algebra \(T_n\), contraction \(d\) by
augmentation and creation \(u\) by \(z\) commute with ordinary
permutations simultaneously in every grade. The exterior identities
are \(d^2=u^2=0\) and \(du+ud=nI\). With the tensor decomposition
\(T_n=V\otimes T_{n-1}\), \(V=\langle1,e_1\rangle\), and parity
operator \(Z=\operatorname{diag}(1,-1)\), they satisfy
\[
 d_n=d_1\otimes I+Z\otimes d_{n-1},\qquad
 u_n=u_1\otimes I+Z\otimes u_{n-1}.
\]
Indeed an operation on the later slots crosses the first occupied
slot precisely when its bit is one. Here \(d_1(e_1)=1\),
\(u_1(1)=e_1\), with the other values zero.

Over \(R_a=\mathbb Z/2^a\mathbb Z\), all actual copy idempotents and
same-type individual identity transfers commute with \(d,u\).
Consequently both operators are copy-diagonal on
\(T_n\otimes R_a=\bigoplus_r C_r^{\oplus b_r}\), and have identical
local matrices on copies of a type. Compute them recursively using
the tensor rule on \(V\otimes C_r(n-1)\) and the stored actual
projection \(p\) and inclusion \(i\) of a child, obtaining
\(p d_{\rm parent}i\) and \(p u_{\rm parent}i\). Cross-child blocks
vanish by commutation, and the canonical supported changes of basis
preserve this identification on every occurrence of the child.
Only polynomial-size matrix products are added. This argument
does not identify higher-precision corners with the full coefficient
commutant.

With \(b=e_N\), \(\operatorname{aug}(b)=1\), the integral sequence
\[
 0\longrightarrow\bigwedge^kH_{\mathbb Z}
 \longrightarrow\bigwedge^k\mathbb Z^N
 \xrightarrow{d}\bigwedge^{k-1}H_{\mathbb Z}\longrightarrow0
\]
is split over \(\mathbb Z\): use
\(\mathbb Z^N=H_{\mathbb Z}\oplus\mathbb Z b\), so contraction sends
\(b\wedge y\) to \(y\). It stays exact under reduction.
Let \(h_0\) denote creation by \(e_N\); then \(dh_0+h_0d=I\).
For an actual copy projector \(P\), the homotopy \(Ph_0P\)
contracts that copy, since \(dP=Pd\) and \(P^2=P\) give
\(dPh_0P+Ph_0Pd=P\). Image and kernel are thus free direct summands in each
degree over the local chain ring (complementary projective modules
are free). Every local differential has only unit and zero pivots.
Unit elimination produces explicit kernel/quotient bases, without
dividing by a nonunit.

For even \(N\), the binary tilting types have even highest weight.
The type \(T(0)\) cannot occur because its contraction is zero in
its unique weight, contradicting exactness of a nonzero copy.
For positive even highest weight \(r\), the characteristic-two
tilting tensor theorem gives
\[
 T(r)=T(2)\otimes T((r-2)/2)^{(1)},\qquad
 T(2)=V_{\mathbb F_2}\otimes V_{\mathbb F_2}.
\]
The degree-one root coefficients vanish on a Frobenius twist.
In the binary tensor the operators \(d,u\) are the two
degree-one root coefficients (the super signs reduce to \(+1\)).
On \(T(2)\) the vector \(g=e_0\otimes e_1\) gives the four basis
vectors \(g,dg,ug,dug\), respectively
\[
 01,\quad 00,\quad 11,\quad 01+10 ,
\]
where the bit strings denote tensor basis vectors. Thus each binary
type is free over \(\mathbb F_2[d,u]/(d^2,u^2)\), with homogeneous
generators obtained by tensoring \(g\) with a weight basis of the
remaining twisted module.

Over \(R_a\) the defining relations of \(D_N\) reduce all words to
\(1,d,u,du\). These four monomials are independent by their action
on a free rank-four module with the following table:
\[
\begin{array}{c|cccc}
 &g&dg&ug&dug\\ \hline
 d&dg&0&dug&0\\
 u&ug&Ng-dug&0&Nug
\end{array}
\]
The displayed actions satisfy the defining relations and their
values at \(g\) contain all four basis vectors.
Lift each homogeneous binary generator in a canonical \(C_r\)
to the same weight over \(R_a\). The concatenated basis matrix
of its four images is invertible modulo \(2\), hence over \(R_a\).
This gives actual graded freeness. For a generator of degree \(b\),
the vectors \(dg,dug\) give kernel coordinates in degrees
\(b-1,b\); \(g,ug\) give quotient coordinates in degrees \(b,b+1\).
Actual corner maps preserve degrees and commute with both
operators, hence are restricted graded \(D_N\)-linear maps.
We do not claim that every graded \(D_N\)-linear map belongs to
the actual ordinary order.

\subsubsection*{Small relative quotients and precision}

In degree \(k\) let \(C_{r,k}\) be the weight-\((N-2k)\) part of
\(C_r\), and put
\[
 X_r=\ker(d|_{C_{r,k}}),\qquad Y_r=C_{r,k}/X_r.
\]
Choose a basis with \(X_r\) first, using the splitting just proved.
The corresponding full \(X\otimes R_a,Y\otimes R_a\) are direct
sums of these modules with multiplicities \(b_r\).
For each source/target pair of types \(r,t\), project the independent
actual corner \(B_{t,r}\) to degree \(k\). Its matrices have form
\[
 \begin{pmatrix}P&*\\0&Q\end{pmatrix},
 \qquad P:X_r\to X_t,\quad Q:Y_r\to Y_t.
\]
Let \(J_{t,r}\) be the \(R_a\)-span of the pairs \((P,Q)\) from
the corner generator list, and define
\[
 L_{t,r}=\operatorname{pr}_XJ_{t,r}\oplus
              \operatorname{pr}_YJ_{t,r},\qquad
 G_{t,r}=L_{t,r}/J_{t,r}.
\]
The independent support of the actual corners survives these
projections. Both the joint and separate pair images decompose
with multiplicities \(b_rb_t\); taking quotients gives
\eqref{eq:ties-small} at the stated precision, even when one
local module is zero.

To justify the precision for the intrinsic relative group, let
\(L_0=\operatorname{End}_{\mathbb Z}(X)\oplus
\operatorname{End}_{\mathbb Z}(Y)\) and \(L=P_X\oplus P_Y\).
The integral affine inclusion proved above gives \(2^NC_k\subseteq S_k\)
for the degree-\(k\) balanced coefficient lattice \(C_k\).
We prove below that its pair projection contains \(N L_0\)
locally at \(p\mid N\), with the full pair ambient at \(p\nmid N\).
It follows that
\[
 2^{N+v_2(N)}(L_0\otimes\mathbb Z_{(2)})
                 \subseteq A\otimes\mathbb Z_{(2)} .
\]
Thus reducing \(A\subseteq L\subseteq L_0\) at precision
\(a=N+v_2(N)\) gives precisely the relative primary quotient.
Projection onto the hooks commutes with reduction by the integral
splitting using \(e_N\). This is not a computation of an index
in a smaller unverified precision.

Put \(s=v_2(N)\). We show below that \(N\) kills the relative
group, so the number of local cyclic factors of order at least
\(2^e\), \(1\le e\le s\), equals
\[
 \log_2|J_{t,r}+2^{e-1}L_{t,r}|
       -\log_2|J_{t,r}+2^eL_{t,r}|.
\]
This follows from the actual images of \(2^e\) on the quotient.
Finite-chain-ring pivot elimination computes these module
lengths from the small corner generators. Multiply each count
by \(b_rb_t\) and sum. There are polynomially many types,
polynomial-size matrices, ring entries of \(O(N)\) bits,
\(s\le\log_2N\) and multiplicities of \(O(N)\) bits.
The polynomial actual-corner recursion and the added local
matrix operations therefore give polynomial bit complexity.

\subsubsection*{Exact exponent and odd-primary formula}

Let \(Z=\sum_{i<j}(ij)\) in \(\mathbb Z[\mathfrak S_N]\).
Its scalar on \(\bigwedge^jH_{\mathbb Z}\) is
\(\binom N2-Nj\). To see this integrally, write the exterior
difference of a transposition from identity as the negative
rank-one derivation of
\((e_i-e_j)(e_i^t-e_j^t)\). Summing those operators on the
underlying space gives \(NI-z\operatorname{aug}\), which
restricts to \(NI\) on \(H_{\mathbb Z}\); its induced degree-\(j\)
derivation is \(NjI\). The neighboring scalars differ by \(N\).
Subtract either scalar from \(Z\), then multiply by preimages of
the separate orders, to obtain \(N(P_X\oplus P_Y)\subseteq A\).

For local coefficient constraints let \(R_p=\mathbb Z_{(p)}\).
If \(p\nmid N\), the affine balanced pencil is identity on the
constant line and arbitrary on \(H\) in the splitting
\(H\oplus R_p z\). Generic minors in the two different degrees
have distinct monomials and unit pivots, so the projected
coefficient pair is full. At odd \(p\) this equals the actual
pair by the integral affine inclusion \(2^NC_k\subseteq S_k\).

If \(p\mid N\), use the adapted basis \(a=z,\ b=e_N\) and
\(W=\ker(\operatorname{aug})\cap\{x_N=0\}\), whose determinant is
\(\pm(N-1)\), a unit. Put \(h_0=a-Nb\), so \(H=R_p h_0\oplus W\).
In grade \(k\), with status order
\[
 U=\bigwedge^kW,\quad A_0=a\wedge\bigwedge^{k-1}W,\quad
 B_0=b\wedge\bigwedge^{k-1}W,\quad
 Z_0=a\wedge b\wedge\bigwedge^{k-2}W,
\]
the affine coefficient table above gives precisely
\[
 \begin{pmatrix}
 X&0&Y&0\\
 Z&D&E&F\\
 -NZ&0&D-NE&0\\
 0&NG&G&H
 \end{pmatrix}
\]
with each independent block arbitrary. Infeasible degree blocks
are omitted. Applying it to \(U\) and \(A_0-NB_0\), and using
\(b\wedge \bigwedge^{k-1}H\) as quotient representative
(\(b\wedge h_0\wedge w=-Z_0\), \(A_0=NB_0\), \(U=0\) in the
quotient), gives
\[
 P=\begin{pmatrix}X&-NY\\Z&D-NE\end{pmatrix},
 \qquad
 Q=\begin{pmatrix}D&-NF\\-G&H\end{pmatrix}.
\]
The common middle size is \(h=\binom{N-2}{k-1}\).
The coefficient pair is exactly those matrices for which
\(P_{12},Q_{12}\) and \(P_{22}-Q_{11}\) are divisible by \(N\):
choose \(Y,F\) from the scaled offdiagonals, \(D=Q_{11}\),
\(E=-(P_{22}-Q_{11})/N\), and the other blocks directly.
In particular it contains \(N(L_0\otimes R_p)\), also for
\(p=2\). The separate projections have only their own
offdiagonal scales, so the map
\[
 (P,Q)\longmapsto P_{22}-Q_{11}\pmod{N}
\]
is surjective from their product to
\(\operatorname{Mat}_h(R_p)/N\operatorname{Mat}_h(R_p)\),
with exactly the joint kernel. At odd \(p\), joint and separate
coefficient images equal the actual orders by the affine inclusion.
This proves the claimed odd group, including the boundary grades.

For the exact exponent, \((I_X,0)\) belongs to the product
of the actual orders. If \(m(I_X,0)\in A\), then its middle
difference \(mI_h\) must satisfy the coefficient congruence at
every \(p\mid N\). Since \(h>0\), we have \(N\mid m\).
Together with the upper bound this gives exact order \(N\).
The complete invariant-factor list now follows by combining the
dyadic valuations (pad with units if necessary) with \(h^2\)
copies of the odd part \(N_{\rm odd}\) at the last positions,
in divisibility order. This needs no factorization of \(N_{\rm odd}\).

\subsubsection*{Proof of the central identity}

For \(N=2k\), the nondegenerate permutation-invariant dot product
on \(H_{\mathbb Q}\) identifies \(Y_{\mathbb Q}\) with its dual.
The perfect wedge pairing on \(H_{\mathbb Q}\), of dimension
\(N-1\), identifies \(X_{\mathbb Q}\) with
\(Y_{\mathbb Q}^*\otimes\bigwedge^{N-1}H_{\mathbb Q}\), whose
orientation line has sign character. Thus a rational isomorphism
\(T:Y_{\mathbb Q}\to X_{\mathbb Q}\) satisfies
\[
 \rho_X(g)=\operatorname{sgn}(g)\,T\rho_Y(g)T^{-1}.
\]
No unimodular identification of the original hook lattices is
needed: rational conjugation identifies their actual integral
additive orders since signs preserve integral spans.

In \(P=P_Y\), let \(E,O\) be the even and odd spans.
Then \(P=E+O\) and \(O=M_\tau E\) for a transposition \(\tau\).
After identifying the first order by \(T\), the joint image is
\[
 \{(e-o,e+o):e\in E,\ o\in O\}.
\]
Projection to the second factor is surjective, so the first
factor maps onto the relative quotient, with kernel
\(2(E\cap O)\) (set \(e+o=0\)). Therefore
\[
 G_{N,k}\cong P/2(E\cap O).
\]
Since \(G_{N,k}\) is finite, \(E\cap O\) has full rank.
The natural map \(P/(E\cap O)\to P/E\oplus P/O\) is an
isomorphism: given \(x+E,y+O\), write \(y-x=e+o\), and
\(x+e=y-o\) represents both. Left multiplication by \(M_\tau\)
swaps \(E,O\), yielding \(P/E\cong P/O\). Consequently
\(P/(E\cap O)\cong (P/E)^2\).
The rank of \(P\) is \(d_0=\binom{N-1}{k-1}^2\) by its full
rational coefficient image. Thus the Smith factors of \(E\cap O\)
in \(P\) consist of two copies of each \(d_j\) with \(d_0-2m\)
units. Multiplying the sublattice by two doubles every factor,
which gives \eqref{eq:ties-central}.
The exact exponent \(N\) implies \(\exp(P/E)=N/2\);
its odd rank is \(h^2/2\) by the odd-primary formula.
For \(k\ge2\), \(h=2\binom{2k-3}{k-2}\), so this half rank
is integral. If \(v_2(N)=1\), all \(d_0\) dyadic factors
are two and the final \(h^2\) factors have odd part \(N/2\),
giving \eqref{eq:ties-central-closed}.

The corner and saturation inputs used here preserve actual supported
copy idempotents, same-type identity transfers and finite-ring
equivalences; no global unimodular lift of a chain-ring basis is
assumed. The independent small-block checks and full orientation
saturation controls in the accompanying reproduction material
corroborate these arguments, not an assertion that the conservative
precision is optimal.

\paragraph{Exact controls.}
The uniform relative-tie checker retains actual local contraction
and creation matrices, tests equality across occurrences, vanishing
of cross-child maps, the three Clifford identities, and split binary
exactness. Through \(N=6\) it chooses homogeneous Clifford
generators from the binary quotient by \(\operatorname{im}d+
\operatorname{im}u\), lifts them, and checks invertibility of each
four-column basis and the displayed local action table. It compares
the projected local quotient lengths with independent literal
anchored hook matrices, joint actual permutation-generator closure
and the product of separate finite images. Tested precisions use
the earlier sharper individual-grade conductor; the proof above
supplies a conservative independent bound. The separate integer
checker forms literal permutation columns and Hermite bases for
both hooks and their joint image, then solves their integral
coordinates in the product and computes exact Smith factors.
It also constructs \(P/E\) by literal even and all-permutation
Hermite bases at \(N=2,4\), obtaining respectively the trivial
group and two cyclic factors of order \(2\). The exact scripts
and recorded control outputs are identified in the reproduction
manifest; finite controls are not substitutes for the proofs.

\subsection{Exact even neighboring-hook shape and central alternating-order multiplicities}
\label{proof:block}

For \(N\geq2\) and \(1\leq k\leq N-1\), put
\[
 H_N=\ker(\aug:\Z^N\to\Z),\quad X=\bigwedge\nolimits^k H_N,\quad
 Y=\bigwedge\nolimits^{k-1}H_N,\quad
 h=\binom{N-2}{k-1}.
\]
Let \(P_X,P_Y\) denote the actual projected ordinary permutation operator orders, and \(A\) their simultaneous image. Thus \(G_{N,k}=(P_X\oplus P_Y)/A\). The preceding neighboring-hook theorem proves its exact exponent \(N\), its odd-primary factors and a uniform full algorithm. We determine its dyadic factor shape.

\medskip\noindent\textbf{Theorem A (normalized even hook order).}
Suppose \(N\geq2\) is even, \(n=N-1\) odd and \(R=\Z_{(2)}\). In the decomposition \(H_N\otimes R=W\oplus Rh_0\) constructed below let \(B\) be the actual simultaneous \(\mathfrak S_n\)-image on \(\Lambda W\), identified with the action on all hooks of \(\mathfrak S_n\). Let \(E^+,E^-,M\) be the creation/contraction modules defined below. The actual simultaneous \(\mathfrak S_N\)-image on
\(\Lambda(H_N\otimes R)=\Lambda W\oplus h_0\wedge\Lambda W\)
consists exactly of
\begin{equation}\label{eq:block-normalized}
 \begin{pmatrix}
 A_0 & -NU\\
 -V/n & A_0-(N/n)B_0
 \end{pmatrix},
 \qquad A_0,B_0\in B,\quad (U,V)\in M,
\end{equation}
with the three parameters independent. The second summand has the usual degree shift. The paired module \(M\) is the span of matched creation/contraction pairs plus independent doubles of \(E^+,E^-\). These are exact memberships over \(R\), with the explicit scales retained.

\medskip\noindent\textbf{Theorem B (all-grade neighboring tie shape).}
For even \(N\),
\begin{equation}\label{eq:block-shape}
 G_{N,k}\cong(\Z/N\Z)^{h^2}\oplus(\Z/2\Z)^{\delta(N,k)} .
\end{equation}
The residual multiplicity has a smaller-dimensional intrinsic description. Put \(j=k-1\) and let \(B_l,B_{l,m}\) denote the actual degree-\(l\), or simultaneous degree-\((l,m)\), projections of \(B\), with infeasible degrees zero. Define
\[
 G_{\mathrm{out}}=(B_k\oplus B_{k-2})/B_{k,k-2}.
\]
With the vectors \(u_i\), covectors \(l_i\) and action \(\rho\) defined below, let \(E^\uparrow,E^\downarrow\) be the spans of \(\varepsilon(u_i)\rho(g):\Lambda^j W\to\Lambda^{j+1}W\) and \(\iota(l_i)\rho(g):\Lambda^j W\to\Lambda^{j-1}W\), respectively. Let \(J^\uparrow\) be the span of the matched pairs on this common source grade. Put \(Q^\uparrow=(E^\uparrow\oplus E^\downarrow)/J^\uparrow\). Both \(G_{\mathrm{out}}\) and \(Q^\uparrow\) are killed by two, and
\begin{equation}\label{eq:block-delta}
 \delta(N,k)=\dim_{\F_2} G_{\mathrm{out}}+2\dim_{\F_2}Q^\uparrow .
\end{equation}
This intrinsic formula and the preceding uniform tie algorithm compute the multiplicity without integer factoring. If \(v_2(N)\geq2\), there are exactly \(h^2\) factors of valuation \(v_2(N)\), no valuations \(2,\ldots,v_2(N)-1\), and every other positive dyadic valuation is one. If \(v_2(N)=1\), there are \(h^2+\delta\) positive valuations, all one. For odd \(N\) the odd-primary theorem gives \(G_{N,k}\cong(\Z/N\Z)^{h^2}\). At either endpoint \(k=1,N-1\), the infeasible modules vanish in the residual formula and \(\delta=0\).

\medskip\noindent\textbf{Theorem C (closed central ties and alternating quotient).}
If \(N=2k\), put \(d_0=\binom{N-1}{k-1}^{\,2}\). Then
\begin{equation}\label{eq:block-central}
 G_{N,k}\cong(\Z/N\Z)^{h^2}\oplus
                (\Z/2\Z)^{d_0-h^2}.
\end{equation}
Let \(P\) be the actual \(\mathfrak S_N\)-projected order on \(Y\) and \(E\) its actual alternating-group suborder. For even \(N\geq4\) and \(k=N/2\),
\begin{equation}\label{eq:block-alternating}
 P/E\cong\bigl(\Z/(N/2)\Z\bigr)^{h^2/2}.
\end{equation}
For \(N=2\) the quotient is trivial. These formulas concern actual projected relative orders, not ambient Smith quotients or every pair in the full Wedderburn embedding. No unimodular identification of the original hook lattices with their rational sign twists is used. The residual noncentral elementary multiplicity has no asserted closed numerical formula.

\subsubsection*{The subgroup, rank-one operators and paired module}

Work over \(R=\Z_{(2)}\); \(n=N-1\) is a unit. In \(H_N\) take the anchored basis \(f_i=e_i-e_N\), \(1\leq i\leq n\), and set \(h_0=\sum_i f_i\). The subgroup \(\mathfrak S_n\) fixing the last coordinate permutes the \(f_i\). Let \(W\) be the augmentation-zero subspace in anchored coefficients. Since the anchored augmentation takes \(h_0\) to \(n\),
\[
 H_N\otimes R=W\oplus Rh_0 .
\]
In the natural anchored coefficient space \(R^n\), \(W\cong H_n\otimes R\) and its restricted dot product is unimodular (the root difference basis has Gram determinant \(n\)). The subgroup fixes \(h_0\), and we write \(\Lambda(H_N\otimes R)=\Lambda W\oplus h_0\wedge \Lambda W\) with \(h_0\) first.

For \(1\leq i\leq n\), set \(u_i=f_i-h_0/n\in W\) and let \(l_i\) be the \(i\)-th anchored coefficient restricted to \(W\). Thus
\[
 l_i(v)=\langle u_i,v\rangle,\qquad
 l_i(u_j)=\delta_{ij}-1/n,
\]
and the \(u_i\) span \(W\). The subgroup permutes vectors and covectors compatibly. For exterior creation and contraction write
\[
 U_i=\varepsilon(u_i),\quad V_i=\iota(l_i),\quad
 D_{ij}=U_i V_j,\quad D_i=D_{ii},
\]
and let \(\deg\) be the ordinary degree operator on \(\Lambda W\). Denote by \(B\) the actual simultaneous \(R\)-linear span of the subgroup action \(\rho\) on \(\Lambda W\). It is an algebra of graded endomorphisms. We have
\[
 \deg,\quad D_i,\quad D_{ij}+D_{ji},\quad 2D_{ij}\ \in B.
\]

Indeed a transposition \((i,j)\) acts on \(W\) as
\(I-(u_i-u_j)(l_i-l_j)\); its exterior difference from identity, taken as \(I-\rho((i,j))\), is
\(\varepsilon(u_i-u_j)\iota(l_i-l_j)\).
Expansion of the rank-one change proves this identity because terms with two replacements vanish. Summing over all transpositions gives \(n\deg\): the degree-one sum is \(nI-z\aug\), where \(z\) is the all-ones vector, and restricts to \(nI\) on \(W\). Its exterior extension as a degree-zero derivation is \(n\deg\). Similarly the sum of differences over transpositions incident to \(i\) gives \(\deg+nD_i\), since the degree-one star Laplacian on \(W\) is \(I+n u_i l_i\), by direct evaluation on an augmentation-zero vector. As \(n\) is a unit, \(\deg,D_i\in B\). Subtracting the transposition difference from \(D_i+D_j\) gives \(D_{ij}+D_{ji}\). For distinct \(i,j\), the anticommutation identity
\[
 \iota(l)\varepsilon(u)+\varepsilon(u)\iota(l)=l(u)I
\]
gives
\[
 [D_i,D_j]=l_i(u_j)D_{ij}-l_j(u_i)D_{ji}
          =-\frac{D_{ij}-D_{ji}}n .
\]
Hence \(2D_{ij}\in B\). The diagonal case is already known, and \(n=1\) gives the trivial zero-dimensional \(W\).

Define
\[
 \begin{split}
 E^+&=\operatorname{span}_R\{U_i\rho(g):g\in\mathfrak S_n,\ 1\leq i\leq n\},\\
 E^-&=\operatorname{span}_R\{V_i\rho(g):g\in\mathfrak S_n,\ 1\leq i\leq n\}.
 \end{split}
\]
They are \(B\)-bimodules: conjugation transports the index and right multiplication changes \(g\). The paired module is
\begin{equation}\label{eq:block-pair}
 M=\operatorname{span}_R\{(U_i\rho(g),V_i\rho(g))\}
     +(2E^+\oplus2E^-)\ \subseteq E^+\oplus E^- .
\end{equation}
It is stable under simultaneous left and right \(B\)-multiplication. Three elementary facts govern products:
\begin{itemize}
\item For arbitrary \(U\in E^+,V\in E^-\), both \(2UV,2VU\) belong to \(B\). On pure generators, move the intermediate permutation across creation or contraction by covariance, leaving a term of the form \(2D_{ij}\) or \(2(l_j(u_i)I-D_{ij})\), followed by a group operator. Linearity proves the claim.
\item If \((U,V),(U',V')\in M\), then \(UV'-VU'\in B\). For matched generators the identity is
\[
 \begin{aligned}
 &(U_i\rho(g))(V_j\rho(b))-(V_i\rho(g))(U_j\rho(b))\\
 &\qquad=
 \bigl(D_{i,g(j)}+D_{g(j),i}-l_i(u_{g(j)})I\bigr)\rho(gb).
 \end{aligned}
\]
This follows from covariance and anticommutation. The symmetric derivation sum is in \(B\). Every other expansion term involves an independent double from \eqref{eq:block-pair}, so belongs by the first fact.
\item Multiplying an independent correction by \(N/n\) places it in \(2E^+\) or \(2E^-\), since \(N\) is even and \(n\) is odd.
\end{itemize}
These statements concern intrinsic additive modules, not nonprimitive matrix residues. No rationally divided block is reduced before its scale is accounted for.

\subsubsection*{Exact normalized block algebra}

The subgroup acts as \(\operatorname{diag}(\rho(g),\rho(g))\) on the two summands. Let \(\tau_i=(i,N)\). Its action on \(H_N\) is the rank-one map \(I-f_i\ell_i\), where \(\ell_i(x)=\sum_j x_j+x_i\) on anchored coefficients. Its restriction to \(W\) is \(l_i\) and \(\ell_i(h_0)=N\). Since \(f_i=u_i+h_0/n\), its exterior action on \(y\in\Lambda W\) is
\[
 (I-D_i)y-\frac{h_0\wedge V_i y}{n}.
\]
On \(h_0\wedge y\), the contraction identity is
\[
 \iota(\ell_i)(h_0\wedge y)=Ny-h_0\wedge V_i y.
\]
Subtracting \(f_i\) wedged with this expression gives
\(-NU_i y+h_0\wedge(-I/n-D_i)y\).
Thus its exact generator matrix is
\[
 \rho(\tau_i)=
 \begin{pmatrix}
 A_i&-NU_i\\
 -V_i/n&A_i-NI/n
 \end{pmatrix},
 \qquad A_i=I-D_i\in B .
\]
The subgroup and one such transposition generate \(\mathfrak S_N\); all others are subgroup conjugates.

For closure of \eqref{eq:block-normalized}, use parameters \(A,B_0,U,V\) and \(A',B'_0,U',V'\) for two matrices. Their product has top-left block
\[
 A''=AA'+(N/n)UV'\in B
\]
and normalized off-diagonal entries
\[
 \begin{split}
 U''&=AU'+UA'-(N/n)UB'_0,\\
 V''&=VA'+AV'-(N/n)B_0V'.
 \end{split}
\]
The first two terms are paired by \(B\)-bimodule stability; the last terms are independent doubles. Thus \((U'',V'')\in M\). Subtracting the bottom-right block from \(A''\) and dividing by \(N/n\) gives exactly
\[
 UV'-VU'+AB'_0+B_0A'-(N/n)B_0B'_0\in B.
\]
Hence the proposed set is an algebra containing the identity and the generators, giving containment of the actual order.

Conversely the doubled diagonal \(B\) is the subgroup image. On \(\Lambda H_N\) the central sum \(T_N\) of transpositions acts as \(c_N I-N\deg_H\), \(c_N=\binom N2\), by the exterior derivation computation on augmentation-zero \(H_N\). Here \(\deg_H=\operatorname{diag}(\deg,\deg+I)\), whence
\[
 T_N-c_N I+N\operatorname{diag}(\deg,\deg)
 =\begin{pmatrix}0&0\\0&-NI\end{pmatrix}
\]
belongs to the actual order. Multiplication by a doubled diagonal element and by \(n^{-1}\in R\) supplies any independent bottom difference \(-(N/n)B_0\). Subtracting from \(\rho(\tau_i)\) its doubled diagonal and that bottom term yields the matched operator
\[
 \begin{pmatrix}0&-NU_i\\-V_i/n&0\end{pmatrix}.
\]
Right multiplication by doubled \(\rho(g)\) gives every matched translate. The commutator with \(\operatorname{diag}(\deg,\deg)\) preserves the upper term and negates the lower, because creation raises degree and contraction lowers it. Adding and subtracting the matched operator from this commutator gives the two independent doubled off-diagonal generators. Taking their subgroup translates and \(R\)-linear combinations realizes exactly \eqref{eq:block-pair}, independently of the diagonal parameters. This proves reverse containment and Theorem A.

The parameters describe the actual lattice: multiplication by the nonzero \(N\) identifies each scaled sublattice with its free underlying coordinates. We divide only these known scaled coordinates, not arbitrary ambient matrices.

\subsubsection*{Neighboring projections and separation of the \(N\)-factors}

In degree \(l\) the summands are \(\Lambda^lW\) and \(h_0\wedge\Lambda^{l-1}W\). The diagonal entries of \eqref{eq:block-normalized} are \(A_l\) and \(A_{l-1}-(N/n)(B_0)_{l-1}\), and the normalized off-diagonal maps are \(U_l:\Lambda^{l-1}W\to\Lambda^l W\) and \(V_l:\Lambda^l W\to\Lambda^{l-1}W\), with infeasible components zero. The diagonal and off-diagonal modules are independent integrally.

On degree \(r\) of \(\Lambda W\), the central sum \(T_n\) acts by \(\lambda_r=\binom n2-nr\). On adjacent degrees the gap is the unit \(n\); scalar interpolation using \(T_n\) splits their projected \(B\)-elements. On the triple \(k,j=k-1,k-2\), the middle degree splits independently of the two outer degrees by the polynomial
\[
 \frac{(T_n-\lambda_k I)(T_n-\lambda_{k-2}I)}
      {(\lambda_j-\lambda_k)(\lambda_j-\lambda_{k-2})},
\]
whose denominator is a unit. If an endpoint is infeasible, omit its factor. Thus
\(B_{k,j,k-2}=B_{k,k-2}\oplus B_j\).
On the outer pair the gap is \(2n\), so multiplication by the appropriate central linear difference followed by a unit scalar gives
\(2(B_k\oplus B_{k-2})\subseteq B_{k,k-2}\).
This proves that \(G_{\mathrm{out}}\) is elementary abelian.

The product of separate projections in degrees \(k,k-1\) has four independent diagonal entries in \(B_k,B_j,B_j,B_{k-2}\) by adjacent splitting. In the actual simultaneous diagonal image they are
\[
 A_k,\qquad A_j-(N/n)(B_0)_j,\qquad
 A_j,\qquad A_{k-2}-(N/n)(B_0)_{k-2}.
\]
Exactly two conditions apply: the middle difference belongs to \(NB_j\), and the outer pair belongs to \(B_{k,k-2}\). The first is immediate. The second follows because the unshifted outer pair is in \(B_{k,k-2}\), which already contains \(2B_{k-2}\) on the indicated component, and \(N/n\) is even. For sufficiency, choose \(A\in B\) with specified outer entries and specified third entry using the middle splitter; then choose \(B_0\) with \(j\)-component the appropriate middle difference divided by \(N/n\) and \(k-2\) component zero by adjacent splitting. No further linking constraint remains, and the relative diagonal quotient is
\begin{equation}\label{eq:block-diagonal}
 B_j/NB_j\oplus G_{\mathrm{out}} .
\end{equation}
The actual lattice \(B_j\) has rank \(h^2\), since the rational ordinary hook action of \(\mathfrak S_n\) has full endomorphism algebra on \(\Lambda^jW\). Its first quotient is intrinsically \((R/NR)^{h^2}\), even if \(B_j\) is a proper nonprimitive operator lattice.

In a single degree \(l\), the two normalized off-diagonal projections of \(M\) are independent. Indeed their input degrees \(l-1,l\) are adjacent; right multiplication by central interpolation polynomials splits them by input grade, and the matched generators attain each separate span. Write these spans \(E_l^+,E_l^-\). Thus the product of the two separate projected hook orders has independent normalized module
\[
 E_k^+\oplus E_k^-\oplus E_{k-1}^+\oplus E_{k-1}^- .
\]
The actual simultaneous off-diagonal image is the fourfold projection of \(M\). Regroup by source and target:
\((U_k,V_{k-1})\) have common source \(\Lambda^jW\) and outer targets \(\Lambda^kW,\Lambda^{k-2}W\); \((V_k,U_{k-1})\) have common target \(\Lambda^jW\) and outer sources. The same middle-versus-outer central polynomial, acting on the left, splits these two groups because \(M\) is stable under left \(B\).

Within the first group the matched image is exactly \(J^\uparrow\), including the explicit independent doubles: target degrees \(k,k-2\) have gap \(2n\), so left multiplication by the central linear differences and division by the unit \(n\) already gives twice each component separately within the matched image. Hence \(Q^\uparrow\) is killed by two. With infeasible endpoints only one target exists, so \(Q^\uparrow=0\).

The other group is adjoint-isomorphic to the first: the dot form on \(W\) is unimodular at two, the exterior pairings are perfect, the adjoint of \(\varepsilon(u_i)\) is \(\iota(l_i)\), and a group operator has adjoint \(g^{-1}\). Taking adjoints of the same-source pair yields a same-target pair, which by covariance has matched labels \(g^{-1}(i),g^{-1}\). Thus this is an exact \(R\)-linear isomorphism on separate image lattices and matched sublattices. The off-diagonal relative quotient is \(Q^\uparrow\oplus Q^\uparrow\).

The diagonal and off-diagonal modules were independent additively in \eqref{eq:block-normalized}. Projection to either hook preserves independence (disjoint matrix slots); rescaling known off-diagonal scales to their normalized coordinates is an isomorphism of their actual module, not an ambient automorphism. The relative local quotient therefore splits without extension as
\begin{equation}\label{eq:block-local}
 (G_{N,k})_2\cong
 (R/NR)^{h^2}\oplus G_{\mathrm{out}}\oplus Q^\uparrow\oplus Q^\uparrow .
\end{equation}
The preceding odd-prime relative formula gives, for each odd \(p\mid N\), exactly \(h^2\) factors of order \(p^{v_p(N)}\). The residual factors in \eqref{eq:block-local} are elementary two-groups. Combining the \(h^2\) copies of \(R/NR\) with their odd-primary counterparts by the Chinese remainder theorem yields \eqref{eq:block-shape} and \eqref{eq:block-delta}. When \(v_2(N)=1\) all dyadic factors have the same order, so the alignment remains valid. For odd \(N\) the previous exponent and odd-primary formula suffice. This proves Theorem B.

There is also a smaller intrinsic kernel description of \(Q^\uparrow\). The maps from the actual free lattice \(W\otimes_R B_j\),
\[
 f(u\otimes A)=\varepsilon(u)A,\qquad
 g(u\otimes A)=\iota(l_u)A ,
\]
where \(l_u\) is the dot covector of \(u\), are onto the two separate spans because the \(u_i\) span \(W\). The matched module is the joint image of \((f,g)\) using the common subgroup operator on grade \(j\). The additive subdirect-product quotient thus gives
\[
 Q^\uparrow\cong
 \frac{W\otimes_R B_j}{\ker f+\ker g}
 \cong
 \frac{W\otimes_R B_j}{\ker f+\ker g+2(W\otimes_R B_j)} .
\]
The second equality uses the proved elementary exponent. The kernels are primitive, because the two maps have free images, so the dimension is a binary sum-of-kernels rank of these intrinsic maps. It does not involve replacing \(B_j\) by its ambient reduced image. Together with the intrinsic binary relative quotient \(G_{\mathrm{out}}\), this supplies the smaller-subgroup formula claimed in the theorem.

\subsubsection*{All central multiplicities}

For \(N=2k\), let \(d_0,h\) be as in Theorem C. The central sign-twist law from the preceding neighboring-hook proof is established by rational conjugation of the actual projected hook orders, not by an unjustified integral basis identification: if \(d_1,\ldots,d_m\) are the nonunit invariant factors of \(P/E\), then
\[
 G_{N,k}\cong
 (\Z/2\Z)^{d_0-2m}\oplus
 \bigoplus_{r=1}^m(\Z/(2d_r)\Z)^2 .
\]
In particular its dyadic primary quotient always has precisely \(d_0\) positive factors. By \eqref{eq:block-shape} their number is \(h^2+\delta\). Hence \(\delta=d_0-h^2\), proving \eqref{eq:block-central} without any assumption on \(v_2(N)\). For \(N>2\), the only integral factors greater than two in \eqref{eq:block-central} are the \(h^2\) factors of order \(N\). The sign-twist law says these are exactly twice the nonunit factors of \(P/E\), each repeated twice; thus \(d_r=N/2\) and \(m=h^2/2\). The central binomial
\(h=\binom{2k-2}{k-1}=2\binom{2k-3}{k-2}\)
is even for \(N\geq4\). At \(N=2\) the alternating relative quotient is trivial directly. This proves \eqref{eq:block-alternating}, including when \(4\mid N\).

For noncentral \(k\), \(G_{N,k}\) is a quotient of either projected order, so
\[
 0\leq \delta\leq
 \min\left\{\binom{N-1}{k}^{\,2},
             \binom{N-1}{k-1}^{\,2}\right\}-h^2,
 \qquad
 \delta\equiv\dim_{\F_2}G_{\mathrm{out}}\pmod2 .
\]
Equation \eqref{eq:block-local} determines every order-\(N\) multiplicity independently of the residual rank and excludes intermediate positive dyadic valuations in all higher even grades. No inference about these multiplicities depends on numerical examples.

\subsubsection*{Exact controls and precision}
The normalized-even-hook checker constructs literal permutations in the anchored integral hook basis, converts them to the \(W,h_0\) basis modulo \(2^{a+v_2(N)}\), and extracts the normalized coordinates using their known divisibility by \(N\). It independently constructs \(B\) and \(M\), checks containment of every literal normalized vector, and compares finite-module lengths with the two copies of \(B\) and the paired module \(M\).

A second checker constructs the smaller residual modules from actual subgroup images and paired creation/contraction templates, using
\[
 \varepsilon(u_1)=\varepsilon(e_1)-\frac{\varepsilon(z)}n,
 \qquad \iota(l_1)=\iota(e_1^*)\big|_{\ker\aug}.
\]
It isolates each local template by actual copy projections, transports it by type matrix units, and takes independent paired left and middle-right products. It computes the elementary quotient lengths and compares the predicted relative multiplicities with the previously validated direct recursion on \(\mathfrak S_N\), rather than using that recursion to define the residual.

The finite checks may use sharper affine precision bounds from the preceding proof. For instance at \(N=12,k=4\), precision \(a=3\) suffices using conductor \(2^{\lfloor k/2\rfloor}=4\) for the outer pair and \(2^{\lfloor(k-1)/2\rfloor}=2\) for the common source, with one additional factor of two for independent doubles. Nothing in the structural theorem requires these sharp bounds: the elementary affine inclusion at odd \(n\) gives \(2^n\) times each ordinary endomorphism in \(B\), hence \(2^n\) times each ambient creation/contraction matrix unit in \(E^\pm\) (the \(u_i\) span \(W\) and the \(l_i\) its dual, and coordinate wedges realize the targets). The matched module contains twice every independent \(E^\pm\), so precision \(n+1\) bounds the full paired ambient index. This checks exactness without assuming the ambient projections primitive. The archived results distinguish the exact finite residual checks from the additional shape checks using the preceding direct relative-tie algorithm.

\subsection{Arbitrary simultaneous hook ties and an unbounded Pfaffian obstruction}
\label{proof:multitie}

For \(L\subseteq\{0,\ldots,N-1\}\), let \(S_L\) be the actual
integral span of coherent operators of \(\mathfrak S_N\) on
\(\bigoplus_{j\in L}\bigwedge^jH_N\), where
\(H_N=\ker(\operatorname{aug}:\mathbb Z^N\to\mathbb Z)\).
Write \(P_j=S_{\{j\}}\), \(D_L=\bigoplus_{j\in L}P_j\) and
\(G_L=D_L/S_L\). Distinct rational irreducible hooks are split,
so \(G_L\) is finite. Empty or singleton selections give zero.

\begin{theorem}[Odd-primary arbitrary ties]
Put
\[
 h_L=\sum_{\substack{j\in L\\ j+1\in L}}\binom{N-2}{j}^2.
\]
At every odd prime \(p\),
\[
 (G_L)_p\cong
    \bigl(\mathbb Z/p^{v_p(N)}\mathbb Z\bigr)^{h_L}.
\]
Thus the odd part is \((\mathbb Z/N_{\rm odd}\mathbb Z)^{h_L}\).
\end{theorem}

\begin{theorem}[Unbounded failure of pairwise sufficiency]
Let \(C_L\subseteq D_L\) be the tuples whose restriction to
every pair lies in the actual pair order.
For odd \(N\ge2r+1\), \(r\ge3\), take \(L=\{0,2,\ldots,2r\}\).
Then \(C_L/S_L\) has an element whose order is divisible by
\(2^{r-1-\lfloor\log_2r\rfloor}\).
Already for \(\mathfrak S_5\), \(L=\{0,2,4\}\) there is a
pairwise compatible nonjoint tuple. Thus even all nonneighboring
pair conditions do not present the entire joint order.
\end{theorem}

\begin{theorem}[Exact reduction for even (N)]
For even \(N\), the normalized block theorem of the preceding
section yields the direct decomposition into diagonal and
offdiagonal relative groups given in
\eqref{eq:multitie-diagonal}--\eqref{eq:multitie-off}.
This reduces every dyadic relative factor to explicit smaller
odd-subgroup modules. Quotient extensions in the offdiagonal
part are not assumed split.
\end{theorem}

\subsubsection*{Odd primes: exact coefficient occurrences}

Use the integral affine inclusion \(2^NC_{\rm aff}\subseteq S\)
on the full coordinate exterior algebra established above by
transposition commutators and normal ordering. At odd \(p\),
\(R=\mathbb Z_{(p)}\), actual and affine coefficient spans agree;
restriction to every selected hook preserves the equality.

If \(N\) is a unit, split \(R^N=H_N\oplus R z\).
The affine pencil is the identity on the constant line and a
generic endomorphism of \(H_N\). Its compound coefficients give
independent full matrix units in each hook degree (distinct
monomial degree and row/column supports). Hence no relative ties.

If \(p\mid N\), then \(N-1\) is a unit. Use \(a=z,\ b=e_N\)
and \(W=H_{N-1}\) in the first \(N-1\) slots. This adapted
basis has unit determinant and \(H_N=W\oplus R h\),
\(h=a-Nb\). The affine pencil fixes \(a\), preserves augmentation
and has independent generic entries \(X,V,R_0,\alpha\) such that,
in the basis \((W,h)\), it is
\[
 \begin{pmatrix}X&-NV\\R_0&1-N\alpha\end{pmatrix}.
\]
Indeed \(w\mapsto Xw+R_0(w)(a-Nb)\) and
\(b\mapsto b+V+\alpha(a-Nb)\), giving the displayed action on \(h\).
In \(\bigwedge W\oplus h\wedge\bigwedge W\) with consistent
signs, the minor \(\det X[I,J]\), \(|I|=|J|=j\), has two
diagonal occurrences: the top block of degree \(j\) and the
bottom block of degree \(j+1\). The latter equals that minor
minus \(N\) times the bordered determinant with
\(\alpha,R_0,V,X\). The pair coefficient span is generated
by \((1,1),(0,N)\). The monomial consisting of \(\alpha\)
times a chosen bijection of \(X[I,J]\) has unit coefficient
in that border and no other equal-size coordinate pair:
different row and column supports or degrees distinguish them.
Cross-blocks between ordinary sizes \(j,j\pm1\) are bordered
minors with just \(R_0\) or \(V\), with scale \(1\) or \(N\).
Each monomial identifies its unique row and column supports
and degree, and a chosen bijection and one bordering entry
give unit pivots. Mixed \(R_0,V\) monomials in equal-size borders
also specify their coordinate uniquely. Thus all these
coefficient modules are independent, with their scales.
Projection to \(L\) gives one cyclic \(N\) factor precisely
when both equal-size occurrences are retained; otherwise
there is no tie. There are \(\binom{N-2}{j}^2\) ordinary
subset pairs. Cross-block scalings occur equally in joint and
separate orders, so contribute no relative factor. This proves
the odd-primary theorem.

The same affine table at \(p=2\) contains \(N\) times the entire
raw product when \(N\) is even; when \(N\) is odd the full
product follows from the split constant line. With the affine
inclusion, precision \(a=N+v_2(N)\) suffices for the intrinsic
relative group. The small actual-corner contraction procedure
of Section~\ref{proof:ties} retains all selected kernel degrees
instead of just two adjacent projected hooks. Its integral
contracting homotopy makes restriction to kernels a split
free-module calculation. Corner copies remain independent, so
the product of the separate projected small modules modulo
their joint image, repeated by source/target copy-pair
multiplicities, gives the exact 2-primary group. This supplies
a polynomial-bit algorithm in \(N\) for all selections,
not a closed residual dyadic multiplicity formula. Combine
the odd factors on the last \(h_L\) invariant-factor
positions, padding with units if necessary.

\subsubsection*{The Pfaffian obstruction}

Suppose \(N\) is odd. In the anchored integral basis
\(f_i=e_i-e_N\), \(1\le i\le N-1\), the Gram matrix modulo
two is \(I+J\), \(J\) the all-one matrix of even size.
It is alternating and invertible, with inverse itself.
Consequently
\[
 \omega=\sum_{i<j}f_i\wedge f_j
\]
is an invariant bivector modulo two, representing the inverse
form. For an integral bivector \(\alpha\), define its divided
exterior power \(\gamma_t(\alpha)\) by the Pfaffian of its skew
coefficient matrix on each \(2t\)-subset. Over \(\mathbb Q\) it
equals \(\alpha^t/t!\); the Pfaffian coefficients and
torsion-freeness imply integral naturality, homogeneity
\(\gamma_t(c\alpha)=c^t\gamma_t(\alpha)\), and
\[
 \gamma_r(\alpha+\beta)=
         \sum_t\gamma_t(\alpha)\wedge\gamma_{r-t}(\beta).
\]
For \(L=\{0,2,\ldots,2r\}\), apply the integral linear evaluation
\[
 F_r(T)=\sum_{t=0}^r(-1)^{r-t}
     T_{2t}(\gamma_t(\omega))\wedge\gamma_{r-t}(\omega).
\]
For a permutation \(g\) this equals
\(\gamma_r(g\omega-\omega)\in2^r\bigwedge^{2r}H_N\);
hence it vanishes modulo \(2^r\) on the complete actual order.
The first \(2r\)-wedge coefficient of \(\gamma_r(\omega)\)
is one: the all-upper-one skew Pfaffian has recursion an
alternating sum of \(2r-1\) copies of the smaller Pfaffian,
starting from one. Thus the congruence is primitive.

Let \(m=2N\operatorname{lcm}(1,\ldots,r)\) and \(T=(m,0,\ldots,0)\).
This lies in the product of individual orders. The central
transposition sum \(Z=\sum_{i<j}(ij)\) has scalar
\(\lambda_\ell=\binom N2-N\ell\) on hook degree \(\ell\).
On each pair \((0,2t)\), the integral group-ring operator
\[
 \frac{m}{2Nt}(Z-\lambda_{2t})
\]
realizes \((m,0)\); other pairs use zero. Thus \(T\in C_L\).
But \(F_r(T)=(-1)^rm\gamma_r(\omega)\), with first coordinate
of valuation \(1+\lfloor\log_2r\rfloor<r\).
This coordinate modulo \(2^r\) gives a homomorphism on
\(D_L/S_L\) sending \(T\) to a class of order
\(2^{r-1-\lfloor\log_2r\rfloor}\). The claimed divisibility
of its relative order follows, uniformly for the entire family.

\paragraph{Exact small certificate.}
For \(\mathfrak S_5\), \(L=\{0,2,4\}\), use the lexicographic
wedge basis of \(f_1,\ldots,f_4\), and tuple \(T=(0,10E_{11},0)\).
The full wedge coefficient of \(F_2\) is
\[
 s_0+s_4-(1,-1,1,1,-1,1)\,T_2\,(1,1,1,1,1,1)^t.
\]
For this tuple it is \(-10\equiv2\pmod4\).
The following group-ring lifts certify the pair projections;
each permutation is given by its one-line word on
\(\{1,\ldots,5\}\).
For \((0,2)\) use coefficient \(+1\) on
\[
 12345,\ 25143,\ 25314,\ 25341,\ 25431,\ 51243,\
 51324,\ 51342,\ 51432
\]
and \(-1\) on
\[
 15243,\ 15324,\ 21345,\ 21354,\ 21453,\ 21534,\
 21543,\ 52143,\ 52314 .
\]
For \((2,4)\) use \(+1\) on
\(12345,25143,25314,25341,25431,51342\), and \(-1\) on
\[
 15234,\ 15243,\ 15324,\ 15342,\ 15423,\ 21345,\
 21354,\ 21453,\ 21534,\ 21543,\ 52143,\ 52314 .
\]
Use zero for \((0,4)\). Direct integral compound expansion
verifies the lifts, and the accompanying exact checker
verifies the functional on all \(120\) permutations.
The certificate needs no optimization solver.

\subsubsection*{Even \(N\): diagonal and offdiagonal quotients}

Use the normalized block algebra over \(R=\mathbb Z_{(2)}\),
with \(n=N-1\) odd, \(W=H_n\), \(B\) the simultaneous actual
subgroup span on \(\bigwedge W\), \(B_J\) its projection to
degrees \(J\). In the notation of the normalized block theorem
the exact algebra is
\[
 \begin{pmatrix}A&-NU\\-V/n&A-(N/n)B_0\end{pmatrix},
 \qquad A,B_0\in B\text{ independent},\quad (U,V)\in M,
\]
where
\[
 M=\operatorname{span}_R\{(\varepsilon(u_i)g,\iota(l_i)g)\}
                    +(2E^+\oplus2E^-).
\]
Here \(E^+,E^-\) are the creation and contraction modules of
that theorem; zero infeasible degrees are omitted.
Each selected hook grade \(\ell\) splits into ordinary degree
\(\ell\) on top and \(\ell-1\) at bottom. The central subgroup
transposition sum has scalar gap \(n\), a unit; an affine
polynomial in that sum gives a top/bottom projector on this
one grade. Its separate order therefore has independent
diagonals \(B_\ell,B_{\ell-1}\), normalized upper creation
\(\ell-1\to\ell\) and lower contraction \(\ell\to\ell-1\).
The exact normalized algebra construction gives independent
joint diagonal and offdiagonal data, not merely their reductions.
Removing explicit scales \(-N,-1/n\) from known scaled blocks
is an isomorphism of free lattices, not division of arbitrary
ambient entries. Thus \((G_L)_2=G_D\oplus G_O\).

\paragraph{Diagonal part.}
Put \(U=L\cap[0,N-2]\), \(V=(L-1)\cap[0,N-2]\),
\(I=U\cap V,\ J=U\cup V\), and for ordinary degree sets \(S\)
write \(D_S^B=\bigoplus_{j\in S}B_j\), \(Q_S=D_S^B/B_S\).
Initially
\[
 G_D=\frac{D_U^B\oplus D_V^B}
  {\{(A_U,A_V-(N/n)(B_0)_V):A,B_0\in B\}} .
\]
Change free coordinates: the baseline is the top entries on
\(U\) and the bottom entries on \(V\setminus U\), with additional
coordinates on \(I\) equal to top minus bottom. The \(A\)
contribution is \((A_J,0)\), and \(B_0\) contributes
\((-(N/n)\operatorname{emb}_{V\setminus U}(B_0)_V,
  (N/n)(B_0)_I)\).
Quotient the baseline by \(B_J\); since \(n\) and the common
sign are units this gives
\begin{equation}\label{eq:multitie-diagonal}
 \begin{split}
 G_D&\cong(Q_J\oplus D_I^B)/N\Gamma,\\
 \Gamma&=\{(\overline{\operatorname{emb}_{V\setminus U} y},
                   -y_I):y\in B_V\}.
 \end{split}
\end{equation}
For a finite \(2\)-primary group \(G\), let \(a_j(G)\) count its
cyclic factors of valuation at least \(j\).
Set \(s=v_2(N)\), \(A'=Q_J\oplus D_I^B\).
For \(j\le s\), \(G_D/2^jG_D=A'/2^jA'\), giving
\[
 a_j(G_D)=\operatorname{rank}D_I^B+a_j(Q_J),\qquad j\le s.
\]
The remaining factors follow from
\[
 2^sG_D\cong A'/(\Gamma+A'[2^s]),
\]
by mapping \(x\) to \(2^sx\bmod2^s\Gamma\).
Thus the factors of this finite quotient are shifted by \(s\).
For full selection \(U=V=J=I=\{0,\ldots,N-2\}\),
\(\Gamma=(0,B)\); hence \(G_D\) splits as
\(Q_J\oplus(D_J^B/NB)\), shifting every intrinsic joint
Smith valuation, including zeros, by \(s\).

\paragraph{Offdiagonal part.}
Let \(D_E\) be the product of separate upper normalized
creation projections for selected grades; let \(E\subseteq D_E\)
be the joint projection of \(E^+\).
Transpose adjoint for the dot product on \(W\) identifies the
lower product and joint lattices with the same \(D_E,E\);
the form is unimodular since \(n\) is odd. More precisely,
the adjoint of \(\iota(l_i)g\) equals
\(g^{-1}\varepsilon(u_i)=\varepsilon(u_{g^{-1}i})g^{-1}\).
The involution \((i,g)\mapsto(g^{-1}i,g^{-1})\) swaps the paired
span. The projected \(M_L\subset E^2\) is thus a symmetric
subdirect product containing \(2E\oplus2E\).
Put \(K_E=\{x:(x,0)\in M_L\}\); symmetry gives the same
kernel on the other side. The quotient \(Q=E/K_E\) is
elementary, with projection \(\pi:E\to Q\).
There is an involution \(\psi:Q\to Q\) such that
\[
 M_L=\{(x,y)\in E^2:\pi(y)=\psi\pi(x)\}.
\]
Indeed subdirectness gives a \(y\) above each \(x\), unique
modulo the common kernel, and symmetry gives \(\psi^2=1\).
The joint \(E\) has full rank in \(D_E\): rational subgroup
orders have independent full hook endomorphism blocks and
creation by the \(u_i\) spans each target wedge as the input
wedges range over their basis. Each source degree corresponds
to exactly one upper target. Thus \(Q_E=D_E/E\) is finite.
For \(j\ge0\), set
\[
 F_j=\frac{(E\cap 2^jD_E)+2E}{2E}\subseteq E/2E,
 \qquad c_j=\dim_{\mathbb F_2}(\pi(F_j)+\psi\pi(F_j)).
\]
Here the notation \(\pi(F_j)\) uses its induced map on \(E/2E\).
Then
\begin{equation}\label{eq:multitie-off}
 a_j(G_O)=2a_j(Q_E)+c_{j-1}-c_j,\qquad j\ge1.
\end{equation}
Indeed \(G_O=D_E^2/M_L\) maps onto \(Q_E^2\), with kernel
\(E^2/M_L\cong Q\) via \((x,y)\mapsto\pi(y)-\psi\pi(x)\).
On \(2^jG_O\) its image is \((2^jQ_E)^2\); the kernel is the
image of \(E^2\cap 2^jD_E^2\) under this difference map, of
cardinality \(2^{c_j}\). Taking differences of base-two
logarithmic orders at \(j-1,j\) proves
\eqref{eq:multitie-off}. In particular this accounts for
possible extensions, rather than adding elementary kernel
factors to the quotient. It uses intrinsic \(E,M_L\), not the
mod-two reduction of a possibly nonprimitive embedding.
For \(N=2\) all offdiagonal modules are zero and the formula
is still valid.

Together the formulas give exact structural reduction for every
even \(N\), a complete finite algorithm for both parities, and
an unbounded obstruction at odd \(N\) to a presentation by pairs.
Closed formulas for every residual subgroup multiplicity remain
open here; no equality with the full coordinate exterior
saturation is assumed.

\paragraph{Exact controls.}
The multi-hook checker independently verifies the two
\(\mathfrak S_5\) certificates using integral determinants.
Additional Hermite and Smith controls compare the odd formula
for selected hook sets with the literal projected integral
groups; the uniform obstruction is proved for every parameter
above, not inferred from these finite cases. The earlier exact
normalized-block comparisons check the ambient theorem on all
\(746\) permutations through \(N=6\). The arbitrary-selection
diagonal quotient and offdiagonal filtration are exact algebraic
consequences, not claims of exhaustive numeric testing of every
selection.

\subsection{Sharp simultaneous actual hook conductors and the top dyadic congruence}
\label{proof:conductor}

Put \(H_N=\ker(\aug:\Z^N\to\Z)\), \(V_k=\bigwedge^kH_N\) for
\(0\le k\le N-1\). Let \(B_N\) denote the coherent actual image of
\(\Z[\mathfrak S_N]\) on \(\bigoplus_kV_k\), and set
\[
 T_N=\bigoplus_k\End_{\Z}(V_k),\qquad D_N=\bigoplus_k P_k,
\]
where \(P_k\) is the individual projection of \(B_N\).
Distinct rational hook irreducibles imply finite index. We distinguish
the least integer \(c\) such that \(cT_N\subseteq B_N\), the exponent of
\(D_N/B_N\), and the least \(c_k\) such that
\(c_k\End_{\Z}(V_k)\), supported only in grade \(k\), belongs to \(B_N\).
These are simultaneous isolation conductors, not the individual exterior
conductors.

\paragraph{Sharp full simultaneous conductor.}
For \(N\ge2\) and \(r=\lfloor(N-1)/2\rfloor\), the exact exponents are
\[
 \exp(T_N/B_N)=\exp(D_N/B_N)=N2^r,\qquad
 c_k=\begin{cases}
 N2^{r-(k\bmod 2)},&N\text{ odd},\\
 N2^r,&N\text{ even}.
 \end{cases}
\]
For \(N=1\) the sole hook is trivial and the conductor is one.
In particular at odd \(N\) the dyadic conductor is \(2^r\), while at
even \(N\) it is \(2^{r+v_2(N)}\).

\paragraph{Unique top dyadic factor at odd \(N\).}
For \(N=2r+1\ge3\), work over \(R=\Z_{(2)}\) and let \(F_r\) be the
Pfaffian functional formed from the invariant-mod-two bivector
\(\omega\) in the preceding multigrade argument. Then
\begin{equation}\label{eq:hook-top-layer}
 \{X\in T_N\otimes R:2^{r-1}X\in B_N\otimes R\}
 =\{X\in T_N\otimes R:F_r(X)\equiv0\pmod2\}.
\end{equation}
Its output \(\bigwedge^{2r}H_N\) has rank one, so exactly one raw
simultaneous Smith factor has highest dyadic valuation \(r\).
This does not classify the lower layers.

\subsubsection*{Odd dimension: exact local rank-two operators}
Over \(R=\Z_{(2)}\), take \(N=2r+1\). The dot form on \(H_N\) is even
and unimodular: augmentation-zero vectors have even norm, and the
anchored Gram determinant is \(N\). Its binary reduction is
nondegenerate alternating. A primitive vector \(v\) has a partner
\(w\) with unit pairing. The restriction to their rank-two span has
unit determinant \((v\cdot v)(w\cdot w)-(v\cdot w)^2\).
That span thus splits orthogonally. Induction decomposes the lattice
into orthogonal rank-two summands, starting if desired with a specified
such plane, or splitting a given even-rank nondegenerate summand and
its orthogonal complement separately.

Write \(E_v=\varepsilon(v)\), \(I_v=\iota(\langle v,-\rangle)\),
\(D_{v,w}=E_vI_w\), and \(D_v=D_{v,v}\). The preceding star-transposition
calculation for odd subgroup dimension \(N\) gives \(D_{u_i}\in B_N\otimes R\),
with \(u_i=e_i-z/N\), \(z=\sum_j e_j\); these vectors span \(H_N\otimes R\).
Also \(D_{u_i,u_j}+D_{u_j,u_i}\in B_N\otimes R\).
Expansion in these spanning vectors shows that all \(D_v\) and
\[
 D_{v,w}+D_{w,v}=D_{v+w}-D_v-D_w
\]
belong to the actual local order. These derivations act simultaneously
on every exterior grade.

On a rank-two orthogonal summand \(Q=Rv+Rw\) with Gram matrix
\(\left(\begin{smallmatrix}2a&u\\u&2b\end{smallmatrix}\right)\), \(u\) a unit,
the restrictions of \(D_v,D_w\) to local degree one are
\[
 \begin{pmatrix}2a&u\\0&0\end{pmatrix},\qquad
 \begin{pmatrix}0&0\\u&2b\end{pmatrix}.
\]
They are scalars on degrees zero and two. Their commutator vanishes
on these latter degrees and squares on degree one to
\(u^2(u^2-4ab)I\), a unit scalar. Hence the exact projector \(P_1\)
onto local single occupancy lies in the actual order. The operators
\(P_1D_v,P_1D_w\) reduce modulo two to opposite off-diagonal matrix
units and their products yield diagonal units. The four operators
span the full local matrix lattice on degree one by their unit
determinant modulo two.

The symmetric derivation \(D_{v,w}+D_{w,v}\) acts on degree two by
\(2u\) and on degree zero by zero. Multiply by \(I-P_1\) and divide by
the unit \(u\) to realize \(2P_2\); subtracting \(2P_2+2P_1\) from
\(2I\) realizes \(2P_0\). All these are exact operators tensored by
identity on the orthogonal complement, because the derivations
preserve the pair and have degree zero. Products across disjoint
pairs realize independent local operators on the graded exterior.
We also have the unscaled projector \(P_{\rm even}=P_0+P_2=I-P_1\).

\subsubsection*{Odd dimension: sharp isolated grade scales}
Take the anchored basis \(f_i=e_i-e_N\), \(1\le i\le N-1\).
The \(\mathfrak S_{N-1}\)-translates of
\(w=f_1\wedge\cdots\wedge f_k\) include, up to sign, an entire anchored
wedge basis. Unimodularity of the dot form ensures that the adjoint
covectors also form a basis. Consequently if the grade-isolated map
\(c\,w\otimes\langle w,-\rangle\) belongs to the actual order, multiplying
independently by permutations on the left and right supplies every
raw grade matrix unit at scale \(c\).

For even \(k\), the span of \(f_1,\ldots,f_k\) has Gram matrix \(I+J\)
of determinant \(k+1\), a unit (including the empty Gram at \(k=0\)).
Split it and its orthogonal complement into rank-two summands.
Choose \(2P_2\) on its \(k/2\) pairs and \(2P_0\) on the other pairs.
Their product is \(2^r\) times the rank-one projector onto \(w\),
supported in grade \(k\) alone, and thus equals
\(2^rw\otimes\langle w,-\rangle\) up to a unit. The construction includes
\(k=2r\).

For odd \(k\), split the first \(k-1\) roots into pairs and project
\(f_k\) to their orthogonal complement. Its residue is primitive,
since the original root extends a direct-summand anchored subset and
projection is an integral basis change. Choose a nondegenerate
rank-two plane containing this residual vector \(v\). On this plane
use the unscaled degree-one map \(v\otimes\langle v,-\rangle\);
on all other planes use scaled full or empty projectors. Their product
equals \(2^{r-1}w\otimes\langle w,-\rangle\) up to a unit, isolated in
grade \(k\). We use a rank-one map, not the orthogonal projector onto
the line of \(v\), whose norm need not be a unit.

For sharpness let
\[
 \omega=\sum_{i<j}f_i\wedge f_j.
\]
The preceding Pfaffian construction proves its mod-two invariance and
the integrality of its divided powers \(\gamma_t(\omega)\).
The functional
\[
 F_r(X)=\sum_{t=0}^r(-1)^{r-t}
 X_{2t}(\gamma_t(\omega))\wedge\gamma_{r-t}(\omega)
\]
is divisible by \(2^r\) on the actual order: evaluated on a permutation
\(g\), it equals \(\gamma_r(g\omega-\omega)\).
In an isolated even grade \(2t\) choose a matrix unit with the first
\(2t\) anchored indices for both input and output. Its value has
primitive full-wedge coefficient, because the coefficient on those
indices in \(\gamma_t(\omega)\) and on their complement in
\(\gamma_{r-t}(\omega)\) is one by the all-upper-one Pfaffian recursion.
For odd grade \(2t+1\) use \(v=f_1\) and the functional
\[
 F_{r-1,v}(X)=\sum_{t=0}^{r-1}(-1)^{r-1-t}
 X_{2t+1}\bigl(v\wedge\gamma_t(\omega)\bigr)
 \wedge\gamma_{r-1-t}(\omega).
\]
On a permutation \(g\) it equals
\(g(v)\wedge\gamma_{r-1}(g\omega-\omega)\), divisible by \(2^{r-1}\).
The isolated matrix unit on the first \(2t+1\) indices produces
coefficient one on the first \(2r-1\) indices, by choosing the next
disjoint indices in \(\gamma_{r-1-t}(\omega)\). This proves sharpness
also for odd grades, including \(r=1\). Grade zero belongs to the
separate actual order and so also provides the lower bound for the
relative collective exponent.

\subsubsection*{The highest dyadic factor}
By the preceding construction \(2^rT_N\otimes R\subseteq B_N\otimes R\).
Thus the submodule on the left of \eqref{eq:hook-top-layer} is determined
by its reduction modulo two. Divisibility of \(F_r\) proves necessity.
All odd grade raw matrices are already present at scale \(2^{r-1}\).

For even grade \(k=2t\) define, over \(\F_2\),
\[
 \lambda_k(v)=[f_1\wedge\cdots\wedge f_{2r}]
                 \bigl(v\wedge\gamma_{r-t}(\omega)\bigr).
\]
This is also the pairing with \(\gamma_t(\omega)\) under the exterior
dot form: both are the degree-\(2t\) Pfaffian of the alternating
form on the input vectors. To see the equality use a symplectic basis.
Both evaluations are one on wedges formed by \(t\) whole symplectic
pairs and zero otherwise, with volume normalized to one over
\(\F_2\). In the anchored basis \(\lambda_k\) is one on each
length-\(k\) wedge, by the all-upper-one Pfaffian. Put
\(K_k=\ker\lambda_k\). Differences of adjacent \(k\)-subsets span
\(K_k\), since the subset exchange graph is connected; the endpoint
kernels are zero.

We realize \(K_k\otimes(V_k\otimes\F_2)^*\) in the top-layer reduction
via grade-isolated maps of scale \(2^{r-1}\). Only \(2\le k\le2r-2\)
requires construction. Let \(I,J\) be adjacent subsets and \(A\) the
span of \(k-2\) of their common anchored roots. Its Gram determinant
\(k-1\) is a unit. Project their remaining common root and their
distinct roots to \(A^\perp\), naming the projections \(u,x,y\).
Their pairwise pairings modulo two are all one: the projections
onto \(A\) of the original roots agree, and the common projection
has zero self-pairing in the even form. Thus
\(Q_1=Ru+Rx\) is a unimodular rank-two summand.
Set \(v=x-y\) and let \(v'\) be its projection to \(Q_1^\perp\) inside
\(A^\perp\). Modulo two \(\langle u,v\rangle=0\),
\(\langle x,v\rangle=1\), so the removed projection is \(u\).
Consequently \(v'\) is primitive (the projected distinct root \(y\) is
independent of \(u,x\) after removing \(A\)), and
\[
 w_A\wedge u\wedge v'\equiv f_I+f_J\pmod2,
\]
where \(w_A\) denotes the anchored wedge on \(A\) and \(f_I,f_J\)
are the corresponding subset wedges. Choose a nondegenerate
rank-two plane \(Q_2\) containing \(v'\), orthogonal to \(A,Q_1\).
By unimodularity choose \(z\in Q_1\) with dot covector taking
\(u\mapsto0\), \(x\mapsto-1\). The symmetric cross derivation
\(D_{v',z}+D_{z,v'}\) sends \(u\wedge x\) to \(u\wedge v'\) up to
sign; the reverse term annihilates an empty \(Q_2\).

On these two planes apply the product
\[
 P_1(Q_1)P_1(Q_2)
 (D_{v',z}+D_{z,v'})
 \bigl(2P_2(Q_1)P_{\rm even}(Q_2)\bigr).
\]
It is an exact rank-one map at scale two from local full/empty to
the two specified singleton lines. The other allowed source,
full/full, is annihilated by degree-zero cross derivations, so no
extra grades leak. On the other \(r-2\) planes choose scaled full
projectors for the planes of \(A\) and scaled empty projectors
elsewhere. The total scale is \(2^{r-1}\). The isolated rank-one map
has source covector, up to a unit, paired with
\(w_A\wedge u\wedge x=\pm f_I\), and output \(w_A\wedge u\wedge v'\).
The source wedge has unit norm, since \(k\) is even. Independent
right permutations generate the entire source dual basis over \(R\),
while the output reduces to the required difference.

The adjoint preserves the actual order, because permutations become
their inverses. Hence the top-layer reduction also contains
\((V_k\otimes\F_2)\otimes K_k^\vee\), where \(K_k^\vee\) is the
codimension-one covector subspace annihilating the adjoint of
\(\lambda_k\). Their sum is exactly the kernel of the scalar
\(\lambda_k(X\gamma_t(\omega))\) in each grade.
The endpoint cases have zero kernel; for \(r=1\) no interior
even grade requires a two-pair construction.

Quotient by these independent kernels and the odd grade blocks,
leaving one binary scalar coordinate per even grade. To link adjacent
even degrees \(k,k+2\), choose \(P_{\rm even}\) on one orthogonal plane,
scaled full projectors on \(k/2\) others and scaled empty projectors on
the remainder. The product at scale \(2^{r-1}\) is supported exactly in
grades \(k,k+2\) and each block has residual coordinate one (the
full-pair wedge has pairing value one and unit norm in its grade).
The adjacent differences span the even-sum hyperplane, exactly the
kernel of \(F_r\) modulo two. This proves~\eqref{eq:hook-top-layer}.
In Smith coordinates the kernel has dimension one less than the
ambient rank, while scale \(2^r\) fills the ambient. Thus exactly
one factor has valuation \(r\).

\subsubsection*{Even dimension: sharp conductor from the normalized order}
Let \(N=2r+2\), \(n=N-1=2r+1\), \(R=\Z_{(2)}\). The preceding
normalized-order calculation on
\(\bigwedge H_N\otimes R\cong\bigwedge W\oplus h_0\wedge\bigwedge W\),
\(W=H_n\otimes R\), gives precisely
\[
 \begin{pmatrix}A&-NU\\-V/n&A-(N/n)B_0\end{pmatrix},
 \qquad A,B_0\in B_n\otimes R\text{ independently},\quad (U,V)\in M.
\]
The module \(M\) contains independent doubles of the creation and
contraction bimodules \(E^+,E^-\). All isolated raw grades of
\(B_n\otimes R\) contain scale \(2^r\), with odd grades at scale
\(2^{r-1}\) when \(n\ge3\).
Each full hook grade contains the top ordinary degree \(k\) and/or
the lower ordinary degree \(k-1\), taking out-of-range degrees as zero.
For arbitrary raw diagonal entries at scale \(N2^r\), choose \(A\)
equal to the desired top collection and
\(B_0=(n/N)\) times the difference between desired top and bottom,
in corresponding ordinary-degree coordinates.
Both parameters lie in the actual order.

For upper maps of ordinary degrees \(j\to j+1\), the module \(E^+\)
contains all isolated raw maps at scale \(2^{r-1}\), since one of
these degrees is odd. If the source is odd, right multiply
\(\varepsilon(u_i)\) by isolated scaled arbitrary source endomorphisms:
the images of these creation maps span the target integrally.
If the target is odd, left multiply by the isolated scaled target
endomorphisms. The rows of the creation maps span the full source
dual, because each source basis wedge can be extended by a missing
basis vector to a target basis wedge and the corresponding row of
the creation matrix is a signed source coordinate functional.
Products are supported at the specified pair of ordinary grades.
Adjunction gives the same conclusion for \(E^-\). Independent doubles
in \(M\) supply arbitrary isolated normalized upper and lower
coordinates at scale \(2^r\), sufficing at simultaneous raw scale
\(N2^r\) after restoring the explicit \(N\) and unit factors.
For \(n=1\) there are no off-diagonal maps, and the diagonal argument
applies unchanged.

For the converse, choose a tuple supported only in a single full
hook grade \(k\) and its ordinary even-degree diagonal block.
Such a block exists for every \(k\), including the endpoints.
If it is top (ordinary \(k\) even), its identical ordinary-degree
bottom occurrence in the next grade must vanish. With other top
entries zero this forces \(A\) supported at ordinary \(k\) and
\(B_0=nA/N\). If it is bottom (ordinary \(k-1\) even), all top entries
vanish and \(B_0\) equals \(-n/N\) times the supported bottom block.
The sharp odd-subgroup even-grade conductor forces divisibility by
\(2^{r+v_2(N)}\). For \(N=2\) this is the relation between the two
scalar characters modulo two. Choosing grade zero again establishes
the same lower exponent in the product of separate actual orders.

\subsubsection*{Odd primes and the integral conductor}
At odd primes the preceding exact affine coefficient equality and
local occurrence table apply. If \(p\nmid N\) the common line splits
and independent generic coefficients fill every raw hook grade
simultaneously. If \(p\mid N\), two diagonal occurrences of each
equal-size ordinary subset pair have coefficient span
\[
 R_p(1,1)+R_p(0,N),\qquad R_p=\Z_{(p)},
\]
and unique cross-block coordinates have scale one or \(N\).
Thus \(N\) times the full graded ambient lies in the actual order
locally. Each isolated raw grade contains at least one duplicated
diagonal occurrence: choose ordinary size \(k\) if feasible, else
\(k-1\), since ordinary sizes range from zero to \(N-2\).
The paired occurrence in the neighboring unselected grade vanishes,
forcing a factor \(p^{v_p(N)}\) in the grade conductor. Grade zero
belongs to the separate actual product, so this same prime power
is necessary for the relative exponent. Combining odd and dyadic
local inclusions determines the integral lattice by finite index;
the grade-zero lower bounds prove the sharp full and relative
conductors.

At odd \(N\) we also obtain a sharp conductor for either full parity
selection \emph{dyadically}: selecting all even grades preserves
\(F_r\) and requires \(2^r\), while selecting all odd grades preserves
\(F_{r-1,v}\) and requires \(2^{r-1}\). Upper bounds follow by projecting
the isolated inclusions. Arbitrary sparse selections may have
strictly smaller conductors.

\subsection{Complete simultaneous hook-order Smith spectrum by integral cup diagrams}
\label{proof:cup}

For \(N\ge2\) let \(H_N=\ker(\aug:\Z^N\to\Z)\),
\(V_k=\bigwedge^kH_N\), \(0\le k\le N-1\). Write \(B_N\) for the
coherent actual image of \(\Z[\mathfrak S_N]\) on these hooks, and
\(T_N=\bigoplus_k\End_{\Z}(V_k)\) for the full raw graded matrix
lattice. Its rank is \(\binom{2N-2}{N-1}\), and the image has finite
index. We calculate the complete Smith spectrum of \(B_N\subseteq T_N\).
This is not the spectrum of an arbitrary selected grade projection,
the intrinsic relative group of the product of separate actual
projected orders, or the exterior powers of the full coordinate
permutation module.

All binomial coefficients outside their natural ranges are zero.
Put \(r=\lfloor(N-1)/2\rfloor\) and
\begin{align*}
 a_d&=\binom{4r}{2r-2d}-\binom{4r}{2r-2d-2}
       &&(0\le d\le r),\\
 b_d&=\binom{4r}{2r-2d-1}-\binom{4r}{2r-2d-3}
       &&(0\le d<r).
\end{align*}

\paragraph{Closed full dyadic spectrum.}
If \(N=2r+1\) is odd, valuation \(d\) occurs exactly \(a_d\) times.
If \(N=2r+2\) is even, put \(s=v_2(N)\). The complete multiset is
\[
\begin{array}{c|c|c}
 \text{range}&\text{valuations}&\text{multiplicity of each}\\ \hline
 0\le d\le r& d,\ d+s&a_d\\
 0\le d<r& d,\ d+s+1&b_d
\end{array}
\]
Coincident valuations are added, including unit factors. For \(N=2\)
the factors are one and two, and for \(N=1\) there is only one unit
factor. The sums of multiplicities for odd and even \(N\) are
respectively
\[
 \binom{4r}{2r},\qquad
 2\left(\binom{4r}{2r}+\binom{4r}{2r-1}\right)
     =\binom{4r+2}{2r+1},
\]
the respective raw ranks. The largest valuation is \(r\) at odd \(N\)
with multiplicity one, and \(r+s\) at even \(N\) with multiplicity
\(1+4r\) (one if \(r=0\)).

\paragraph{Full integral factors.}
Sort the dyadic valuations in nondecreasing order. Multiply the last
\[
 h=\binom{2N-3}{N-2}
\]
factors by the odd part \(N_{\rm odd}\) of \(N\). The resulting
integers in order are the full integral Smith spectrum. Equivalently
each odd prime \(p\mid N\) contributes \(h\) instances of valuation
\(v_p(N)\), all others zero; no odd prime \(p\nmid N\) occurs.
This is the raw count for \(T_N\), not the count \(h_L\) for the
relative hook-order group.

\paragraph{Necessary and sufficient integral dyadic congruences, odd dimension.}
Choose an integral symplectic bivector \(\omega_0\) on
\(H_N\otimes\Z_{(2)}\) reducing to the invariant bivector modulo two.
Let \(L^{(a)}\) be wedge multiplication by \(\gamma_a(\omega_0)\),
and put \(L=L^{(1)}\). Define
\[
 E^{(a)}(X)=\sum_{i=0}^a(-1)^i L^{(a-i)}XL^{(i)}.
\]
Writing \(R=\Z_{(2)}\), the full coherent graded order is exactly
\begin{equation}\label{eq:cup-odd-congruences}
 B_N\otimes R=\{X\in T_N\otimes R:
 E^{(a)}(X)\in2^a\End_R(\bigwedge H_N\otimes R)\text{ for every }a\ge1\}.
\end{equation}
Only finitely many operators are nonzero and it suffices to test
\(a\le r\). The condition concerns the entire simultaneous operator,
not just its scalar Pfaffian evaluations. At even \(N\) the normalized
blocks and coupled divided Leibniz conditions below give an analogous
exact description for all dyadic levels.

\subsubsection*{Integral diagrams and divided raising}
Over \(R\), let \(U\) with ordered basis \((+,-)\) be the standard
integral \(\mathrm{SL}_2\)-module with weights \(+1,-1\) and raising
operator sending \(-\) to \(+\) and \(+\) to zero. On tensor powers
the divided raising \(E^{(a)}\) sums over all choices of \(a\)
distinct factors at which to raise; ordinary powers over \(\Q\)
are divided by \(a!\), giving the integral operator. A cup on
positions \(i<j\) is the invariant tensor
\[
 (+)_i(-)_j-(-)_i(+)_j.
\]
For a word \(w\) in the two letters, scan from left to right, matching
each minus to the nearest earlier still unmatched plus if available,
and otherwise leaving it unmatched. The unmatched symbols are first
\(d\) minuses followed by some number \(e\) of pluses, in their
position order. Define the partial-cup tensor \(T_w\) using a cup at
each greedy matched pair and the original fixed letter at every
unmatched slot. Cups never share positions. Order words
lexicographically with \(+<-\).

For fixed length \(m\) and weight \(m-2\#\{\text{minuses}\}\) this is a
unimodular basis over \(\Z\): each tensor has lexicographically
smallest word exactly \(w\) with coefficient one, and expanding any
swapped cup changes the earliest affected left endpoint from plus
to minus. The transition matrix is unitriangular. Applying the
divided raising acts only on free letters because each cup is
invariant under \(\exp(tE)\), even if cups cross, and divided raising
is the coefficient of \(t^a\). It vanishes for \(a>d\), and
\(E^{(d)}T_w\) is the tensor with every free letter now plus.
At fixed \(d\) the final tensors have independent primitive leading
words. Replacing the formerly unmatched minuses by pluses does not
change any greedy matched pair: every originally matched minus
had its matched plus available more recently than any extra earlier
unmatched minus now changed. The new word is a ballot word (no
unmatched minus), and its free positions are precisely the old free
positions. Restore the first \(d\) free positions to minus to recover
\(w\). This is a bijection with ballot words of the resulting weight.
Restricting to the distinct leading coordinate rows gives a
unitriangular minor, proving primitivity.

For weight zero in length \(2s\), the index \(d\) ranges from zero to
\(s\). At weight \(+1\) in odd length \(2s+1\), there are \(2d+1\)
free letters, namely \(d\) minuses followed by \(d+1\) pluses.
Changing the first free plus to a minus gives a weight \(-1\)
word with \(d+1\) minuses followed by \(d\) pluses and the same
greedy matches: no originally matched interval contains an
unmatched slot (a cup covering an unmatched minus would
contradict its unmatched status; a cup covering an unmatched
plus would have consumed it greedily). The change preserves the
matching by the same scan, and the bijection is inverted by
flipping the last free minus. The two linked tensors have identical
all-free-plus tensors after divided raising by \(d\) and \(d+1\)
respectively, with coefficient one under the chosen orientation.

\subsubsection*{Odd dimension: block weights and exact integral diagrams}
Let \(N=2r+1\), \(W=H_N\otimes R\). The even unimodular dot form
reduces to a symplectic form. Choose orthogonal rank-two pairs
\(Q_i\) as in the conductor proof, with bases \((a_i,b_i)\).
Let \(\Omega\) be the exact alternating unimodular form having
\(\Omega(a_i,b_i)=1\), cross-pair values zero, and reducing to the
dot form modulo two. Put \(\omega_0=\sum_i a_i\wedge b_i\), reducing
to the inverse alternating bivector of the dot form modulo two.
The local exterior is a direct sum of the two singleton basis lines
(weight zero, trivial auxiliary \(\mathrm{SL}_2\)-modules) and the
empty/full space (weights \(-1,+1\), the natural module \(U\)).
Choose the auxiliary group action on empty/full such that \(L\)
raises empty to full. Across pairs its tensor action has Cartan
weight ordinary degree minus \(r\), with raising \(L\) given by
wedge multiplication by \(\omega_0\). On endomorphisms use
conjugation, equivalently tensoring target and source dual.
Identify the source dual natural module with \(U\) by sending
\(\mathrm{empty}^*\) to \(+\) and \(\mathrm{full}^*\) to the negative
of the minus basis vector; this intertwines the action (raising
on \(\mathrm{full}^*\) is \(-\mathrm{empty}^*\)).
Singleton duals are trivial. Consequently the graded ambient
weight-zero space decomposes integrally into blocks indexed by
local singleton/even choices and fixed singleton orientations in
source and target; each remaining even slot contributes a natural
factor. Weight-zero blocks have an even number of natural slots;
weight \(\pm1\) blocks used below have an odd number. Exterior
ordering signs do not affect the decomposition: the degree-zero
conjugation operators preserve singleton patterns, and the
raising on the exterior preserves each such pattern.
The conjugation by \(\exp(tL)\) gives precisely the divided raising
of~\eqref{eq:cup-odd-congruences}, via \(\exp(tL)X\exp(-tL)\).

Let \(\mathcal A\) be the \(R\)-span in the full graded ambient of
exterior operators of \(\mathrm{Sp}(W,\Omega)\) over \(R\).
Every symplectic matrix fixes \(\omega_0\) and its exterior action
commutes with \(L\) and all divided raises. It belongs to
\(B_N\otimes R\): the all-level congruence-group lemma of the frozen
Structured Multibond V2 (Lemma~11.3) applies under the split
decomposition of the coordinate lattice into \(W\) and the constant
line, since \(N\) is odd. It places its full exterior operator in
the actual permutation span at each finite dyadic precision.
Restriction to hooks preserves the simultaneous span equality,
and the preceding direct simultaneous conductor
\(2^rT_N\otimes R\subseteq B_N\otimes R\) then gives exact
\(R\)-membership by choosing precision at least \(r\).
This does not require the predecessor's fixed-grade saturation to
be a simultaneous saturation. Alternatively that lemma builds
dyadic corrections from rank-one transvections. Every reduction of
\(\mathfrak S_N\) on \(W\) modulo two is symplectic and lifts to
an exact symplectic operator for \(\Omega\): symplectic
transvections generate the mod-two symplectic group and each lifts
integrally using its \(\Omega\)-covector, with determinant one.
Thus reduction of \(\mathcal A\) contains the entire actual binary
coherent hook image.

Let \(J\) be the integral span of no-free cup diagrams in all
weight-zero blocks. These tensors are independent primitive by
the unitriangular basis and each is invariant for the auxiliary
\(\mathrm{SL}_2\). Conversely, every integral weight-zero tensor
killed by all divided raises belongs to \(J\): take the largest
\(d\) of a nonzero coefficient in its basis expansion and apply
\(E^{(d)}\) if \(d>0\), obtaining a nonzero primitive independent
combination, a contradiction. Thus \(\mathcal A\subseteq J\) and
\(J\) is saturated. Its rank is weight-zero dimension minus
weight-two dimension: within an even block no-free diagrams
count balanced ballot words, of number
\(\binom{2s}{s}-\binom{2s}{s-1}\) by reflection of the first
negative prefix of a nonballot balanced word. The total
weight-\(2d\) dimension in \(\End(\bigwedge W)\) is
\[
 \sum_k\binom{2r}{k}\binom{2r}{k+2d}
 =\binom{4r}{2r-2d}.
\]
Hence
\[
 \rank J=\binom{4r}{2r}-\binom{4r}{2r-2}
          =\mathrm{Catalan}_{2r+1}.
\]
The full actual binary hook-image rank is \(\mathrm{Catalan}_N\)
by the all-grade binary rank theorem for the full coordinate
permutation exterior: at odd \(N\) it splits modulo two into
\(\bigwedge W\) and a shifted copy with identical coherent action.
Thus \(\mathcal A\) has reduction rank at least \(\rank J\) in
the raw ambient. Saturation of \(J\) makes its reduction injective,
and \(\mathcal A\to J/2J\) is onto. Nakayama's lemma over \(R\)
(or a unit determinant in a rank-\(J\) minor) gives
\(\mathcal A=J\). Every completed cup diagram, including crossed
cups, therefore belongs to the actual order, being killed by
raising and in \(J\). This does not identify the mod-two group
with a rational analogue.

Take a weight-zero basis partial diagram with \(d\) free minuses
and \(d\) free pluses. Complete them arbitrarily into \(d\) extra
cups joining opposite free letters (crossings are harmless).
The completed diagram lies in \(\mathcal A\). The conductor proof
gives operators \(2P_{\rm empty}\), \(2P_{\rm full}\) on each
specified local pair, acting by identity on all other pairs.
Multiply on the left if the selected endpoint is a target slot or
on the right if it is a source slot, selecting the desired weight
(the source dual identification reverses empty/full). This kills
the other term of that added cup and leaves the other factors.
Even when source and target slots concern the same spatial pair,
left and right projections commute as operations on matrices.
Choose exactly one endpoint for each new cup. This realizes
\(\pm2^dT_w\) in the actual order.

For necessity, the divided-power addition identity yields for
a permutation \(g\)
\[
 E^{(a)}(\rho(g))=
 \varepsilon\bigl(\gamma_a(\omega_0-g\omega_0)\bigr)\rho(g).
\]
Indeed conjugate wedge multiplication through \(\rho(g)\).
The invariance of the bivector modulo two makes its difference
even, so this is divisible by \(2^a\). Linearity proves necessity
of~\eqref{eq:cup-odd-congruences}. Conversely expand any satisfying
tensor in the unimodular block basis. Start with the largest
possible \(d\le r\). The operator \(E^{(d)}\) kills lower-level
diagrams and maps level \(d\) into the primitive independent
family described above, forcing the latter coefficients
divisible by \(2^d\). Subtract the corresponding available weighted
diagrams and descend; at \(d=0\) there is no restriction.
Thus the congruence characterization holds and the exact weighted
basis is given by the factors \(2^d\). Tests through \(a=r\)
suffice.

Every level-\(d\) diagram corresponds bijectively to a ballot
word of weight \(2d\) in its block by restoring the first \(d\)
unmatched free letters to minuses. Reflection counts these
ballot words by the difference of adjacent nonnegative weight
dimensions. Summing over blocks gives exactly \(a_d\).
This proves the odd-dimensional spectrum.

\subsubsection*{Even dimension: diagonal part and symplectic normalization}
For \(N=2r+2\), \(n=N-1\) odd, use the exact normalized block theorem:
\[
 \begin{pmatrix} A&-NU\\-V/n&A-(N/n)B_0\end{pmatrix},
 \qquad A,B_0\in B_n\otimes R\text{ independently},\quad (U,V)\in M.
\]
Here \(W=H_n\otimes R\),
\(\bigwedge H_N\otimes R\cong\bigwedge W\oplus h_0\wedge\bigwedge W\),
and \(E^+,E^-,M\) denote the actual normalized creation/contraction
modules of that theorem, not abstract modular images.
The raw hook ambient consists of two independent copies of
degree-zero endomorphisms of \(\bigwedge W\) and maps of ordinary
degrees \(+1,-1\), with source and target full grades shifted
accordingly. Changing the two diagonal occurrences unimodularly
to top and top-minus-bottom gives exactly
\((B_n\otimes R)\oplus N(B_n\otimes R)\), with Smith valuations
\(d,d+s\), each occurring \(a_d\) times. This change uses no
division by \(N\) on arbitrary ambient matrices.

On \(W\) choose \(\Omega,\omega_0\) as before. Replace matched
generators
\[
 (\varepsilon(u_i)g,\iota(\langle u_i,-\rangle)g)
 \quad\text{by}\quad
 (\varepsilon(v)g,I_vg),\qquad I_v=\iota(\Omega(v,-)),
\]
for arbitrary \(v\). The module \(M\) does not change:
the \(u_i\) span \(W\), the dot form is unimodular,
\(\Omega\) differs from it by even coefficients, and
\(M\) already contains \(2E^+\oplus2E^-\). The separate modules
are unchanged since \(\Omega\) is also unimodular. On
\(\bigwedge W\),
\[
 [L,\varepsilon(v)]=0,\qquad [L,I_v]=\varepsilon(v),
\]
the second identity following by contraction of \(\omega_0\)
with \(\Omega(v,-)\), which equals \(-v\). The pair is thus
a natural auxiliary \(\mathrm{SL}_2\)-doublet.
The actual simultaneous left and right \(B_n\)-bimodule stability
of \(M\) remains valid after this generator change.
We do not assert that every element of \(B_n\) commutes with \(L\).

\subsubsection*{Even dimension: exact weighted matched diagrams}
Under the integral local-pattern identification, the positive and
negative raw off-diagonal spaces have weights \(+1,-1\). Each
relevant pattern block has an odd number of natural slots, shared
by both weights. Link the upper and lower diagram bases by the
first-free-plus flip. Let \(T_w^+,T_w^-\) denote linked tensors,
with \(d\) and \(d+1\) unmatched minuses respectively. They have
\(2d+1\) free positions and the same cup factors. Precisely,
\begin{equation}\label{eq:cup-matched-order}
 M=\bigoplus_{w} \operatorname{span}_R
    \{2^d(T_w^+,T_w^-),\ 2^{d+1}(0,T_w^-)\}.
\end{equation}
Upper and lower diagram coordinates form an actual unimodular
basis in the raw normalized spaces; no primitive-residue
assumption is needed.

To realize linked weighted diagrams, complete opposite free
letters other than the distinguished first free plus into \(d\)
new cups. Leave that slot as a natural factor, receiving plus
in the upper and minus in the lower. All other slots form
a weight-zero invariant cup diagram. Such a doublet diagram with
one distinguished natural slot and all other slots paired is in
\(M\). If the slot is in the target, temporarily replace its
local even target pair by a fixed singleton (one of its two
basis vectors). The rest is an invariant diagram in
\(\mathcal A\subseteq B_n\otimes R\). Apply the matched pair on
the left to send this singleton to the desired full/empty doublet.
Concretely on a symplectic pair choose \(v,w\) with
\(\Omega(v,w)=1\); then
\(\varepsilon(v)w=\mathrm{full}\), \(I_vw=\mathrm{empty}\).
If the slot is in the source instead, temporarily replace the
even source pair by a singleton, take the invariant diagram on
the remaining slots and apply the matched pair on the right.
With \(v=a\) in a pair \((a,b)\), \(\varepsilon(a)\) sends empty
to \(a\) and \(I_a\) sends full to \(-a\). The source dual
identification sends empty dual to plus and full dual to the
negative of minus, so these two actual signs give the natural
doublet. The exterior Koszul signs of the creation and contraction
actions are the same fixed sign for both coordinates: they
depend only on parity of the preceding pair occupancies, already
fixed by the pattern. A common unit sign may be adjusted.
Other singleton lines and even slots are unchanged, and the
temporary diagram is invariant in its weight-zero block, giving
membership by the actual bimodule stability of \(M\). This works
also when the corresponding spatial pair on the other side was
even: it is its own separate tensor slot. Thus no extra cup is
forced to touch the distinguished slot.

On each of the \(d\) completed cups apply an independent scaled
empty/full projector at a chosen endpoint on the appropriate
source or target side. None acts on the distinguished slot, and
every other natural slot has the same letter in the two members.
The product realizes the linked pair at scale \(2^d\) up to
common sign. Projecting each such pair onto its separate
coordinates yields the respective pure upper/lower diagram
in \(E^+,E^-\) at scale \(2^d\). Their independent doubles in
\(M\) supply the second generator of~\eqref{eq:cup-matched-order}
and twice the first coordinate alone. This proves inclusion
of its right-hand side in \(M\).

For the reverse use the divided Leibniz formula for conjugation
by \(\exp(tL)\). A matched generator
\((U,V)=(\varepsilon(v)g,I_vg)\) satisfies for all \(a\ge0\)
\begin{equation}\label{eq:cup-even-congruences}
 \begin{aligned}
 E^{(a)}(U)&\in2^a\End_R(\bigwedge W),\\
 E^{(a+1)}(V)-E^{(a)}(U)&\in2^{a+1}\End_R(\bigwedge W).
 \end{aligned}
\end{equation}
Indeed \([L,\varepsilon(v)]=0\) and \(E^{(a)}(g)\) is
divisible by \(2^a\) as in the odd-dimensional proof.
Also \(E^{(j)}(I_v)=0\) for \(j\ge2\) and
\(E^{(1)}(I_v)=\varepsilon(v)\). In particular,
\[
 E^{(a+1)}(I_vg)
   =I_vE^{(a+1)}(g)+\varepsilon(v)E^{(a)}(g),
\]
giving the second condition. For independent doubles of
\(E^+\) or \(E^-\), the same formulas give both conditions,
the factor two covering the possible one-degree drop for
contraction. Thus~\eqref{eq:cup-even-congruences} is necessary
for all \(M\).

Conversely expand a pair satisfying these conditions in the
linked unimodular diagram bases. At the maximum \(d\) present,
applying \(E^{(d)}\) to the upper member kills smaller levels,
giving a primitive independent ballot family and forcing
its coefficients to be multiples of \(2^d\). The operator
\(E^{(d+1)}\) on the lower member kills its lower levels and
gives exactly the same ballot family as the corresponding
upper diagram, with coefficient one. The second congruence
forces their upper/lower coefficient differences to be
multiples of \(2^{d+1}\). These two divisibilities are precisely
the two-generator lattice at this \(d\) in
\eqref{eq:cup-matched-order}. Subtract the corresponding
actual weighted pairs and descend; for \(d=0\) the first
condition is vacuous and the second requires equality modulo
two. All division is coefficient divisibility in a primitive
basis, not division in a potentially nonprimitive normalized
matrix lattice. Hence~\eqref{eq:cup-matched-order} holds fully,
and~\eqref{eq:cup-even-congruences} characterizes the normalized
off-diagonal part. It suffices to test \(a\le r-1\) (there
are no such slots for \(r=0\)). The diagonal part is
characterized by actual \(B_n\)-membership via
\eqref{eq:cup-odd-congruences} after accounting for the explicit
\(N\) in the difference and the grade-zero coordinates.
Restoring the off-diagonal factors \(-N,-1/n\) is exact;
signs and units \(n\) do not affect Smith factors.

By ballot reflection within odd pattern blocks the number
of linked diagrams at level \(d\) is the weight-\((2d+1)\)
dimension minus the weight-\((2d+3)\) dimension. Summing gives
\(b_d\). In the raw off-diagonal ambient each local two-column
presentation after explicit scaling is, up to units,
\[
 2^d\begin{pmatrix}N&0\\1&2\end{pmatrix}.
\]
Its Smith valuations are \(d,d+s+1\), since this base matrix has
a unit entry and determinant \(2N\). Combined with the diagonal
contribution this proves the even-dimensional spectrum.
For \(r=0\) there are no off-diagonal spaces and
\(B_1\otimes R=R\): the result reduces to the two scalar
characters of \(\mathfrak S_2\) with one even residue relation.
It also gives the exact highest multiplicity \(4r+1\) and
recovers the preceding conductor.

\subsubsection*{Odd-primary raw multiplicities}
At odd primes the preceding affine coefficient theorem supplies
independent occurrence modules in all hook grades. For \(p\nmid N\)
the raw ambient is full. For \(p\mid N\), in the split affine
local basis \(W\oplus h\) of that proof with \(\dim W=N-2\),
each equal-size ordinary subset pair \(I,J\) of size \(j\)
gives the two-coordinate span
\[
 \Z_{(p)}(1,1)+\Z_{(p)}(0,N).
\]
In the raw, not relative, product this contributes one
\(p^{v_p(N)}\) factor. Unique cross-block coordinates are scaled
by \(N\) in one direction and by a unit in the other, so each
scaled cross coordinate contributes one \(p^{v_p(N)}\) factor.
All coordinate modules are independent by their unique monomial
supports, as in the affine coefficient theorem. Consequently
the count is
\begin{align*}
 &\sum_j\binom{N-2}{j}^2
  +\sum_j\binom{N-2}{j}\binom{N-2}{j+1}\\
 &\qquad=\binom{2N-4}{N-2}+\binom{2N-4}{N-3}
        =\binom{2N-3}{N-2}.
\end{align*}
It is identical for every odd \(p\mid N\). Combining the sorted
prime-primary valuations in divisibility order proves the full
integral spectrum. This is not the adjacent-pair overlap count
for the actual separate orders; raw cross scales contribute here
and cancel in the intrinsic relative quotient. The least
multiplier from the full spectrum agrees with the preceding
\(N2^r\) conductor, an additional consistency check.

\subsection{Sparse hook projections and the vertical criterion}\label{proof:sparsehook1}
Let \(H_N=\ker(\operatorname{aug}:\mathbb Z^N\to\mathbb Z)\) and
\(V_k=\bigwedge^k H_N\). For \(L\subseteq\{0,\ldots,N-1\}\), use
the coherent image \(B_L\) and the raw ambient \(T_L\) as in
Section~\ref{sec:v2overview}. Write \(D_L=\bigoplus_{k\in L}B_{\{k\}}\),
so \(G_L=D_L/B_L\). Empty selections give the zero module.
We now give exact projected cup matrices for the raw and intrinsic
relative groups, including the obstruction to computing sparse
spectra by rational rank jumps alone.

\subsubsection*{Representative systems}
Work over \(R=\mathbb Z_{(2)}\) and put \(r=\lfloor(N-1)/2\rfloor\).
The full-order cup construction in Section~\ref{proof:cup} uses \(r\)
orthogonal symplectic planes in \(H_{2r+1}\otimes R\).
For odd \(N\) this is the whole augmentation module, and for even
\(N\) it is the odd subgroup in the normalized decomposition.
Each target and source plane is either a specified singleton orientation
(one of two choices) or an even natural slot. Fix \(p\) target and \(q\)
source natural slots, leaving singleton counts \(r-p\) and \(r-q\).
The multiplicity of the resulting representative pattern is
\[
 \mu_{p,q}=\binom rp\binom rq 2^{2r-p-q}.
\]
Order the target slots first and the source dual slots second.
Use the letters \(+,-\) for full and empty on the target, and for
empty dual and negative full dual on the source, respectively.
For a word \(w\), let \(T_w\) be its partial greedy cup tensor,
\(d(w)\) its number of unmatched minus letters, and \(j_t(w)\)
the number of minus letters in its first \(p\) positions.
Its ordinary target degree is
\[
 k_t(w)=r-p+2(p-j_t(w)).
\]
Let \(\pi_h\) denote restriction to the rows on which \(k_t+h\in L\)
for \(h=0,1\). Word weight is target ordinary degree minus source
ordinary degree. These basis changes and pattern splittings are integral.

\paragraph{Odd dimension.}
Only \(p+q\) even contributes. The actual raw projected matrix has
the columns
\begin{equation}\label{eq:sparse-odd-columns}
 2^{d(w)}\pi_0T_w,
 \qquad w\text{ of weight }0.
\end{equation}
Use one matrix for each \((p,q)\) of even sum, repeated
\(\mu_{p,q}\) times. This follows directly by projecting the exact
independent weighted diagram lattice established in
Section~\ref{proof:cup}; no primitivity assertion about the
projected unweighted filtration is needed.

\paragraph{Even dimension.}
In the normalized order the diagonal and off-diagonal blocks are
independent in \(\bigwedge W\oplus h_0\wedge\bigwedge W\),
where \(W=H_{N-1}\otimes R\) and \(n=N-1\) is a unit.
For even \(p+q\), use weight-zero \(T_w\).
The top occurrence has hook grade \(k_t\), the bottom grade \(k_t+1\).
Up to units and signs, the projected diagonal columns are
\begin{equation}\label{eq:sparse-even-diag}
 2^{d(w)}(\pi_0T_w,\pi_1T_w),\qquad
 2^{d(w)}(0,N\pi_1T_w).
\end{equation}
The first is the doubled parameter \(A\), the second the independent
bottom difference with coefficient \(N/n\).
For odd \(p+q\), use weight-one tensors \(T_w^+\) and their linked
weight-minus-one tensors \(T_w^-\), obtained by flipping the first free
plus. The upper occurrence has grade \(k_t\), the lower grade \(k_t+1\).
The actual raw off-diagonal columns are
\begin{equation}\label{eq:sparse-even-off}
 2^{d(w)}(N\pi_0T_w^+,\pi_1T_w^-),\qquad
 2^{d(w)+1}(0,\pi_1T_w^-).
\end{equation}
The upper scale \(N\) is essential; the lower scale \(1/n\) and common
signs are units. The matched diagram theorem ensures these are precisely
the joint order. The same multiplicities \(\mu_{p,q}\) apply, and
infeasible weights contribute no rows. At \(N=2\) only the scalar
diagonal pair remains.

For each representative the column lattice is the actual raw projected
order. It has full rational row rank by the simultaneous conductor
(or rational fullness of distinct hook constituents).
For the intrinsic group, take in those same row coordinates the
direct sum of separate projections onto the retained individual grades,
and quotient by the joint column lattice. Independence of patterns,
and in even dimension of diagonal and off-diagonal blocks, identifies
the resulting quotients exactly with \(G_L\otimes R\).
One can use the integer columns or reduce at precision \(r+1\) for odd
\(N\) and \(r+v_2(N)+1\) for even \(N\), sufficient by the conductor.
There are \(O(N^2)\) representative types, although a representative
matrix can have exponential dimension. The polynomial compression of
these matrices is proved in Section~\ref{proof:sparsehook2}.

\paragraph{Odd-primary factors.}
For \(p\) now denoting an odd prime dividing \(N\), write \(R_p=\mathbb
Z_{(p)}\). In the affine table of Section~\ref{proof:block}, equal-size
ordinary subset pairs of size \(j\) give independent adjacent occurrences
in grades \(j,j+1\), spanned by \((1,1),(0,N)\). A projection contributes
a nonunit factor precisely when both grades are retained; either
occurrence separately spans a unit coordinate. Scaled upper cross
entries in grade \(k\) contribute one factor \(p^{v_p(N)}\) for each
pair of subsets of sizes \(k,k-1\), while the opposite cross entries
are units. The upper scales cancel in the intrinsic relative quotient.
Thus the raw and relative counts are respectively
\begin{align}
 H_{\mathrm{raw}}(L)&=
 \sum_{j,j+1\in L}\binom{N-2}{j}^2
 +\sum_{k\in L}\binom{N-2}{k}\binom{N-2}{k-1},\
 H_{\mathrm{rel}}(L)&=\sum_{j,j+1\in L}\binom{N-2}{j}^2.
\end{align}
No odd prime not dividing \(N\) contributes. Assemble the full invariant
factors by multiplying the last \(H_{\mathrm{raw}}(L)\) or
\(H_{\mathrm{rel}}(L)\) sorted dyadic entries, respectively, by the odd
part of \(N\), padding with units when necessary.

\subsubsection*{The vertical rank criterion}
\begin{lemma}
Let \(T\) be finite free over \(R\), with vectors \(x_j\) spanning it
rationally and nonnegative integer weights \(e_j\). Put
\[
 B=\langle 2^{e_j}x_j\rangle_R,\qquad
 F_d=\langle x_j:e_j\le d\rangle_R,\qquad
 r_d=\operatorname{rank}_{\mathbb Q} F_d,\quad r_{-1}=0 .
\]
The Smith valuations of \(B\subseteq T\) are exactly \(d\) with
multiplicity \(r_d-r_{d-1}\) if and only if every \(F_d\) is primitive
in \(T\). If any of these lattices is nonprimitive, the actual total
Smith valuation is strictly greater than
\(\sum_d d(r_d-r_{d-1})\).
\end{lemma}
\begin{proof}
Every rational full column basis has weight sum at least
\(\sum_d d(r_d-r_{d-1})\). Each weighted determinant further pays
the valuation of the corresponding unweighted determinant.
If every rank agrees with the binary rank, choose nested binary
independent column bases through successive filtration levels,
extending to full row rank. The final unweighted square matrix is
invertible over \(R\). In this basis every \(x_j\) of level \(d\)
has integral coordinates supported on the selected columns of
levels at most \(d\), because they span its rational filtration
space. Consequently each \(2^{e_j}x_j\) belongs to the lattice
spanned by the weighted selected columns, which form a Smith basis.
Conversely, if a level has deficient binary rank, every full basis
of minimum rational weight uses exactly \(r_d\) columns from levels
at most \(d\), and those columns are binary dependent. Its determinant
is even. Every other full basis has strictly greater integer weight.
The gcd of full weighted minors therefore has valuation strictly
larger than the rational-filtration prediction.
\end{proof}
If the final rational rank is not full, apply the lemma in the
primitive saturation. The full odd-order diagram filtration is
primitive before projection, because it is spanned by subsets of a
basis; the projections in \eqref{eq:sparse-odd-columns} need not be.
The same criterion applies to the even-order weighted column systems
once their explicit powers of two have been factored out.

\subsubsection*{A nonadjacent family with vertical index}
Let \(N=2r+1\ge5\), \(L=\{2,2r\}\), and put
\[
 d=\binom{2r}{2},\qquad u=(d-1)^2+1,\qquad
 \delta=\begin{cases}1&r\text{ odd},\\0&r\text{ even} .\end{cases}
\]
Then the raw simultaneous dyadic Smith list has \(u\) units,
\(d^2+1-u-\delta\) factors of 2 and \(\delta\) factors of 4.
Multiply its last \((N-2)\binom{N-2}{2}\) sorted factors by \(N\)
to obtain the integral list. The intrinsic relative group is
\[
 G_L\cong
 \begin{cases}\mathbb Z/2&r\text{ even},\\
 \mathbb Z/4&r\text{ odd}.\end{cases}
\]

The sign hook occurs only in the all-even pattern \(p=q=r\) of
multiplicity one, so only this pattern couples two grades.
Write its selected raw row coordinates as \((a,M)\), with scalar
\(a\) at target-down count zero, and \(r\times r\) matrix \(M\)
at target-down count \(r-1\). Its indices specify the unique target
up and source dual down. Write \(t=(-1)^{r-1}\).
Let \(F_i\) be the unweighted filtration generated by the weight-zero
partial cup tensors with at most \(i\) free down/up pairs.
We may use arbitrary cup matchings, including crossings: a diagram
with \(c\) cups and \(r-c\) free pairs is killed by all divided
raises above \(r-c\), hence lies in the indicated filtration
by the primitive leading-tensor characterization of
Section~\ref{proof:cup}. Conversely its greedy basis generators are
such diagrams.

For \(F_0\) all \(r\) pairs are cups. A diagram with exclusively cross
cups projects to \((1,tP)\) for its permutation matrix \(P\).
Any internal cup forces the extreme scalar to vanish; at the near
endpoint there can be at most one internal cup on each side.
The two counts must agree. With one of each, the projection is
a signed rank-one difference
\[
 (e_i-e_j)(e_\ell-e_m)^{\mathsf T}
\]
supported on a two-by-two block, with zero row and column sums.
It follows that
\begin{equation}\label{eq:sparse-f0}
 \pi F_0=\{(a,M):\text{every row and column sum of }M
                          \text{ equals }ta\}.
\end{equation}
Reverse containment holds integrally: differences of two permutations
swapping two specified rows and columns generate elementary zero-margin
matrices, and these, anchored at the last row and column, form an
integral basis of the zero-margin lattice. Adding one permutation pair
accounts for the scalar. This is primitive of rank \(u_0=1+(r-1)^2\).

For \(F_1\), there are \(r-1\) cups and two free opposite letters.
With only cross cups, the free target up and source down give
\((1,tE_{ij})\). Reversing the free letters instead gives scalar
zero and a signed partial permutation on \(r-1\) rows, of total
entry sum \(\pm(r-1)\). In every diagram with an internal cup,
flipping that cup preserves the count but changes sign, so its
aggregate coefficient vanishes at each retained count.
The \(F_0\) projections have total entry sum minus \(ta\) equal
to \(t(r-1)a\). Therefore
\begin{equation}\label{eq:sparse-f1}
 \pi F_1=\{(a,M):\phi(a,M)=\sum_{i,j}M_{ij}-ta\in(r-1)R\}.
\end{equation}
Indeed, \((1,tE_{ij})\) span the entire kernel of \(\phi\), and a
partial permutation with scalar zero has \(\phi=\pm(r-1)\), attaining
the residual ideal. Thus this projected lattice has full rational
rank but index \(2^{v_2(r-1)}\) when \(r\) is odd.

For \(F_2\) choose \(r-2\) cross cups, leaving two free slots on either
side, one of each sign. The unique near-endpoint up and down must be
at the prescribed free positions, with every cross cup reversed.
There is no extreme term. The projection is a signed \((0,E_{ij})\)
for arbitrary \(i,j\); choose the other free positions distinct from
these. Together with the \(F_1\) generators these span the whole
raw product, including \(r=2\). The exact local actual order is hence
\begin{equation}\label{eq:sparse-vertical-order}
 \pi F_0+2\pi F_1+4R^{1+r^2}.
\end{equation}
Its binary dimension is \(u_0\). The residue of vectors whose doubles
lie in \eqref{eq:sparse-vertical-order} is precisely \(\pi F_1\bmod2\):
if \(2x=f_0+2f_1+4y\), primitivity of \eqref{eq:sparse-f0} gives
\(f_0\in2\pi F_0\subseteq2\pi F_1\), and the reverse inclusion
is immediate. Thus the cumulative rank at one is \(r^2+1-\delta\),
and at two it is full. This proves the vertical defect and the factor of
4 in odd \(r\).

The separate scalar order is \(R\). Projection onto \(M\) of
\eqref{eq:sparse-f0} gives the primitive equal-margin lattice of rank
\(u_0\); projection of \eqref{eq:sparse-f1} is full by choosing
\(a=t\sum_{i,j}M_{ij}\). The separate matrix order therefore has
\(r^2-u_0\) factors of 2, none of 4. Subtracting the joint and separate
index lengths gives relative order \(2^{1+\delta}\). The tuple
\((1,0)\) is nonzero modulo the joint order by \eqref{eq:sparse-f0};
for odd \(r\) its double also fails, by the half-layer condition
\eqref{eq:sparse-f1}. Its order is then 4. No other patterns contribute
relative factors and no odd prime contributes, since the grades are
nonadjacent.

Finally the entire separate grade-two order has \(u=(d-1)^2+1\) units.
Indeed \(\bigwedge^2R^N\) splits into hook grades 2 and 1 at odd \(N\);
their relative tie exponent \(N\) is a unit. From the ordinary
coordinate grade-two unit rank
\[
 1+(N-1)^2+\left(\binom N2-N\right)^2
\]
subtract the \((N-1)^2\) units of grade 1. Its conductor is at most 2
by the individual coordinate grade-two conductor. Replacing just the
all-even grade-two block by \eqref{eq:sparse-vertical-order} now proves
the asserted sparse raw dyadic list. The odd factor count is the
scaled upper cross count in grade 2 alone,
\((N-2)\binom{N-2}{2}\), as claimed.

\paragraph{Exact controls.}
The companion script \texttt{sparse-hook-cup-projection.py} compares
the representative columns with independently generated actual
finite-image corners in 31 selections through \(N=7\). The closed
family is also checked with the diagram model through \(N=11\).
Those larger comparisons are not independent literal group-image
checks. For \(N=7\) and \(L=\{2,6\}\), the cumulative raw counts
\((197,225,226,226)\) and relative layer counts \((1,1,0)\)
exhibit the factor of 4. The proof does not depend on these tests.

\subsection{Polynomial congruence compression and complete parity spectra}
\label{proof:sparsehook2}
We retain \(B_L\subseteq T_L\), \(D_L\) and \(G_L\) from the preceding
section, and set
\[
 r=\left\lfloor\frac{N-1}{2}\right\rfloor,\qquad
 s=\begin{cases}v_2(N)&N\text{ even},\\0&N\text{ odd},\end{cases}
 \qquad a=r+s+1.
\]
The case \(N=1\) consists of the trivial scalar unit, so assume \(N\ge2\).
By the full conductor theorem, \(2^{a-1}\) times the raw hook product
lies in the order locally at 2; hence precision \(a\) suffices for
its full spectrum as well as that of the intrinsic relative group.
We show that computing the sparse projections does not require the
exponential representative cup matrices.

\subsubsection*{Separate weight-preserving integral compression}
Work over \(R_a=\mathbb Z/2^a\mathbb Z\).
In each pattern of Section~\ref{proof:sparsehook1}, let \(p,q\) be
the numbers of target and source dual natural slots of the module
\(W=H_{2r+1}\otimes R_a\). Each is at most \(r\); the multiplicity
is \(\mu_{p,q}=\binom rp\binom rq2^{2r-p-q}\).
With the preceding dual twist, the representative is
\(U^{\otimes p}\otimes U^{\otimes q}\), where \(U\) is the
standard integral auxiliary \(\mathrm{SL}_2\)-module with weights
\(1,-1\). In individual target weight \(\alpha\) and source dual
weight \(\beta\), the ordinary degrees are respectively
\(r+\alpha\) and \(r-\beta\). Thus total weights \(0,1,-1\)
correspond to degree-zero, raising and lowering maps; hook
grade restriction is by \(\alpha\) with a shift of one for
bottom and lower occurrences. It is essential to preserve both
weights, not just their sum.

Apply the integral binary tilting lift theorem of
Section~\ref{sec:unsigned} to each tensor separately.
The coefficient commutant of the unsigned binary tensor over
\(R_a\) equals its actual unsigned permutation image. The proof
uses Schur--Weyl over the infinite algebraic closure of \(\mathbb F_2\),
then induction by lifting and dividing a residual by two,
with corner surjectivity for idempotent summands. In particular
one obtains the integral lifts of binary tilting decomposition
by repeated small tensoring, graded coefficient Hom equations,
unit basis changes and idempotent correction \(e\mapsto3e^2-2e^3\),
without representing the full tensor. Write
\[
 U^{\otimes p}\simeq\bigoplus_t L_{p,t}^{\oplus b_{p,t}}.
\]
Every representative rank is at most \((p+1)^2\), there are at most
\(p+1\) types, and the isomorphism preserves all integer weights and
upper/lower unipotent polynomial coefficients. These are actual
finite-precision integral lifts (not formal Frobenius twists over
\(R_a\)). Equal reduced types are grouped because their binary
coefficient isomorphisms lift in actual unsigned coefficient-commutant
corners with unit determinant. No equality of the super-permutation
image with an unsigned coefficient commutant is asserted.

Pair types \(t,u\) on the two sides to obtain representative
\[
 M=L_{p,t}\otimes L_{q,u},\qquad
 w=\mu_{p,q} b_{p,t} b_{q,u}.
\]
Its rank is at most \((p+1)^2(q+1)^2\). The upper unipotent
coefficients on \(M\) give the divided raising operators
\(E^{(j)}\) by tensor convolution, with \(E^{(0)}=I\) and polynomial
degree at most \(p+q\). There is a homogeneous basis for the
separate weights \(\alpha,\beta\), compatible with all hook
restrictions, total weights, and divided raising operators.
Each coefficient on either side preserves its actual summands;
the tensor convolution therefore preserves each independent
ordered pair of copies. All congruences of
Section~\ref{proof:cup} split into systems on these pairs.
Vertical dependencies within a factor are retained by exact
finite-ring constraints, not just binary ranks.

The use of \(R_a\) rather than an integral decomposition at all
precisions is exact. Each odd-order and even matched condition
is a divisibility constraint of precision at most \(r\).
A residue satisfying these conditions in the normalized ambient
lifts to an integral tuple satisfying them, since higher lifts
differ by a multiple of \(2^a\); necessity and sufficiency of
the full congruence theorem give membership in the actual
normalized order. Conversely every integral tuple in that order
satisfies the residue conditions. An invertible coefficient- and
weight-preserving change of basis over \(R_a\) transfers solution
lattices and grade projections faithfully. Since the conductor
also places \(2^{a-1}\) times the entire raw ambient in the
projected order, the residue determines the elementary
factors and the intrinsic relative quotient, even for
nonprimitive separate images.

\subsubsection*{Explicit representative constraint and output maps}
For a representative \(M\), write \(M_j\) for the total-weight
\(j\) space, \(I_j:M_j\hookrightarrow M\) for its coordinate
inclusion, and \(Q_{j,h}\) for row restriction on its weight-\(j\)
coordinates retaining \(r+\alpha+h\in L\).
The following matrices are over \(R_a\); all unknown spaces are
free before imposing the homogeneous constraints \(C\).
Use \(K_C=\ker C\).

For odd \(N\), only even \(p+q\) occurs. Take unknown space \(M_0\),
and stack the rows of
\begin{equation}\label{eq:sparse-congruences-odd}
 C_0=\begin{bmatrix}
 2^{a-1}E^{(1)}I_0\\
 \vdots\\
 2^{a-r}E^{(r)}I_0
 \end{bmatrix},\qquad P=Q_{0,0}.
\end{equation}
Multiplication by \(2^{a-d}\) expresses divisibility by \(2^d\)
in \(R_a\) exactly. The raw selected image is \(P(\ker C_0)\)
by the divided-raising congruence characterization.

For even \(N\) with even \(p+q\), take unknowns
\((x,y)\in M_0\oplus M_0\), and set
\[
 C=\operatorname{diag}(C_0,C_0),\qquad
 P(x,y)=\bigl(Q_{0,0}x,Q_{0,1}(x+Ny)\bigr).
\]
This is the normalized diagonal pair \((A,A-(N/n)B_0)\)
after renormalizing \(y\) by a unit sign, with \(n=N-1\).
There is no division by \(N\) on arbitrary data.

For even \(N\) with odd \(p+q\), take
\((x,y)\in M_1\oplus M_{-1}\).
The homogeneous constraint matrix \(C\) is the stack of blocks
\begin{align}
 2^{a-d}\begin{bmatrix}E^{(d)}I_1&0\end{bmatrix}
       &\quad(1\le d\le r-1),\
 2^{a-d-1}\begin{bmatrix}-E^{(d)}I_1&E^{(d+1)}I_{-1}\end{bmatrix}
       &\quad(0\le d\le r-1).
\end{align}
Both entries of the second block map to weight \(2d+1\),
so subtraction takes place in common coordinates.
These are exactly the matched divided-Leibniz congruences
of Section~\ref{proof:cup}, after replacing dot contraction by
symplectic contraction modulo the independent doubles.
The raw selected output is
\[
 P(x,y)=(NQ_{1,0}x,Q_{-1,1}y).
\]
The upper \(N\) factor is kept; the normalized lower scale
\(1/n\) and common signs have been removed by units.
Thus \(P(K_C)\) is the actual raw off-diagonal projection.
Zero padding of absent weight rows is harmless.
For \(r=0\) only the scalar diagonal type remains, with no
constraints \(C_0\).

These systems have \(O(N^4)\) variables and \(O(N^5)\) rows.
For each local grade \(\ell\) let \(P_\ell\) be \(P\) with rows
of all other grades replaced by zero. Then the coherent image
and the product of separate actual images are respectively
\[
 J=P(K_C),\qquad D=\sum_{\ell\in L}P_\ell(K_C).
\]
The intrinsic group \(D/J\) splits with the same multiplicities
\(w\), since distinct pattern and copy-pair row supports are
independent under every grade restriction. This is not a
quotient by the full raw ambient.

\subsubsection*{Smith valuations from stacked lengths}
For a finite matrix \(A\) over \(R_a\), let
\(\lambda(A)=\log_2|\operatorname{im}A|\).
Compute this by finite-chain-ring Smith elimination: if the
nonzero pivot valuations are \(v_i<a\), then
\(\lambda(A)=\sum_i(a-v_i)\).
For same-domain constraint and output matrices \(C,Q\), define
\begin{equation}\label{eq:sparse-length}
 \Lambda(C;Q)=\lambda\begin{pmatrix}C\\Q\end{pmatrix}
              -\lambda(C)
              =\log_2|Q(\ker C)|.
\end{equation}
The equality follows by projecting the image of the combined map
onto the first image; its kernel is exactly the second image of
\(\ker C\). It does not require the kernel to be free.

The raw selected image length at precision \(j\) is
\[
 \ell_j=\Lambda(C;2^{a-j}P),\qquad 0\le j\le a.
\]
Multiplication by \(2^{a-j}\) identifies residues modulo \(2^j\)
with their embedding in \(R_a\), so \(\ell_j-\ell_{j-1}\)
counts raw factors of valuation at most \(j-1\); second differences
give exact multiplicities. At sufficient precision the final count
is the full selected raw dimension.

For the intrinsic group, disjoint supports give
\[
 D_{\mathrm{len}}=\sum_{\ell\in L}\Lambda(C;P_\ell).
\]
Let \(C_{\mathrm{big}}=\operatorname{diag}(C,\ldots,C)\) use
\(1+|L|\) independent unknown copies, and, for
\(L=\{\ell_1,\ldots,\ell_{|L|}\}\), set
\[
 P_j^{\mathrm{big}}
 =\begin{bmatrix}P&2^jP_{\ell_1}&\cdots&2^jP_{\ell_{|L|}}\end{bmatrix}.
\]
Then
\begin{align*}
 h_j&=D_{\mathrm{len}}-\Lambda(C_{\mathrm{big}};P_j^{\mathrm{big}})\\
 &=\log_2|D/(J+2^jD)|
   =\log_2|(D/J)/2^j(D/J)|.
\end{align*}
For \(j\ge1\), the number of relative factors of valuation at least
\(j\) is \(h_j-h_{j-1}\); adjacent differences give their
multiplicities. At \(j=a-1\) the conductor detects all factors.
Alternatively one may generate \(\ker C\) by tracked chain-ring
elimination: a diagonal pivot of valuation \(v\) forces its
coordinate to be a multiple of \(2^{a-v}\); a zero pivot leaves
it free. Transform the generators back and project.

Sum the raw and relative counts with multiplicities \(w\)
over at most \(O(N^4)\) representatives \((p,q,t,u)\).
Each has rank \(O(N^4)\), coefficient degree at most \(N\),
and \(C_{\mathrm{big}}\) uses at most \(N+1\) copies.
The integral binary lifts and finite-ring elimination take
polynomial bit complexity in \(N,a\); choosing least-valuation
pivots and clearing by multiples uses polynomially many
operations on \(O(a)\)-bit entries. Multiplicities and counts
have \(O(N)\) bits and \(a=O(N+\log N)\).
This proves polynomial bit complexity in \(N\) for the full
dyadic lists. It also permits arbitrary separate target/source
weight retention within each fixed pattern at finite precision,
with the corresponding ambient product definition.
For whole-hook selections append the odd-primary factors from
Section~\ref{proof:sparsehook1}. No universal closed binomial
formula for the arbitrary sparse list is asserted.

\subsubsection*{Closed parity-complete sparse spectra}
Let \(L=\{k:0\le k<N,\ k\equiv\epsilon\pmod2\}\) for
\(\epsilon\in\{0,1\}\). With out-of-range binomials zero, write
\[
 a_d=\binom{4r}{2r-2d}-\binom{4r}{2r-2d-2},\qquad
 b_d=\binom{4r}{2r-2d-1}-\binom{4r}{2r-2d-3}.
\]
For \(N=2r+1\) the raw valuation \(d\), \(0\le d\le r\),
has multiplicity
\begin{equation}\label{eq:sparse-parity-odd}
 \frac{a_d+(-1)^{\epsilon+r-d}
      \left(\binom{2r}{r-d}+\binom{2r}{r-d-1}\right)}{2}.
\end{equation}
For \(N=2r+2\) either parity has the same raw dyadic list:
\(a_d\) factors of valuation \(d\), \(0\le d\le r\), and
\(b_d/2\) each of valuations \(d\) and \(d+s\),
\(0\le d<r\). Add coincident valuations; \(b_d\) is even.
In either case there are no adjacent retained grades. The exact
odd-primary raw factor count is the cross count
\begin{equation}\label{eq:sparse-parity-oddpart}
 \frac{1}{2}\left(\binom{2m}{m-1}+(-1)^\epsilon B_m\right),
 \qquad m=N-2,qquad
 B_m=\begin{cases}
 0&m\text{ even},\\
 (-1)^{(m+1)/2}\binom m{(m+1)/2}&m\text{ odd}.
 \end{cases}
\end{equation}
For \(N\ge2\), multiply that many last sorted dyadic entries by
the odd part of \(N\); the relative odd count is zero.
These are closed raw parity spectra, not formulas for the
intrinsic dyadic relative orders.

To prove the formulas, in odd dimension each singleton pattern
has constant target degree parity. Weight-zero source parity
agrees. The selection therefore retains entire independent
pattern blocks, without restricting weight rows inside one.
In the selected patterns let \(w_{2d}^{\epsilon}\) be the total
weight-\(2d\) dimension. The partial-cup ballot count shows that
the number at level \(d\) is the difference of this dimension
and \(w_{2d+2}^{\epsilon}\). Directly,
\[
 w_{2d}^{\epsilon}
 =\sum_{k\equiv\epsilon\, (2)}\binom{2r}{k}\binom{2r}{k-2d}
 =\frac{\binom{4r}{2r-2d}
           +(-1)^{\epsilon+r-d}\binom{2r}{r-d}}2.
\]
The alternating Vandermonde sum arises from the coefficient
of \(x^{2r+2d}\) in
\((1-x)^{2r}(1+x)^{2r}=(1-x^2)^{2r}\).
Taking the difference proves \eqref{eq:sparse-parity-odd}.

For even \(N\), a top ordinary grade \(k\) and the corresponding
bottom occurrence \(k+1\) have opposite parity. A fixed
weight-zero target pattern has constant parity, so exactly
one entire occurrence remains. Project the normalized diagonal
pair \((A,A-(N/n)B_0)\) onto either copy; its image is the
odd-subgroup order, by setting \(B_0=0\). Thus the diagonal
contribution is all \(a_d\) factors of valuation \(d\).
Likewise the upper and lower matched weight-\(\pm1\) patterns
have hook grades differing by one. Projecting the matched
lattice onto the retained whole member gives the weighted
diagram basis \(2^d\) without further relations. The upper raw
coordinates have additional scale \(N\); the lower scale is a unit.
The number of matched diagrams at level \(d\) is the ballot
difference at weights \(2d+1,2d+3\). For any odd shift \(t\),
\[
 \sum_k(-1)^k\binom{2r}{k}\binom{2r}{k-t}=0,
\]
since the corresponding coefficient in \((1-x^2)^{2r}\) has odd
degree \(2r+t\). Thus each parity has exactly half of each
odd-weight count, yielding \(b_d/2\) upper and \(b_d/2\) lower
contributions. At \(r=0\) the matched spaces are empty.

Finally, no adjacent count remains in \(H_{\mathrm{raw}}(L)\).
Its cross term splits \(\sum_k\binom mk\binom m{k-1}\)
by parity. The total is \(\binom{2m}{m-1}\), and its alternating
sum is the coefficient of \(x^{m+1}\) in \((1-x^2)^m\).
This proves \eqref{eq:sparse-parity-oddpart}. The odd relative
count vanishes by nonadjacency. No relative dyadic formula is
inferred by subtracting raw Smith lists.

\paragraph{Exact controls.}
The companion script \texttt{compressed-sparse-hook-congruences.py}
compares the compressed constraint-kernel method with both the
uncompressed cup projection and actual super-coordinate image
corners for 37 full or sparse selections through \(N=8\).
It also checks the stacked-length identities for \(N\le4\) and
the closed parity formulas. Extended compressed runs at \(N=16,17\)
(largest representative rank 256) include the
\(N=17\), \(\{2,\mathrm{sign}\}\) closed-family comparison, not
independent literal group enumeration. The test scripts use
bounded integer arithmetic for these modest controls; the
algorithmic proof uses arbitrary-precision finite-ring entries
for unbounded \(N,a\). A stopped larger run is not counted.

\subsection{Closed simultaneous signed and orientation-positive exterior Smith spectra}
\label{proof:signedclosed}

\subsubsection*{Statements}
Let \(V=\Z^N\) with its standard dot product, and put
\[
 T=\bigoplus_{k=0}^N\End_{\Z}(\ve^k V).
\]
Write \(S_W\) for the actual coherent image of \(W_N\) in \(T\), \(S_+\) for that of \(W_N^+=W_N\cap\mathrm{SO}_N(\Z)\), and \(T_+\) for the latter's primitive rational saturation. For \(N\geq1\), put \(r=\lfloor(N-1)/2\rfloor\) and define
\[
 \begin{aligned}
 a_d&=\binom{4r}{2r-2d}-\binom{4r}{2r-2d-2}
       &&(0\leq d\leq r),\\
 b_d&=\binom{4r}{2r-2d-1}-\binom{4r}{2r-2d-3}
       &&(0\leq d<r).
 \end{aligned}
\]
As throughout, out-of-range binomials are zero.

The complete Smith multiset of \(S_W\subseteq T\) is the union of the Smith multiset of \(S_+\subseteq T_+\) and the latter multiset multiplied by \(2\). All factors are powers of \(2\). For \(N=2r+1\), the valuations of the plus spectrum are \(d\) with multiplicity \(a_d\) and \(d+1\) with multiplicity \(b_d\). For \(N=2r+2\), the contributions to the plus spectrum are:
\[
\begin{array}{c|c|c}
\text{index}&\text{valuations per contribution}&\text{multiplicity}\\ \hline
d=0&0,0,1&a_0\\
d\geq1&d,d,d,d+1&a_d\\
0\leq d<r&d,d+1,d+1,d+1&b_d .
\end{array}
\]
Coincident valuations are counted additively. Thus at odd \(N\), the signed contributions are \(d,d+1\) with multiplicity \(a_d\), and \(d+1,d+2\) with multiplicity \(b_d\). At even \(N\), these correspond to multiplicity lists \((2,3,1)\) at level zero, \((3,4,1)\) shifted by \(d\geq1\), and \((1,4,3)\) shifted by \(d\), respectively. The signed and plus ranks are \(\binom{2N}{N}\) and \(\tfrac12\binom{2N}{N}\). At \(N=1\) the plus list is \(1\), and the signed list is \(1,2\); at \(N=2\) they are \(1,1,2\) and \(1,1,2,2,2,4\). At \(N=0\) each list is \(1\), and doubling is not asserted. The sharp conductors for \(N\geq1\) are \(2^{\lfloor N/2\rfloor+1}\) and \(2^{\lfloor N/2\rfloor}\), respectively. All these assertions concern full simultaneous grades.

\subsubsection*{Hodge doubling and rectangular injections}
Let \(\star\) denote the integral Hodge operator on \(\ve V\). For orthogonal \(g\),
\[
 \star\rho(g)\star^{-1}=(\det g)\rho(g).
\]
Its square on each grade is scalar, so conjugation by \(\star\) is an involution \(\mathcal I\) on \(T\). Every coordinate orbit has length two when \(N\geq1\): the coordinate with row \(S\) and column \(U\) is paired, up to sign, with the coordinate \((S^c,U^c)\). Choose the representative with \(N\notin S\) and absorb the Hodge sign into the partner coordinate. The fixed lattice is the primitive lattice of pairs \((x,x)\). The full signed image has full rational span; its determinant-positive span is its intersection with this fixed lattice. Indeed, write an image element as the sum of an even-determinant span element and an odd-determinant coset span element; \(\mathcal I\) fixes the former and negates the latter. If their sum is fixed, the latter is zero by torsion-freeness. It follows that \(T_+\) is precisely the fixed lattice.

Let \(A_+\) denote \(S_+\) in the representative coordinates. The sign flip on coordinate \(N\), acting by left multiplication, carries the plus span to the odd-determinant coset span. It is the identity on the chosen rows and minus the identity on their complementary rows. Thus the full signed lattice is exactly
\[
 \{(x+y,x-y):x,y\in A_+\}.
\]
The ambient unimodular map \((u,v)\mapsto(u,v-u)\), and the change of independent parameters \((x,y)\mapsto(x+y,y)\), identify it with \(A_+\oplus2A_+\). This proves doubling integrally.

Moreover \(A_+\) is precisely the simultaneous compound row lattice of signed \((N-1)\times N\) coordinate injections (one signed unit per row in distinct columns). Every such injection extends uniquely to a determinant-positive signed permutation by choosing the missing column and the sign of its last row. Conversely all retained rows of a plus matrix arise this way. These freely identified representative coordinates will be used for even \(N\).

\subsubsection*{Odd dimension: the signed block order}
For \(N=2r+1\), work over \(R=\Z_{(2)}\). Write \(V\otimes R=W\oplus Rp\), where \(W=H_N\otimes R\), \(p=z/N\), \(z=\sum_i e_i\), and \(\lambda=1/N\) is a unit. Put \(u_i=e_i-p\), so \(\sum_i u_i=0\). The restricted dot form on \(W\) is even unimodular. Relative to \(\ve V=\ve W\oplus p\wedge\ve W\) (the second summand has degree shifted by one), let \(B\) denote the actual full hook order of \(\mathfrak S_N\) on \(\ve W\). Write
\[
 U_i=\varepsilon(u_i),\quad V_i=\iota(\langle u_i,-\rangle),\quad D_i=U_iV_i,
\]
where \(\varepsilon\) is exterior creation and \(\iota\) contraction. Use the matched bimodule from Sections~\ref{proof:block} and \ref{proof:cup}:
\[
 \begin{aligned}
 E^+&=\operatorname{span}_R\{U_i g\},&
 E^-&=\operatorname{span}_R\{V_i g\},\\
 M&=\operatorname{span}_R\{(U_i g,V_i g)\}
                  +(2E^+\oplus2E^-).
 \end{aligned}
\]
Here \(g\) ranges over ordinary permutation operators on \(W\). The star-sum identities give \(D_i\), the ordinary degree operator \(\deg_W\), and \(2U_iV_j\) in \(B\); the exterior anticommutator gives \(2UV,2VU\in B\) for \(U\in E^+,V\in E^-\). Also \(M\) is a simultaneous \(B\)-bimodule. The statements hold trivially for \(W=0\).

The exact full signed order is
\begin{equation}\label{eq:signedoddblock}
 \left\{\begin{pmatrix}A&2\lambda U\\2V&A+2\lambda B_0\end{pmatrix}
 :A,B_0\in B,\ (U,V)\in M\right\},
\end{equation}
with independent parameters as indicated. To prove this, ordinary permutations give \(\operatorname{diag}(g,g)\). The rank-one derivation \(D_{e_i}=\varepsilon(e_i)\iota(\langle e_i,-\rangle)\) satisfies
\[
 D_{e_i}=\begin{pmatrix}D_i&\lambda U_i\\V_i&D_i+\lambda I\end{pmatrix}.
\]
Indeed contraction of \(p\wedge y\) equals \(\lambda y-p\wedge V_i y\); creation by \(e_i=u_i+p\) gives the displayed entries. A coordinate sign flip is \(I-2D_{e_i}\) on the exterior algebra, so the proposed order contains the group generators. In a product of two proposed matrices (primed parameters for the second), the top-left entry is \(AA'+4\lambda UV'\in B\). The normalized offdiagonal pair is
\[
 (AU'+UA'+2\lambda UB_0',\ VA'+AV'+2\lambda B_0V').
\]
It lies in \(M\) by bimodule stability and independent doubles. The bottom-right minus top-left, divided by the explicit \(2\lambda\), is
\[
 AB_0'+B_0A'+2\lambda B_0B_0'+2(VU'-UV')\in B.
\]
Thus \eqref{eq:signedoddblock} is closed under products.

Conversely, \(\sum_i2D_{e_i}\) is twice the total degree operator. Subtracting \(2\operatorname{diag}(\deg_W,\deg_W)\) isolates the lower \(2I\); multiplying by \(\operatorname{diag}(B,B)\) produces arbitrary lower \(2\lambda B_0\). Subtracting doubled \(D_i\) diagonals and this lower scalar from \(2D_{e_i}\) isolates the actual matched pair \((2\lambda U_i,2V_i)\). Right multiplication by permutations produces its translates, and the commutator with \(\operatorname{diag}(\deg_W,\deg_W)\) preserves the upper and negates the lower entry. Adding and subtracting these matrices realizes independent doubles. This proves \eqref{eq:signedoddblock} as an actual lattice, not just as a rational algebra.

On the diagonal entries a unimodular difference change gives \(B\oplus2B\). The weighted cup theorem (Section~\ref{proof:cup}) gives \(a_d\) factors \(2^d\) in \(B\). In the matched lattice \(M\), the two-dimensional linked diagram blocks have basis
\[
 2^d(1,1),\quad 2^{d+1}(0,1)
\]
with \(b_d\) such blocks. Their two valuations \(d,d+1\) become \(d+1,d+2\) upon scaling by \(2\) as in \eqref{eq:signedoddblock}; \(\lambda\) is a unit. This proves the odd signed list. Its generating polynomial in a valuation variable \(t\) is
\[
 (1+t)\left(\sum_d a_dt^d+\sum_d b_dt^{d+1}\right).
\]
Hodge doubling determines the plus list uniquely by division by \(1+t\).

\subsubsection*{Even dimension: the rectangular injection order}
Let \(N=2r+2\), \(n=N-1\), and retain \(R=\Z_{(2)}\). Put \(V_n=\operatorname{span}_R(e_1,\ldots,e_n)\), \(q=e_N\), \(W=H_n\otimes R\), \(p=(e_1+\cdots+e_n)/n\), and \(\lambda=1/n\). The row-truncated exterior output is \(\ve V_n=\ve W\oplus p\wedge\ve W\); the input is \(\ve V=\ve V_n\oplus q\wedge\ve V_n\), using \(q\) first. Every injection has form \(a\pi\) or \(a\pi\tau_i\), where \(a\in W_n\), \(\pi\) deletes \(q\), and \(\tau_i=(i,N)\), \(1\leq i\leq n\). Let \(X\) range over the actual odd signed order on \(\ve V_n\) in \eqref{eq:signedoddblock}. In the \(W\)-blocks, put
\[
 F_i=D_{e_i}=\begin{pmatrix}D_i&\lambda U_i\\V_i&D_i+\lambda I\end{pmatrix},
 \qquad
 \varepsilon_i=\varepsilon(e_i)
       =\begin{pmatrix}U_i&0\\I&-U_i\end{pmatrix}.
\]
The rectangular operator \(\pi\tau_i\) has components \(I-F_i\) and \(\varepsilon_i\), by the rank-one formula for the transposition \(I-(e_i-q)(e_i^*-q^*)\), followed by deleting \(q\). Subtract \((X,0)\) and reverse the sign of the whole second input block as a raw coordinate change. The exact injection lattice is generated by
\begin{equation}\label{eq:signedinjectgen}
 (X,0),\qquad (XF_i,X\varepsilon_i).
\end{equation}
It is stable under left signed row permutations and right ordinary permutations on \(V_n\), including the degree commutators used below.

Write its two maps in blocks as
\[
 P=\begin{pmatrix}a&\lambda b\\c&e\end{pmatrix},
 \qquad Q=\begin{pmatrix}f&\lambda g\\h&i\end{pmatrix}.
\]
Make the integral invertible change
\[
 x=b-f,\qquad y=i+f,\qquad z=\lambda^{-1}(e-a-\lambda h).
\]
Here \(a,h,z\) have ordinary degree shift zero; \(f,x,y\) have shift \(+1\), \(c\) has shift \(-1\), and \(g\) has shift \(+2\). Define the auxiliary actual module
\begin{equation}\label{eq:signedK0}
 K_0=(B,0)+\operatorname{span}_R
       \{(UV_v,UU_v):U\in E^+,\ v\in W\},
\end{equation}
where \(U_v=\varepsilon(v)\), \(V_v=\iota(\langle v,-\rangle)\). The exact normalized rectangular lattice is the independent product
\begin{equation}\label{eq:signedrect}
 a,h\in B,\qquad (f,c)\in M,\qquad
 x,y\in2E^+,\qquad (z,g)\in 2K_0.
\end{equation}

For completeness, expand \(X\) in \eqref{eq:signedinjectgen} into \(\operatorname{diag}(A,A)\), an independent lower \(2\lambda B_0\), and the matched offdiagonal \((2\lambda U,2V)\) of \eqref{eq:signedoddblock}. For \((X,0)\) these give respectively arbitrary isolated \(a\in B\), isolated \(z\in2B\), and \((x,c)=(2U,2V)\) with \(f=y=0\). For the second generator of \eqref{eq:signedinjectgen}, direct multiplication gives:
\begin{itemize}
\item For the doubled diagonal, \(a=AD_i,\ h=A,\ (f,c)=(AU_i,AV_i)\), and \(x=y=z=g=0\). Remove \(a\); sum over \(i\) using \(\sum_i U_i=\sum_i V_i=0\) and \(n\in R^\times\) to isolate arbitrary \(h\in B\). Removing \(h\) leaves all matched generators, by covariance. The degree commutator changes the sign of the lower component, giving the independent doubles in \(M\). The base offdiagonal generator \((X,0)\) now yields \(x\in2E^+\) independently by subtracting its \(c\) component.
\item For the lower \(2\lambda B_0\), only \(h=2\lambda B_0,\ z=2B_0D_i,\ c=2\lambda B_0V_i,\ y=-2\lambda B_0U_i\) are possibly nonzero. Removing the first three yields the independent \(y\in2E^+\).
\item For the matched offdiagonal, the coordinates are
\[
 \begin{gathered}
 a=2\lambda UV_i,\quad e=2\lambda VU_i,\quad h=2VU_i,\\
 b=2U(D_i+\lambda I),\quad c=2VD_i,\quad f=2\lambda U,\quad i=0,\\
 x=2UD_i,\quad y=2\lambda U,\qquad
 (z,g)=-2(UV_i,UU_i).
 \end{gathered}
\]
The \(a,h\) entries are in \(B\) by the anticommutator consequence; the \((f,c)\) entries are independent doubles in \(M\), and \(x,y\) are in their independent modules. Subtracting all these coordinates leaves precisely the additional generators \(-2(UV_i,UU_i)\) of \(2K_0\), since \(M\) projects onto \(E^+\) and the \(u_i\) span \(W\).
\end{itemize}
This proves both directions of \eqref{eq:signedrect}: every generator belongs and each independent parameter is attained. If \(n=1\), only \(a,h\in B\) and \(z\in2B\) occur.

\subsubsection*{The linked weight-zero and weight-two module}
Choose the exact alternating unimodular form \(\Omega\) reducing to the dot form modulo \(2\), and let \(L\) be creation by its lifted invariant bivector (Section~\ref{proof:cup}). Write \(\mathcal E^{(d)}\) for divided conjugation raising by \(L\). In \eqref{eq:signedK0} replace \(V_v\) by \(I_v=\iota(\Omega(v,-))\): the difference is twice a contraction, and \(2E^+E^-\subset B\), hence \((B,0)\) absorbs it. We have \([L,I_v]=U_v\), \([L,U_v]=0\), and \(\mathcal E^{(d)}U\in2^d\End\) for \(U\in E^+\), by the actual creation generators and the hook congruence. Divided Leibniz gives the necessary conditions for \((z_0,g_0)\in K_0\):
\begin{equation}\label{eq:signedK0cong}
 \begin{aligned}
 \mathcal E^{(d)}g_0&\in 2^d\End,\\
 \mathcal E^{(d+1)}z_0-\mathcal E^{(d)}g_0&\in 2^{d+1}\End
 \qquad(d\geq0).
 \end{aligned}
\end{equation}
Indeed, for a generator \((UI_v,UU_v)\) the first assertion is immediate, and the second expression equals \(\mathcal E^{(d+1)}U\,I_v\). The conditions hold for \((B,0)\) by the hook congruences.

They suffice, with the following explicit basis. In a fixed tensor pattern, a weight-zero greedy partial-cup word has \(d\) free minuses followed by \(d\) free pluses. For \(d\geq1\) link it to the weight-\(+2\) word by turning the last free minus into plus. The matching is unchanged because no cup covers a free position. The inverse flips the first free plus; this is a bijection of the relevant words. If their diagram tensors are \(T_0,T_2\), then \(\mathcal E^{(d)}T_0=\mathcal E^{(d-1)}T_2\) is a common all-free-plus tensor with primitive leading word. At \(d=0\) there is only \(T_0\) with no free letters. In these unimodular diagram coordinates,
\begin{equation}\label{eq:signedK0basis}
 K_0=\bigoplus_{\text{level }0}R(T_0,0)
 \ \oplus\!
 \bigoplus_{\text{level }d\geq1}
 \left(R\,2^{d-1}(T_0,T_2)+R\,2^d(T_0,0)\right).
\end{equation}
To see membership of the paired generator, replace the distinguished free slot temporarily by a fixed singleton. The remaining partial-cup tensor of weight \(+1\) has \(d-1\) free minuses and \(d\) free pluses, hence lies at scale \(2^{d-1}\) in the actual \(E^+\) diagram basis. On the source side insert \((I_v,U_v)\) on the right, choosing a local singleton and its unit symplectic partner. In natural dual coordinates \(I_a\) sends full to \(-a\) and \(U_a\) sends empty to \(a\), so the source dual sign gives exactly the desired free minus and plus. On the target side insert on the left using a singleton \(w\) with \(\Omega(v,w)=1\): \(I_v w\) and \(U_v w\) yield the desired empty and full pair. The fixed exterior tensor Koszul signs are common to both entries. Left insertion indeed belongs to \(K_0\): for \(U=\varepsilon(w)g\) with ordinary \(g\), covariance for dot contraction and the anticommutator give
\[
 (V_vU,U_vU)
 =(\langle v,w\rangle g,0)
    -(UV_{g^{-1}v},UU_{g^{-1}v}).
\]
Pass to \(\Omega\)-contraction by absorbing the even difference in \(B\). Thus the paired generator is realized for either slot, all other slots unchanged. The independent \(2^d(T_0,0)\) generators already lie in \((B,0)\).

Conversely expand a pair satisfying \eqref{eq:signedK0cong} in the linked unimodular bases. At the maximum level \(d\geq1\), the raises \(\mathcal E^{(d-1)}\) on weight \(+2\) and \(\mathcal E^{(d)}\) on weight zero kill all lower levels and yield the same primitive independent ballot family at that level. The first congruence forces the weight-two coefficients divisible by \(2^{d-1}\); the second forces the paired coefficient differences divisible by \(2^d\). These are exactly the generators in \eqref{eq:signedK0basis}. Subtract them and descend; at zero the remaining invariant cups lie in \(B\). This proves the claimed exact lattice without a projection-primitivity assumption.

\subsubsection*{Counting and verification}
The multiplicities of linked diagrams at level \(d\geq1\) and of level-zero cups are \(a_d\) and \(a_0\), respectively, by the ballot count. The two-generator lattice in \eqref{eq:signedK0basis} has valuations \(d-1,d\); after the scale \(2\) they are \(d,d+1\). Hence \eqref{eq:signedrect} contributes:
\[
\begin{array}{c|c|c}
\text{parameter}&\text{valuations}&\text{multiplicity}\\ \hline
a,h&d&2a_d\\
(f,c)&d,d+1&b_d\\
x,y&d+1&2b_d\\
2K_0\ (d=0)&1&a_0\\
2K_0\ (d\ge1)&d,d+1&a_d .
\end{array}
\]
This gives the stated even plus formula and, by doubling, the even signed formula. The total plus rank agrees with the rectangular raw rank, since
\[
 \sum_k\binom nk\binom Nk
 =\binom{2N-1}{N}
 =4\binom{4r}{2r}+4\binom{4r}{2r-1}-a_0.
\]
The largest even plus valuation is \(r+1\) with multiplicity one, and hence the largest full signed valuation is \(r+2\) with multiplicity one. For odd \(N=2r+1\), the largest plus valuation is \(r\), with multiplicity \(1+4r\) for \(r\ge1\) (the sole factor is a unit when \(r=0\)); the signed largest valuation is \(r+1\). The previously established powers-of-two conductor bound for the full signed order, together with doubling, excludes odd factors. These are simultaneous full spectra; no identical list for arbitrary sparse selections is inferred.

The exact controls for the closed lists compare actual finite-image corner recursion for both groups in dimensions through \(8\), and literal signed row injections through dimension \(5\), with independent signed diagonal checks through dimension \(8\). All completed comparisons passed; an interrupted optional larger computation is not counted. The weighted diagram and integral generator arguments above give the general proof, independently of these finite tests.

\subsection{Sparse signed and orientation-positive Hodge projections}
\label{proof:sparsesigned}

\subsubsection*{Statements}
For \(K\subseteq\{0,\ldots,N\}\), write \(K^*=\{N-k:k\in K\}\). Denote the actual exterior spans of the signed coordinate permutation group and its determinant-positive subgroup on \(K\) by \(W_K\) and \(W_K^+\). The former has full raw ambient, and the latter is considered in its primitive rational saturation. The case \(N=0\) is trivial.

Let \(A\) be the full rectangular row lattice of signed \((N-1)\times N\) injections from Section~\ref{proof:signedclosed}, and \(\pi_J\) the restriction of its representative row coordinates to grades in \(J\). For all \(N\geq1\), the exact sparse lattices are
\begin{equation}\label{eq:sparseHodge}
 \begin{aligned}
 W_K^+&\simeq\pi_{K\cup K^*}A,\\
 W_K&\simeq\{(\pi_K a,\pi_{K^*}(a-2c)):a,c\in A\},
 \end{aligned}
\end{equation}
in the corresponding primitive and raw coordinate ambients. In the signed case put
\[
 D=\pi_K A\oplus\pi_{K^*}A,\qquad
 J=\{(\pi_K a,\pi_{K^*}a):a\in A\}.
\]
Thus the signed lattice \(S=J+2D\) has elementary quotient
\[
 D/S\simeq (D/J)/2(D/J);
\]
this remains true in the presence of complementary overlap, even when \(D/J\) has a free part.

The following proof gives an independent polynomial-size congruence computation for every sparse signed or plus selection, preserving the actual shifted raw grades. It uses two-sided integral coefficient representatives of polynomial rank \(O(N^4)\) and polynomially many types. Precision \(a=\lfloor N/2\rfloor+2\) determines the complete spectra in bit complexity polynomial in \(N,a\); all factors are powers of two. This is a structural alternative to the earlier group-corner and anchor-XOR algorithms.

For full parity selections there are additional closed formulas. Retain the notation \(r,a_d,b_d\) of Section~\ref{proof:signedclosed}. At odd \(N\), choosing all grades of either parity gives, for both signed and plus, \(a_d\) factors of valuation \(d\) and \(b_d\) factors of valuation \(d+1\), the full plus list. In fact at odd \(N\) the restricted signed and plus spans agree whenever \(K\) contains only one parity. At even \(N=2r+2\), for the parity \(\epsilon\in\{0,1\}\) put
\[
 a_{0,\epsilon}=\frac12\left[
 a_0+(-1)^{\epsilon+r}
       \left(\binom{2r}{r}+\binom{2r}{r-1}\right)\right].
\]
The parity-complete plus list is
\[
 \begin{array}{c|c}
 \text{valuation}&\text{multiplicity contribution}\\ \hline
 0&a_{0,\epsilon}+2a_{0,1-\epsilon}\\
 d\geq1&2a_d\\
 d,\ d+1&b_d\ \text{at each}
 \end{array}
\]
and the signed list is its union with a copy in which each valuation is increased by one. Coincidences are always added, including the unit contribution \(b_0\). The formula includes \(N=2\). These parity formulas are not closed formulas for arbitrary sparse multiplicities.

\subsubsection*{Exact Hodge composition and intrinsic binary coupling}
Use the integral Hodge coordinate orbits \((S,T)\leftrightarrow(S^c,T^c)\) with representative \(N\notin S\) and normalized partner signs. In the full ambient, the plus lattice is \(\{(x,x):x\in A\}\), and the minus coset lattice is \(\{(y,-y):y\in A\}\) by multiplication with the sign flip on coordinate \(N\). Thus the signed lattice consists of \((x+y,x-y)=(a,a-2c)\), with \(a,c\in A\) independent. Selecting \(K\) retains the representative coordinate at grades in \(K\), and the partner at those in \(K^*\), proving the signed formula in \eqref{eq:sparseHodge}. For plus, keep each surviving orbit once, giving the restriction to \(K\cup K^*\). This identifies the primitive saturation correctly: double coordinates have an integral Hodge tie, and single observed coordinates have no restriction. No division by two is involved.

Equation \eqref{eq:sparseHodge} gives \(S=J+2(0,\pi_{K^*}A)\). Adding twice \(J\) supplies \(2(\pi_K A,0)\), and hence \(S=J+2D\). The quotient description follows, even with overlapping complementary coordinates in \(D\). It would be incorrect simply to append this elementary quotient to the raw Smith list of \(D\). Let \(Y\) denote the full raw output lattice over \(R=\Z_{(2)}\) and \(\rho:D\to D/S\). Define
\[
 c_j=\dim_{\F_2}\rho(D\cap2^j Y)
     =\dim_{\F_2}\rho\big((D\cap2^jY+2D)/2D\big),
\]
where the second occurrence of \(\rho\) denotes its induced map on \(D/2D\). For a finite 2-primary group \(G\), let \(a_j(G)\) denote the number of cyclic factors with valuation at least \(j\). The exact ambient factor formula is
\begin{equation}\label{eq:sparseHodgecount}
 a_j(Y/S)=a_j(Y/D)+c_{j-1}-c_j,\qquad j\geq1.
\end{equation}
In fact the induced map \(2^j(Y/S)\twoheadrightarrow 2^j(Y/D)\) has kernel \(\rho(D\cap2^jY)\); differences of the base-two logarithms of sizes at adjacent \(j\) prove the formula. Thus the relevant binary reduction is intrinsic to \(D\), not its possibly nonprimitive image modulo two in \(Y\). No splitting of this extension is assumed.

If \(K=K^*\), both projections coincide, and the same integral difference change as in full Hodge doubling gives the representative plus list together with its doubled list. For asymmetric selections the intrinsic coupling in \eqref{eq:sparseHodgecount} is retained.

\subsubsection*{Odd dimension: exact sparse coefficient rows}
Let \(N=2r+1\). Use \(V=W\oplus Rp\), \(W=H_N\otimes R\), \(p=z/N\), \(\lambda=1/N\), and \(\ve V=\ve W\oplus p\wedge\ve W\). The full signed order is \eqref{eq:signedoddblock},
\[
 \begin{pmatrix}A&2\lambda U\\2V&A+2\lambda B_0\end{pmatrix},
 \qquad A,B_0\in B,\quad (U,V)\in M.
\]
Write \(k\) for the ordinary target degree of any \(W\)-coordinate. For signed selection retain top \(A\) at \(k\in K\), bottom \(A+2\lambda B_0\) at \(k+1\in K\), upper \(2\lambda U\) at \(k\in K\), and lower \(2V\) at \(k+1\in K\). The two normalized blocks \(B,M\) are the exact lattices of Section~\ref{proof:cup}.

For plus we can instead use independent top-output Hodge representative coordinates in this orthogonal integral basis. Let \(\eta\in R^\times\) be defined by the volume identity \(\mathrm{vol}_V=\eta p\wedge\mathrm{vol}_W\), and \(J_W\) the Hodge operator on \(W\). The exact formulas on ordinary \(y\) of degree \(k\) are
\[
 \star_V y=\eta(-1)^k p\wedge J_W y,\qquad
 \star_V(p\wedge y)=\eta\lambda J_W y.
\]
These follow by wedging with complementary vectors and using \(p\cdot p=\lambda\). The fixed diagonal condition is that the bottom block equal \(J_W A J_W^{-1}\). For each ordinary permutation \(g\) on \(W\), this conjugation multiplies \(g\) by \(\det g\), so \(J_W A J_W^{-1}-A\in2B\) intrinsically. Thus every \(A\in B\) is permitted, by choosing \(B_0\). On input \(p\wedge y\), with \(y\) of ordinary degree \(j\), the fixed offdiagonal condition reads
\[
 VJ_Wy=(-1)^{j+1}J_WUy.
\]
For \(U=U_i g\), use \(J_W U_i|_{\ve^j W}=(-1)^j V_i J_W\), and \(J_Wg=(\det g)gJ_W\). The required contraction is therefore \(-(\det g)V_i g\), differing from the matched contraction by an even coefficient. As \(M\) contains independent doubles, every \(U\in E^+\) has its unique permitted Hodge partner. Conversely these are all fixed matrices, since the remaining equations follow from involutivity of Hodge conjugation. No condition couples \(A\) and \(U\). Thus the exact plus lattice in top coordinates is the independent product \(B\oplus2\lambda E^+\), with the ordinary target degrees retained in \(K\cup K^*\). In this basis Hodge determines the bottom representative partners by unit maps, so the fixed ambient is primitive.

For use over finite rings the exact \(E^+\) condition is
\begin{equation}\label{eq:sparseEplus}
 E^+=\{U\text{ of shift }+1:
          \mathcal E^{(d)}U\in2^d\End\text{ for every }d\geq1\}.
\end{equation}
Necessity follows on actual generators \(\varepsilon(v)g\) by the hook congruence and the commutation of creation with raising. Conversely a greedy weight-\(+1\) basis word with \(d\) free minuses has a primitive leading image under \(\mathcal E^{(d)}\); higher raises vanish. Descending in \(d\) forces and suffices coefficient scale \(2^d\), the positive projection of the matched diagram lattice. Thus \eqref{eq:sparseEplus} is exact. Only \(d\leq r-1\) can be relevant.

\subsubsection*{Even dimension: grade-correct rectangular maps}
For \(N=2r+2\), now \(n=N-1\), \(W=H_n\otimes R\), \(p=z_n/n\), \(q=e_N\), \(\lambda=1/n\), use the exact signed injection row order of Section~\ref{proof:signedclosed}. Recall the raw block maps on the top and \(q\)-containing input:
\[
 P=\begin{pmatrix}a&\lambda b\\c&e\end{pmatrix},\qquad
 Q=\begin{pmatrix}f&\lambda g\\h&i\end{pmatrix},
\]
with the uniform reversed \(Q\) sign of that section. Their normalized parameters are
\[
 x=b-f,\quad y=i+f,\quad z=\lambda^{-1}(e-a-\lambda h),
 \qquad
 a,h\in B,\ (f,c)\in M,\ x,y\in2E^+,\ (z,g)\in2K_0.
\]
For \((z,g)=2(z_0,g_0)\), \(K_0\) is characterized by the exact linked conditions \eqref{eq:signedK0cong}. Sparse restriction must first restore the mixed raw coordinates, since the normalized sums may link different shifted grades. In each even-weight \(W\) pattern use independent \(a,h\in B\) and \((z_0,g_0)\in K_0\), restoring
\begin{equation}\label{eq:sparseEvenRaw}
 \begin{aligned}
 (P_{00},P_{11},Q_{10},Q_{01})
   &=(a,\ a+\lambda h+2\lambda z_0,\ h,\ 2\lambda g_0),\\
 \text{ordinary shifts}&=(0,0,0,+2),\\
 \text{output occupancy degree additions}&=(0,1,1,0).
 \end{aligned}
\end{equation}
The first three entries have total auxiliary weight zero and the fourth weight \(+2\). In each odd-weight pattern take \((f,c)\in M\), \(x_0,y_0\in E^+\) independently, and restore
\begin{equation}\label{eq:sparseOddRaw}
 \begin{aligned}
 (P_{01},Q_{00},P_{10},Q_{11})
        &=(\lambda(f+2x_0),\ f,\ c,\ 2y_0-f),\\
 \text{ordinary shifts}&=(+1,+1,-1,+1),\\
 \text{output occupancy degree additions}&=(0,0,1,1).
 \end{aligned}
\end{equation}
These are genuine raw coordinate maps; the unit \(\lambda\) and all additive mixtures are retained. The output additions follow from \(p\)-occupancy, while \(q\)-occupancy on the input is accounted for in the corresponding ordinary degree differences. No grade mask is applied prematurely to \(x,y,z\). Infeasible weights contribute zero.

\subsubsection*{Two-sided integral compression and length formulas}
For fixed numbers \(p_t,q_s\) of natural target and source slots in \(W\), apply the integral binary tilting lift construction separately to \(U^{\otimes p_t}\) and \(U^{\otimes q_s}\), with \(U\) the auxiliary standard rank-two module, over \(R_a=\Z/2^a\Z\) at \(a=\lfloor N/2\rfloor+2\). In the source dual use the twist of the cup construction. Denote the small representatives in the two factors by \(L_{p_t,t}\) and \(L_{q_s,u}\), with multiplicities \(b_{p_t,t}\) and \(b_{q_s,u}\). Their product representative has rank at most
\[
 (p_t+1)^2(q_s+1)^2=O(N^4)
\]
and multiplicity
\[
 \binom r{p_t}\binom r{q_s}2^{2r-p_t-q_s}
       b_{p_t,t}b_{q_s,u}.
\]
The construction preserves the independent target and source weights \(\alpha,\beta\), with total weight \(\alpha+\beta\) and ordinary target degree \(r+\alpha\). All divided raising coefficients are preserved: they act within the representative by tensor convolution of the two coefficient families. Thus the exact congruence equations for \(B,M,E^+,K_0\) give independent finite systems on each representative, and the raw maps \eqref{eq:sparseEvenRaw}--\eqref{eq:sparseOddRaw} followed by row tests on \(r+\alpha+\text{output addition}\) preserve this independence. An entire pattern has fixed parity of its total weight, so one of the two listed systems exhausts it. The finite-ring splitting suffices because the congruence exponents are at most \(r\); a satisfying tuple lifts to an integral tuple satisfying those same congruences. The full conductors from Section~\ref{proof:signedclosed} imply the same sufficient precision after any projection into the appropriate primitive or raw ambient.

Concretely each condition \(\mathcal E^{(d)}v\in2^d\End\) is imposed by the rows \(2^{a-d}\mathcal E^{(d)}v=0\) over \(R_a\); paired conditions use the same device on their linear differences. Form a block-diagonal constraint matrix \(C\) on the independent parameters, and a linear raw output matrix \(P\) using \eqref{eq:sparseEvenRaw}--\eqref{eq:sparseOddRaw}. Let \(P_J\) retain only grades in \(J\). For even plus, use \(P_{K\cup K^*}\) on \(\ker C\). For even signed, apply the exact sparse Hodge rule to two independent copies:
\[
 (v,w)\longmapsto(P_Kv,\ P_{K^*}(v-2w)),
 \qquad Cv=Cw=0.
\]
All operations stay within the same independent representative. In applying the Hodge formula we first transport partner coordinates to the standard representative coordinates with their Hodge signs, and then apply the integral two-sided coefficient bases at those grades. Thus there is no assumption that these basis changes commute with Hodge; central ties remain exact. For odd signed the normalized blocks and grade masks already displayed in the odd case give the desired raw map, and for odd plus use the top representative \(B\oplus2\lambda E^+\).

For any matrix \(A_0\) over \(R_a\), let \(\ell(A_0)=\log_2|\operatorname{im}A_0|\). With common-domain \(C,P\), projection onto the image of \(C\) gives the exact identity
\[
 \log_2|P(\ker C)|
   =\ell\!\begin{pmatrix}C\\P\end{pmatrix}-\ell(C).
\]
No freeness of the constraint kernel is required. Replace \(P\) by \(2^{a-j}P\) to measure the image modulo \(2^j\), \(0\leq j\leq a\); successive differences give the cumulative Smith counts, and second differences the factor multiplicities. Equivalently a tracked chain-ring Smith elimination constructs kernel generators, with a pivot of valuation \(v<a\) allowing coefficients in \(2^{a-v}R_a\) and a zero pivot giving an unrestricted coordinate. The ambient coordinates in this calculation are primitive for plus and raw for signed, by the explicit Hodge identifications. Sum counts with the indicated multiplicities. There are \(O(N^4)\) representative types, each of rank \(O(N^4)\); coefficient degrees at most \(N\), congruence matrices and grade masks are polynomial size, and multiplicities have \(O(N)\) bits. Finite-ring linear algebra and the integral lift computation are polynomial-bit in \(N,a\). Thus the full sparse integral spectra follow from the sufficient precision and absence of odd-primary factors.

\subsubsection*{Complete parity selections}
At odd \(N\), \(-I\) is determinant-negative and central, acting by a constant scalar on any selection of one parity. The odd coset span then agrees with the plus span on that selection. If every grade of the chosen parity is retained, \(K\cup K^*\) is the entire grade set. Thus \eqref{eq:sparseHodge} gives the full plus list for both images, with no complementary duplication in the raw ambient.

At even \(N\), a parity-complete \(K\) has \(K=K^*\). The plus spectrum is the rectangular row parity projection; the signed spectrum doubles. In each fixed \(W\)-pattern the ordinary target degree parity is fixed by the singleton count. All divided raises change it by even integers. If that target parity equals \(\epsilon\), the plus selection keeps all top-output \(a,\lambda b,f,\lambda g\) rows; otherwise it keeps all bottom-output \(c,e,h,i\) rows. Thus we can count directly from the independent modules, without an unproved assertion about within-pattern projections.
\begin{itemize}
\item In even-weight patterns with top retained, \(a\in B\) and \(g\) is the positive-weight projection of \(2K_0\), independently. By \eqref{eq:signedK0basis} this latter projection contributes one valuation \(d\) per linked level \(d\geq1\), and none at level zero. If bottom retained, \(e=a+\lambda h+\lambda z\), \(h\in B\); the zero-weight projection of \(2K_0\) is contained in \(B\) (scale \(2\) at level zero and \(2^d\) at level \(d\geq1\)). Thus \(e,h\) range independently over \(B\), already realized with \(z=0\). Every level \(d\geq1\) therefore contributes two valuations \(d\), regardless of target parity. At zero the counts are one factor from each parity-\(\epsilon\) diagram and two from each parity-\((1-\epsilon)\) diagram.
\item In odd-weight patterns with top retained, \(b=f+x\) and \(f\in E^+\), \(x\in2E^+\) independently, since \(M\) projects onto \(E^+\). Subtracting \(f\) from \(b\) gives \(E^+\oplus2E^+\) up to units. With bottom retained the pair is \((c,y-f)\), where \((f,c)\in M\) and \(y\in2E^+\) independently. This is just \(M\) after sign change because it already contains independent doubles. Both cases give valuations \(d,d+1\) per linked odd-weight diagram.
\end{itemize}
For the level-zero parity counts, the weight-zero pattern dimensions of \(\alpha+\beta=2d\) with target parity \(\epsilon\) are
\[
 w_{2d}^{\epsilon}
 =\sum_{k\equiv\epsilon\; (2)}\binom{2r}{k}\binom{2r}{k-2d}
 =\frac{\binom{4r}{2r-2d}
      +(-1)^{\epsilon+r-d}\binom{2r}{r-d}}{2}.
\]
Indeed the alternating Vandermonde sum is the coefficient of \(x^{2r+2d}\) in \((1-x^2)^{2r}\). The ballot count \(w_0^\epsilon-w_2^\epsilon\) gives exactly \(a_{0,\epsilon}\) displayed above. Consequently even-weight level zero contributes \(a_{0,\epsilon}+2a_{0,1-\epsilon}\) units; the positive even levels contribute \(2a_d\) factors of valuation \(d\); and the odd levels contribute \(b_d\) at each of \(d,d+1\). Doubling completes the parity-complete signed statement.

\subsubsection*{Exact controls}
The sparse congruence program performed 62 independent actual-group comparisons for both signed modes through dimension \(6\), including complementary overlap, endpoints, central grades, asymmetric sparse sets and both parity selections. Four additional independent signed-diagonal parity comparisons through dimension \(8\) agreed with the formulas. Four larger compressed-only cases at dimensions \(15,16\), of maximum representative rank \(256\), also completed; these are not counted as independent literal-group tests. All completed checks passed. The proofs use the exact congruence and grade-correct projection calculations above, not numerical extrapolation.

}

\section{Proof-dependency locator}\label{app:dependencies}
The main results on unsigned compression, the integral signed diagonal equivalence, fixed-precision signed compression (including its bounded-degree corollary), and the simultaneous conductor have complete proofs in Sections~\ref{sec:unsigned}--\ref{sec:conductor}, using the explicitly cited classical representation theory. No preceding manuscript input is required for these proofs. The closed formulas in Sections~\ref{sec:low}--\ref{sec:hooks} instead use the following results of the preceding preprint \cite{jeddi}, version~2, not results newly proved in the present article. They should be checked together with their source proofs. The companion archive includes the exact 51-page released PDF, its complete LaTeX source archive, and a dependency locator with the file checksums and version-specific references.

\begin{enumerate}
\item \emph{Balanced coefficient lattice.} Proposition~10.4 of \cite{jeddi} (p.~25) identifies the primitive coefficient lattice \(C(N,k)\) with the saturation of the permutation compound span, and gives its rank \(\binom{N-1}k^2+\binom{N-1}{k-1}^2\), for \(N\ge1\). Its proof uses the integral coefficient table (Lemma~7.1, p.~16) and the uniform dyadic inclusion of Section~10. This is the saturation and rational-rank input in Section~\ref{sec:balancedinput}.
\item \emph{Ordinary individual conductor.} Theorem~11.1 (pp.~32--37) gives \(2^{\lfloor s/2\rfloor} C(N,k)\subseteq S_k\), with the stated sharp denominator, using the lower bound in Theorem~10.7 (pp.~27--29) and the congruence-group and occupancy construction of Section~11. We need the upper inclusion: it implies \(2C_k\subseteq S_k\) in the low grades, and that \(S_k\) is the saturation after localization at every odd prime. Both implications are used in the hook tie computations.
\item \emph{Simultaneous congruence span.} Lemma~11.3 of \cite{jeddi} (Section~11, pp.~34--35) states the all-level equality of ordinary exterior permutation spans and invertible balanced operators whose binary reductions lie in the stated stabilizer, simultaneously in every degree. Section~\ref{proof:cup} uses this predecessor result to place the lifted symplectic operators inside the full coherent hook image, after establishing the independent simultaneous conductor bound. It is not a fixed-grade-to-simultaneous inference.
\item \emph{Even adapted table.} Lemma~11.4 (p.~35) gives the coefficient lattice in the even adapted local basis. Its cell generators include the tied middle cell spanned by \(I_2\) and \(\left(\begin{smallmatrix}0&1\\0&-N\end{smallmatrix}\right)\). In Section~\ref{sec:balancedinput}, the full result is restated as the independent-block form \eqref{eq:adapted} with the same basis order. This is the only balanced-table input to the residue codimension and neighboring-order calculations.
\item \emph{Signed individual conductor.} Theorem~13.1 (pp.~42--45) gives the precise individual-degree signed scalar denominator stated in Section~\ref{sec:balancedinput}; its proof uses the ordinary projector construction of Section~11 and the signed occupancy and Pfaffian arguments of Section~13. In low degrees this bounds all signed factors by 4, or by 2 in the indicated cases. It is also used to finish the \(N=9,k=4\) numerical example. The exact simultaneous conductor in this article is a different result, proved directly in Section~\ref{sec:conductor}.
\end{enumerate}
The cited proofs are supplied intact rather than duplicated. The companion does not turn these earlier AI-assisted preprint results into independently peer-reviewed or independently re-proved facts; it makes their full proof dependencies available to a reader or reviewer.

\section*{Disclosure}
The mathematical exploration, proof organization, computational checks, and manuscript preparation were substantially AI-assisted. The statements and proofs here have undergone internal AI-based checking and exact finite computational tests, but no independent human peer review is claimed. This Version~3 is a preprint accompanied by exact proof dependencies and computational archives. No historical priority beyond the stated direct comparisons is claimed.

\end{document}